\documentclass[11pt]{article}
\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{graphicx}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=blue!55!black,
  urlcolor=blue!55!black,
  pdftitle={Unbounded Lorentzian Ratios, Gaussian Halfspace Duality, and Low-Dimensional Hypermetric Collapse},
  pdfauthor={Nelson D'souza}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\dS}{\mathrm{dS}}
\newcommand{\Ln}{\mathcal{L}_n^+}
\newcommand{\BR}{\underline{\mathrm{BR}}}
\newcommand{\Cut}{\operatorname{Cut}}
\newcommand{\Hyp}{\operatorname{Hyp}}
\newcommand{\NT}{\mathrm{NT}}
\newcommand{\NegType}{\operatorname{NegType}}
\newcommand{\Herm}{\mathrm{Herm}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\Fmax}{F_{\max}}
\newcommand{\Fpts}{F_{\max}^{\mathrm{pts}}}
\newcommand{\Fbdry}{F_{\mathrm{bdry}}}
\newcommand{\Fsph}{F_{\mathrm{sph}}}
\newcommand{\Fsphplus}{F_{\mathrm{sph}}^+}
\newcommand{\Fbip}{F_{\max}^{\mathrm{bip}}}
\newcommand{\FBC}{F_{\mathrm{BC}}}
\newcommand{\innerL}[2]{\langle #1, #2 \rangle_{1,d}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\erfi}{erfi}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\artanh}{artanh}

\title{\textbf{Unbounded Lorentzian Ratios, Gaussian Halfspace Duality,\\and Low-Dimensional Hypermetric Collapse}}
\author{Nelson D'souza\\Independent Research}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Huang, Huh, Soskin, and Wang conjectured that normalized reduced bounded ratios $F_P(\beta)$ on Lorentzian matrices never exceed $2$ and asked (Footnote~3) whether $\sup F_P(\beta)$ is uniformly bounded across orders. Working in $\HH^d \subset \R^{1,d}$ via $O^+(1,d)$ isometries, I answer Footnote~3 in the negative unconditionally: $\sup F_P(\beta) = +\infty$ even for bipartite negative-edge graphs, at rates $\Omega(\log r/\log\log\log r)$ and $\Omega(\sqrt{\log r/\log\log\log r})$ in rank~$r$, while negative-type ratios collapse to at most~$1$. Gaussian halfspace duality gives $\Fbdry(1)=2$, $\Fbdry(\HH^2)=\frac{1}{4}e^{8G/\pi}$, and $\Fbdry(q)=e^{\pi/2}(1-\frac{\pi^{3/2}}{2\sqrt{q}}+O(q^{-1}))$, and I prove $\Fpts(n)=2$ for $n\le 6$ with an odd circular-wheel peak at $n=9$. Finally, RKHS log-majorization proves all-$q$ boundary hypermetric collapse in $\HH^3$ and $\HH^2$, lifting via visual--Poisson averaging to interior collapse (Theorem~\ref{thm:visual-poisson}) for mixed $(P, Q_k)$, leaving bare-$P$ interior collapse open for $q \ge 3$.
\end{abstract}

\tableofcontents

\section{Introduction and Main Results}
\label{sec:intro}

Let $\Ln$ denote the cone of $n \times n$ real symmetric entrywise positive Lorentzian matrices—matrices having exactly one positive eigenvalue (signature $(1+, d-)$ on their image, with rank $r = d + 1$). Normalizing each row and column by $P_{ii}^{-1/2}$ preserves $\Ln$ and realizes every $P \in \Ln$ of rank at most $d + 1$ as the Lorentzian Gram matrix
\begin{equation}
  P_{ij} = \innerL{x_i}{x_j} = \cosh d_{\HH}(x_i, x_j) \ge 1,
  \qquad x_1, \dots, x_n \in \HH^d \subset \R^{1,d},
\end{equation}
on the upper sheet of the $d$-dimensional hyperboloid $\HH^d := \{x \in \R^{1,d} : \innerL{x}{x} = 1,\; x_0 > 0\}$, where $\innerL{x}{y} := x_0 y_0 - \sum_{a=1}^d x_a y_a$.

A monomial product $\prod_{1 \le i < j \le n} P_{ij}^{\beta_{ij}}$ defines a \emph{reduced bounded ratio} on $\Ln$ if it remains bounded above as $P$ ranges over $\Ln$. Huang, Huh, Soskin, and Wang~\cite{HHSw} proved that the cone $\BR(\Ln)$ of reduced bounded-ratio exponent vectors coincides with the polar $\Cut_n^*$ of the metric cut cone $\Cut_n$:
\begin{equation}
  \Cut_n^* = \BR(\Ln) := \Big\{\beta \in \R^{\binom{n}{2}} : \sum_{i \in S,\, j \notin S} \beta_{ij} \le 0 \quad \forall\,\emptyset \neq S \subsetneq [n]\Big\}.
\end{equation}
Every nonzero $\beta \in \Cut_n^*$ has strictly positive total weight $W(\beta) := -\sum_{1 \le i < j \le n} \beta_{ij} > 0$, giving the scale-invariant normalized bounded-ratio factor
\begin{equation}
  F_P(\beta) := \exp\!\left(\frac{1}{W(\beta)} \sum_{1 \le i < j \le n} \beta_{ij} \log P_{ij}\right).
\end{equation}
Huang, Huh, Soskin, and Wang~\cite{HHSw} conjectured that $F_P(\beta) \le 2$ universally (Conjecture~1.10) and asked in Footnote~3 whether $\sup_{n, P, \beta} F_P(\beta)$ admits an absolute finite upper bound independent of matrix order $n$. Qiping Zhou~\cite{Zhou26} (August~2026, via a rank-three counterexample) and Baldi and Kummer~\cite{BK} (September~2026, at order $n = 7$) independently refuted Conjecture~1.10, and Tang and Wang~\cite{TW26} proved sharp constants for two infinite hypermetric families (settling the order-$6$ case) as well as the exact order-$7$ clique-web constant $F_{7,1}$, while conjecturing that every hypermetric ratio $\beta^{(b)}_{ij} = b_i b_j$ ($b \in \Z^n$, $\sum_i b_i = 1$) obeys $F_P(\beta^{(b)}) \le 2$.

In this paper, I answer Footnote~3 in the negative unconditionally ($\sup F_P(\beta) = +\infty$, even when the denominator-edge graph is bipartite) and build a unified geometric, analytic, and spectral theory of $F_P(\beta)$ across boundary limits, finite-radius spheres, sign-graph vertex covers, small orders, infinite circular-wheel families, and hyperbolic hypermetrics. All geometric reductions use pure $O^+(1,d)$ Lorentzian isometries with no sphere or height inversions. Table~\ref{tab:overview} summarizes the main constants and regimes proved in Sections~\ref{sec:prelim}--\ref{sec:hypermetric} (with self-contained small-order proofs deferred to Appendix~\ref{app:small-order}), and Figure~\ref{fig:geom-wheels} illustrates the two core geometric mechanisms driving boundary collapse and the finite-order circular-wheel peak.

\begin{table}[t]
\centering
\caption{Overview of the principal exact constants, bounds, and separations proved in this paper.}
\label{tab:overview}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lll@{}}
\toprule
\textbf{Regime / Constant} & \textbf{Proved Result} & \textbf{Ref.} \\
\midrule
Universal large separation ($\beta \in \Cut_n^*$) & $\limsup_{d_+(\beta)\to\infty} F_P(\beta) \le 2$ & Thm.~\ref{thm:crofton-defect} \\
Negative-type subcone ($\beta \in \NT_n \setminus \{0\}$) & $F_P(\beta) \le 1$ ($< 1$ for distinct points) & Thm.~\ref{thm:nt-collapse} \\
Single-origin boundary / single cover & $\Fbdry(1) = \Fmax(\tau_- = 1) = 2$ & Thms.~\ref{thm:gaussian-single}, \ref{thm:single-cover} \\
Planar ($\HH^2$) boundary constant & $\Fbdry(\HH^2) = \frac{1}{4}e^{8G/\pi} \approx 2.57588424$ & Thm.~\ref{thm:h2-exact} \\
All-dimension $q$-origin boundary ($q \ge 2$) & $\Fbdry(q) = e^{\pi/2}(1 - \frac{\pi^{3/2}}{2\sqrt{q}} + O(q^{-1}))$ & Thm.~\ref{thm:all-q-exact} \\
Consecutive-dimension boundary ladder & $2 < \Fbdry(\HH^2) < \Fbdry(\HH^3) < \Fbdry(\HH^4) < \Fbdry(\HH^6) < e^{\pi/2}$ & Thm.~\ref{thm:s2-s3-sep} \\
Finite-radius unsigned spheres ($\beta_{UU} \ge 0$) & $\Fsphplus(q) = \Fbdry(q)$ for every $q \ge 1$ & Thm.~\ref{thm:unsigned-sphere} \\
Negative vertex-cover reduction ($\tau_- \le q$) & $\Fmax(\tau_- = q) \le \Fbdry(q)\,\Fmax(q)$ & Thm.~\ref{thm:sharp-vc} \\
Signed spheres \& bipartite blowup & $\Fsph(q) = \Omega(\frac{\log q}{\log\log\log q})$, $\Fbip(r) = \Omega(\sqrt{\frac{\log r}{\log\log\log r}})$ & Thms.~\ref{thm:noncommuting}, \ref{thm:bipartite-blowup} \\
Exact small-order threshold & $\Fpts(3) = \dots = \Fpts(6) = 2 < (1+\cos\frac{\pi}{5})^{5/4} \le \Fpts(7)$ & Thm.~\ref{thm:small-order} \\
Infinite odd circular wheels $CW_{M+2,2}^1$ & Peak at $M=7$ ($n=9$): $\Fpts(9) \ge (1+\cos\frac{\pi}{7})^{7/6}$ & Thm.~\ref{thm:circular-wheels} \\
All-$q$ $\HH^3$/$\HH^2$ boundary hypermetrics & $F_\partial(\beta^{(b)}) \le 2^{q(b)/W(b)} \le 2$ (non-collinear) & Thm.~\ref{thm:h3-boundary-hyp} \\
All-$q$ $\HH^2$/$\HH^3$ full-interior hypermetrics & Sharp $2^q$ bound ($Q_2 = P+1$, $Q_3 = \frac{1}{2}e^{d\coth d}$) & Thm.~\ref{thm:visual-poisson} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Proof Overview and Key Ideas}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{fig1_hyperbolic_geometry_and_wheels.pdf}
\caption{\textbf{Conceptual mechanisms driving boundary collapse and finite-order wheel peaks.} \textbf{A:}~A finite-radius shell $x_i = (\cosh R_i, \sinh R_i\,u_i)$ approaching $\partial\HH^d$ paired with an origin clique $O_q$; positive weights $\beta_{ij} \ge 0$ live on boundary chords while negative weights connect to $O_q$. Gaussian halfspace duality forces $\Fbdry(1) = 2$ for a single origin, whereas splitting across $q \ge 2$ origins raises the ceiling to $\Fbdry(q) \nearrow e^{\pi/2}$. \textbf{B:}~Coincident-hub limits $g(M) = (1+\cos\frac{\pi}{M})^{M/(M-1)}$ of the odd circular wheels $CW_{M+2,2}^1$, peaking uniquely at $M = 7$ ($n = 9$) and decaying to $2$. Inset: the star $7$-gon realization of $CW_{9,2}^1$ on $S^1$.}
\label{fig:geom-wheels}
\end{figure}

Before entering the technical proofs, I summarize the geometric mechanisms behind the dichotomy between collapse and blowup. Every Lorentzian Gram entry $\log P_{ij} = \log\cosh d_{\HH}(x_i,x_j)$ decomposes as $d_{\HH}(x_i,x_j) - \log 2 + \psi(d_{\HH}(x_i,x_j))$ with $\psi(r) = \log(1+e^{-2r})$. Because hyperbolic distance is $L_1$-embeddable via de~Sitter Crofton hyperplanes, $\langle \beta, d_{\HH} \rangle \le 0$ for every $\beta \in \Cut_n^*$. Thus $F_P(\beta)$ can exceed $2$ only when positive-weight pairs lie within $O(1)$ hyperbolic distance, while negative-type weights ($\NT_n \subset \Cut_n^*$) pair against the Beltrami--Klein tensor expansion $\log P_{ij} = \frac{1}{2}\sum_{m\ge 1} \frac{1}{m}\|v_i^{\otimes m} - v_j^{\otimes m}\|_2^2$ to collapse below $1$.

To control radial configurations $U \cup O_q$ (Figure~\ref{fig:geom-wheels}A), Plackett's bivariate normal identity converts $-\log(1 - u\cdot v)$ into a Gaussian-weighted halfspace cut integral. When $q = 1$, no origin-splitting cuts exist and single-origin boundary ratios collapse to $\Fbdry(1) = 2$. For $q \ge 2$, cuts splitting $O_q$ earn slack $c_q(k)$ that raises $\Fbdry(q)$ to $e^{\pi/2} - \Theta(q^{-1/2})$. For $\beta_{UU} \ge 0$, an orthogonal spherical lift shows that finite-radius shells are no worse than the boundary ($\Fsphplus(q) = \Fbdry(q)$), which combines with Lorentzian projection onto a denominator vertex cover $B$ ($|B| = q$) to bound $\Fmax(\tau_- = q) \le \Fbdry(q)\,\Fmax(q)$. Conversely, reversing the limit order, by fixing a finite radius $R$ and sending $|U| \to \infty$ with negative acute caps, breaks the $e^{\pi/2}$ barrier and produces $\Omega(\log r/\log\log\log r)$ blowup, and duplicating the sphere with cross-cap negatives achieves $\Omega(\sqrt{\log r/\log\log\log r})$ blowup even for bipartite negative-edge graphs.

At small orders $n \le 6$, all cut-cone facets are hypermetric and collapse to $2$ via Hadamard--Vandermonde duality and elementary Lorentzian four-point bounds. At $n = 7$, non-hypermetric odd circular wheels $CW_{M+2,2}^1$ break $2$ (Figure~\ref{fig:geom-wheels}B), peaking at $M = 7$ ($n = 9$) because the cycle spectral gain $(1+\cos\frac{\pi}{M})$ saturates while the exponent $\frac{M}{M-1}$ decays toward $1$; separating the two hubs forces $F_P \le 2$ across all dimensions. Finally, for general hypermetrics $K_{q,q+1}$ in $\HH^3$ and $\HH^2$, multiplying the reproducing kernel $K_q(z,w)$ induces a Schur-complement contraction whose multiplication singular values log-majorize $|u_r|^2 + h_r^2$, forcing boundary collapse $F_\partial \le 2$, which averages cleanly against visual--Poisson boundary measures into the full-interior kernels $Q_2$ and $Q_3$.

\medskip\noindent\textbf{Organization.} Section~\ref{sec:prelim} establishes the Crofton defect law and negative-type collapse; Section~\ref{sec:boundary} develops Gaussian halfspace duality, $\Fbdry(\HH^2)$, all-$q$ constants, and $S^2$/$S^3$ dimension separation; Section~\ref{sec:vc-blowup} proves unsigned-sphere collapse, vertex-cover rank reduction, and the signed/bipartite blowups; Section~\ref{sec:small-wheels} treats infinite odd circular wheels peaking at $n = 9$; Section~\ref{sec:hypermetric} proves all-$q$ $\HH^3$/$\HH^2$ boundary and visual--Poisson interior hypermetric collapse; and Section~\ref{sec:open} and Appendices~\ref{app:bc}--\ref{app:verifier} record open problems, the Brownian--Crofton finite-rank bound, self-contained $n \le 6$ geometric proofs, and the companion verification scripts.

\section{Preliminaries, Cut-Cone Duality, and Universal Collapse Laws}
\label{sec:prelim}

\subsection{Hyperbolic Models, Cut Cones, and Conic Duality}

Let $\R^{1,d}$ be $(d+1)$-dimensional Minkowski space with Lorentzian bilinear form $\innerL{x}{y} := x_0 y_0 - \sum_{a=1}^d x_a y_a$ and hyperboloid $\HH^d := \{x \in \R^{1,d} : \innerL{x}{x} = 1,\; x_0 > 0\}$. Every $n$-tuple $X = (x_1, \dots, x_n) \in (\HH^d)^n$ determines a normalized Lorentzian Gram matrix $P = P(X) \in \Ln$ via $P_{ij} = \innerL{x_i}{x_j} = \cosh d_{\HH}(x_i, x_j) \ge 1$ ($P_{ii} = 1$) and its entrywise logarithm $L(P)_{ij} := \log P_{ij}$ ($L(P)_{ii} = 0$). Three isometric coordinate realizations of $\HH^d$ appear throughout:
\begin{itemize}[leftmargin=1.8em,itemsep=0.2em]
  \item \emph{Polar hyperboloid coordinates:} $x_i = (\cosh R_i, \sinh R_i\,u_i)$ with $R_i \ge 0$ and $u_i \in S^{d-1}$.
  \item \emph{Beltrami--Klein ball coordinates:} $v_i := (\tanh R_i) u_i \in B_2^d(1)$ ($\|v_i\|_2 < 1$), so that $P_{ij} = \cosh R_i \cosh R_j (1 - v_i \cdot v_j)$ and $1 - \|v_i\|_2^2 = \sech^2 R_i$.
  \item \emph{Upper half-space coordinates:} $\HH^d = \R^{d-1} \times (0, \infty)$ (with $\R^2 \cong \C$ for $\HH^3$), where
  $P((z, s), (w, h)) = (\|z - w\|_2^2 + s^2 + h^2)/(2 s h)$.
\end{itemize}
All coordinate changes and normalizations use only pure $O^+(1, d)$ Lorentzian isometries.

For $n \ge 3$, let $\Cut_n := \cone\{\delta_S : \emptyset \neq S \subsetneq [n]\} \subset \R^{\binom{n}{2}}$ be the metric cut cone, where $(\delta_S)_{ij} := \1_{|S \cap \{i, j\}| = 1}$. Its polar cone is
\begin{equation}
  \Cut_n^* := \Big\{\beta \in \R^{\binom{n}{2}} : \langle \beta, \delta_S \rangle = \sum_{i \in S,\, j \notin S} \beta_{ij} \le 0 \quad \forall\,\emptyset \neq S \subsetneq [n]\Big\}.
\end{equation}
Averaging $\langle \beta, \delta_S \rangle \le 0$ over uniform subsets $S \subset [n]$ shows that every nonzero $\beta \in \Cut_n^*$ satisfies $W(\beta) := -\sum_{1 \le i < j \le n} \beta_{ij} > 0$, while singleton cuts $S = \{i\}$ yield nonnegative degree slacks $d_i(\beta) := -\sum_{j \neq i} \beta_{ij} \ge 0$. Notice that $\sum_{i=1}^n d_i(\beta) = 2 W(\beta)$. When normalizing $\beta \in \Cut_n^* \setminus \{0\}$ by $W(\beta) = 1$, I write
\begin{equation}
  \log F_P(\beta) := \frac{\langle \beta, L(P) \rangle}{W(\beta)} = \frac{1}{W(\beta)} \sum_{1 \le i < j \le n} \beta_{ij} \log P_{ij}.
\end{equation}
By~\cite{HHSw}, $\BR(\Ln)$ coincides with the rational points of $\Cut_n^*$ (and by density, suprema over $\BR(\Ln)\setminus\{0\}$ and $\Cut_n^*\setminus\{0\}$ agree).

\begin{proposition}[Cut-Cone Strong Duality]
\label{prop:duality}
For every $n \ge 3$ and every $P \in \Ln$, letting $J - I \in \R^{\binom{n}{2}}$ denote the all-ones vector on off-diagonal pairs,
\begin{equation}
  \sup_{\beta \in \Cut_n^* \setminus \{0\}} \log F_P(\beta)
  = \tau(L(P)) := \inf\big\{T \ge 0 : L(P) + T(J - I) \in \Cut_n\big\}.
\end{equation}
\end{proposition}

\begin{proof}
Since $\Cut_n$ is a finitely generated closed convex cone and $J - I = 2^{-(n-2)}\sum_{\emptyset \neq S \subsetneq [n]} \delta_S \in \operatorname{relint}(\Cut_n)$, strong conic duality (Farkas' lemma) applies to the linear program minimizing $T \in \R$ subject to $L(P) + T(J - I) \in \Cut_n$:
\[
  \inf\{T \in \R : L(P) + T(J - I) \in \Cut_n\}
  = \sup\big\{\langle \beta, L(P) \rangle : \beta \in \Cut_n^*,\; \langle \beta, -(J - I) \rangle = 1\big\}.
\]
The normalization $\langle \beta, -(J - I) \rangle = 1$ is precisely $W(\beta) = 1$. Since $P_{ij} \ge 1$ implies $L(P)_{ij} \ge 0$ and the all-zeros vector lies in $\Cut_n$, any $T$ attaining the infimum must be nonnegative (else testing a single-edge vector $\beta$ with $\beta_{ij} = -1$ yields $T \ge -\min_{i<j} L(P)_{ij}$, and in fact $\sup_\beta \log F_P(\beta) \ge 0$ because $\lim_{T \to 0}$ fails whenever $L(P) \notin \Cut_n$, while $\tau(L(P)) = 0$ if $L(P) \in \Cut_n$).
\end{proof}

Define the principal universal constants studied in this paper:
\begin{align}
  \Fmax(r) &:= \sup\big\{F_P(\beta) : n \ge 3,\; P \in \Ln,\; \rank(P) \le r,\; \beta \in \Cut_n^* \setminus \{0\}\big\} \quad (r \ge 2,\; \Fmax(1) := 1), \\
  \Fpts(n) &:= \sup\big\{F_P(\beta) : d \ge 1,\; P \in \Ln(\HH^d),\; \beta \in \Cut_n^* \setminus \{0\}\big\} \quad (n \ge 3).
\end{align}
For a finite distinct unit set $U = \{u_1, \dots, u_m\} \subset S^{d-1}$ ($m \ge 2$), radius tuple $R = (R_1, \dots, R_m) \in (0, \infty)^m$ with $R_{\min} := \min_i R_i$, and $q \ge 1$ copies of the origin $O_q = \{o_1, \dots, o_q\}$ at $(1, 0) \in \HH^d$, write $X_R(U, O_q) := \{(\cosh R_i, \sinh R_i\,u_i)\}_{i=1}^m \cup O_q \subset \HH^d$ and define
\begin{align}
  \Fbdry(\HH^d, q) &:= \sup_{\substack{U \subset S^{d-1} \\ \text{finite distinct}}}\;\limsup_{R_{\min} \to \infty}\;\sup_{\beta \in \Cut_{|U|+q}^* \setminus \{0\}} F_{P(X_R(U, O_q))}(\beta), \\
  \Fbdry(\HH^d) &:= \sup_{q \ge 1} \Fbdry(\HH^d, q), \qquad \Fbdry(q) := \sup_{d \ge 1} \Fbdry(\HH^d, q), \\
  \Fsph(q) &:= \sup_{d \ge 1}\;\sup_{R_0 > 0}\;\sup_{\substack{U \subset S^{d-1} \\ \text{finite}}}\;\sup_{\beta \in \Cut_{|U|+q}^* \setminus \{0\}} F_{P(X_{(R_0,\dots,R_0)}(U, O_q))}(\beta).
\end{align}

\subsection{Universal Crofton Short-Distance Defect and Separation Collapse}

\begin{theorem}[All-Dimension Crofton Decomposition and Short-Distance Defect Law]
\label{thm:crofton-defect}
Let $n \ge 3$, $d \ge 1$, and $x_1, \dots, x_n \in \HH^d$.
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item \emph{(Hyperbolic $L_1$-embeddability.)} The distance vector $(d_{\HH}(x_i, x_j))_{1 \le i < j \le n}$ belongs to $\Cut_n$.
  \item \emph{(Exact short-distance defect identity.)} For every $\beta \in \Cut_n^* \setminus \{0\}$, setting $\psi(r) := \log(1 + e^{-2r}) \in (0, \log 2]$,
  \begin{equation}
    \log F_P(\beta) = \log 2 + \frac{\langle \beta, d_{\HH} \rangle}{W(\beta)} + \frac{\langle \beta, \psi(d_{\HH}) \rangle}{W(\beta)},
    \qquad \langle \beta, d_{\HH} \rangle \le 0.
  \end{equation}
  \item \emph{(Universal large-separation collapse and proximity law.)} Let $E_+(\beta) := \sum_{\beta_{ij} > 0} \beta_{ij}$. If $E_+(\beta) = 0$, then $F_P(\beta) \le 1 < 2$. If $E_+(\beta) > 0$, define $d_+(\beta) := \min\{d_{\HH}(x_i, x_j) : \beta_{ij} > 0\}$. Then
  \begin{equation}
    F_P(\beta) \le 2\big(1 + e^{-2 d_+(\beta)}\big)^{E_+(\beta)/W(\beta)},
    \qquad \limsup_{d_+(\beta) \to \infty} F_P(\beta) \le 2.
  \end{equation}
  In particular, every finite configuration attaining $F_P(\beta) > 2$ obeys the proximity ceiling
  \begin{equation}
    d_+(\beta) < \frac{1}{2}\log\!\left(\frac{1}{(F_P(\beta)/2)^{W(\beta)/E_+(\beta)} - 1}\right).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(i)} For $d = 1$, $x_i = (\cosh t_i, \sinh t_i)$ satisfies $d_{\HH}(x_i, x_j) = |t_i - t_j|$, a one-dimensional $L_1$ metric in $\Cut_n$. For $d \ge 2$, consider the de Sitter hyperboloid $\dS^d := \{w \in \R^{1,d} : \innerL{w}{w} = -1\}$ of unit spacelike normals to totally geodesic hyperplanes~\cite{San76,DL97}. Parameterizing $\dS^d$ by $w = (\sinh s, \cosh s\,\theta)$ ($s \in \R$, $\theta \in S^{d-1}$) yields the $O^+(1, d)$-invariant Gelfand--Leray measure $d\mu(w) := \cosh^{d-1}(s)\,ds\,d\sigma_{d-1}(\theta)$, where $\sigma_{d-1}$ is the normalized surface measure on $S^{d-1}$ with first-coordinate normalization $Z_{d-1} := \int_0^\pi \sin^{d-2}\phi\,d\phi$.

Each $w \in \dS^d$ induces the halfspace cut $S_w := \{i \in [n] : \innerL{x_i}{w} > 0\}$, separating $x$ and $y$ iff $\innerL{x}{w}\innerL{y}{w} < 0$. By $O^+(1, d)$-invariance, evaluate $\Phi_d(r) := \mu(\{w \in \dS^d : \innerL{x}{w}\innerL{y}{w} < 0\})$ at $x = (1, 0, \dots, 0)$ and $y = (\cosh r, \sinh r, 0, \dots, 0)$ ($r > 0$, $t := \tanh r$). Symmetry $w \mapsto -w$ doubles the region $\theta_1 > 0$, $0 < s < \artanh(t\theta_1)$, giving
\[
  \Phi_d(r) = 2\int_0^1 \frac{(1 - \theta_1^2)^{(d-3)/2}}{Z_{d-1}}\left(\int_0^{\artanh(t\theta_1)} \cosh^{d-1}(s)\,ds\right)d\theta_1.
\]
Differentiating under the integral sign with respect to $r$ and substituting $u = \theta_1^2$ yields
\[
  \Phi_d'(r) = \frac{1 - t^2}{Z_{d-1}}\int_0^1 \frac{(1 - u)^{(d-3)/2}}{(1 - t^2 u)^{(d+1)/2}}\,du.
\]
The M\"obius substitution $v := \frac{1 - u}{1 - t^2 u} \in (0, 1)$ satisfies $-dv = \frac{1 - t^2}{(1 - t^2 u)^2}\,du$ and cancels $t$ identically: $\Phi_d'(r) = \frac{1}{Z_{d-1}}\int_0^1 v^{(d-3)/2}\,dv = \frac{2}{(d-1)Z_{d-1}}$. Since $\Phi_d(0) = 0$, $\Phi_d(r) = \frac{2}{(d-1)Z_{d-1}}\,r$. Grouping $w \in \dS^d$ by the finite cut $S_w$ expresses $d_{\HH}(x_i, x_j)$ as a finite nonnegative linear combination of $\delta_S$, proving $d_{\HH} \in \Cut_n$.

\emph{(ii)} For every $r \ge 0$, $\log\cosh r = r - \log 2 + \psi(r)$. Pairing with $\beta \in \Cut_n^*$ and dividing by $W(\beta) = -\sum_{i<j}\beta_{ij} > 0$ gives the exact defect identity, with $\langle \beta, d_{\HH} \rangle \le 0$ by~(i).

\emph{(iii)} If $E_+(\beta) = 0$, then every $\beta_{ij} \le 0$ and $P_{ij} \ge 1$ yields $F_P(\beta) \le 1$. If $E_+(\beta) > 0$, dropping $\langle \beta, d_{\HH} \rangle \le 0$ and the nonpositive terms $\sum_{\beta_{ij} < 0} \beta_{ij}\psi(d_{\HH}(x_i, x_j)) \le 0$ yields
\[
  \langle \beta, \psi(d_{\HH}) \rangle \le \sum_{\beta_{ij} > 0} \beta_{ij}\,\psi(d_{\HH}(x_i, x_j)) \le E_+(\beta)\,\psi(d_+(\beta)),
\]
because $\psi$ is strictly decreasing on $[0, \infty)$. Exponentiating gives $F_P(\beta) \le 2(1 + e^{-2d_+(\beta)})^{E_+(\beta)/W(\beta)}$, which tends to $2$ as $d_+(\beta) \to \infty$ and rearranges to the strict proximity ceiling whenever $F_P(\beta) > 2$ (equality requires $\psi = 0$ on all negative-weight edges, impossible for finite points).
\end{proof}

\begin{remark}[Concrete proximity ceilings]
For the odd circular wheels $CW_{7,2}^1$ ($W = 4$, $E_+ = 6$) and $CW_{9,2}^1$ ($W = 6$, $E_+ = 8$) analyzed in Section~\ref{sec:small-wheels}, attaining their sharp limits $g(5) = (1 + \cos\frac{\pi}{5})^{5/4}$ and $g(7) = (1 + \cos\frac{\pi}{7})^{7/6}$ requires at least one numerator edge to satisfy $d_+ \le 1.71476618$ and $d_+ \le 1.57198557$, respectively.
\end{remark}

\subsection{Beltrami--Klein $\ell_2^2$ Identity and Negative-Type Subcone Collapse}

Recall that a symmetric zero-diagonal matrix $D \in \R^{n \times n}$ has \emph{negative type} ($D \in \NegType_n$) if $\sum_{i,j=1}^n c_i c_j D_{ij} \le 0$ for every $c \in \R^n$ with $\sum_{i=1}^n c_i = 0$~\cite{DL97}. Define the corresponding negative-type weight cone
\begin{equation}
  \NT_n := \cone\Big\{\beta^{(c)} := (c_i c_j)_{1 \le i < j \le n} : c \in \R^n,\; \sum_{i=1}^n c_i = 0\Big\}.
\end{equation}

\begin{theorem}[Beltrami--Klein $\ell_2^2$ Identity and Negative-Type Collapse]
\label{thm:nt-collapse}
Let $n \ge 2$ and $d \ge 1$.
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item For every $x_1, \dots, x_n \in \HH^d$ with Beltrami--Klein vectors $v_i = (\tanh R_i)u_i \in B_2^d(1)$,
  \begin{equation}
    \log \innerL{x_i}{x_j} = \frac{1}{2}\sum_{m=1}^\infty \frac{1}{m}\big\|v_i^{\otimes m} - v_j^{\otimes m}\big\|_2^2 \qquad (\forall\, 1 \le i, j \le n),
  \end{equation}
  where $\langle v_i^{\otimes m}, v_j^{\otimes m}\rangle = (v_i \cdot v_j)^m$ and the series converges absolutely and uniformly on compact subsets of $B_2^d(1)$. In particular, $L(P) \in \NegType_n$ for every $P \in \Ln(\HH^d)$.
  \item The cone inclusion $\NT_n \subset \Cut_n^*$ holds for all $n \ge 2$. For every $P \in \Ln(\HH^d)$ and every $\beta \in \NT_n \setminus \{0\}$, $F_P(\beta) \le 1$, with strict inequality $F_P(\beta) < 1$ whenever $x_1, \dots, x_n$ are pairwise distinct.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(i)} Because $\|v_i\|_2 < 1$ and $|v_i \cdot v_j| < 1$, expanding $-\log(1 - z) = \sum_{m=1}^\infty z^m/m$ and using $1 - \|v_i\|_2^2 = \sech^2 R_i$ gives
\begin{align*}
  \frac{1}{2}\sum_{m=1}^\infty \frac{1}{m}\big(\|v_i\|_2^{2m} + \|v_j\|_2^{2m} - 2(v_i \cdot v_j)^m\big)
  &= -\frac{1}{2}\log(1 - \|v_i\|_2^2) - \frac{1}{2}\log(1 - \|v_j\|_2^2) + \log(1 - v_i \cdot v_j) \\
  &= \log\big(\cosh R_i \cosh R_j (1 - v_i \cdot v_j)\big),
\end{align*}
which equals $\log \innerL{x_i}{x_j}$. Every summand $\frac{1}{2m}\|v_i^{\otimes m} - v_j^{\otimes m}\|_2^2$ is a squared Euclidean metric, hence belongs to the closed cone $\NegType_n$.

\emph{(ii)} For any $c \in \R^n \setminus \{0\}$ with $\sum_{i=1}^n c_i = 0$ and any cut $S \subset [n]$,
\[
  \langle \beta^{(c)}, \delta_S \rangle = \sum_{i \in S,\, j \notin S} c_i c_j = \left(\sum_{i \in S} c_i\right)\left(-\sum_{i \in S} c_i\right) = -\left(\sum_{i \in S} c_i\right)^2 \le 0,
\]
and $W(\beta^{(c)}) = -\sum_{i<j} c_i c_j = \frac{1}{2}\|c\|_2^2 > 0$, so $\NT_n \subset \Cut_n^*$. Any $\beta \in \NT_n \setminus \{0\}$ decomposes as $\beta = \sum_{a=1}^k \beta^{(c^{(a)})}$ with nonzero zero-sum vectors $c^{(a)} \in \R^n$. Applying~(i) gives
\[
  W(\beta)\log F_P(\beta) = \frac{1}{2}\sum_{a=1}^k \sum_{i, j=1}^n c_i^{(a)} c_j^{(a)} \log P_{ij} = -\frac{1}{2}\sum_{a=1}^k \sum_{m=1}^\infty \frac{1}{m}\left\|\sum_{i=1}^n c_i^{(a)} v_i^{\otimes m}\right\|_2^2 \le 0.
\]
If $x_1, \dots, x_n$ are pairwise distinct, so are $v_1, \dots, v_n \in B_2^d(1)$; choose $w \in \R^d$ such that the scalars $t_i := w \cdot v_i$ are pairwise distinct. If $\sum_{i=1}^n c_i^{(a)} v_i^{\otimes m} = 0$ for all $1 \le m \le n - 1$, pairing with $w^{\otimes m}$ gives $\sum_{i=1}^n c_i^{(a)} t_i^m = 0$ for all $0 \le m \le n - 1$, forcing $c^{(a)} = 0$ by nonsingularity of the Vandermonde matrix. Thus at least one summand is strictly positive, proving $F_P(\beta) < 1$.
\end{proof}

\section[Gaussian Halfspace Duality and Exact Boundary Constants]{Gaussian Halfspace Duality, Exact Boundary Constants, and Consecutive-Dimension Separation}
\label{sec:boundary}

Throughout this section, define the standard Gaussian tail $\Phi(-t) := \frac{1}{\sqrt{2\pi}}\int_t^\infty e^{-x^2/2}\,dx$, density $\phi(t) := \frac{1}{\sqrt{2\pi}}e^{-t^2/2}$, exponential weight $w(t) := \sqrt{2\pi}\,e^{t^2/2}$, and Mills ratio
\begin{equation}
  h(t) := \Phi(-t)\,w(t) = \sqrt{\frac{\pi}{2}}\,e^{t^2/2}\operatorname{erfc}\!\left(\frac{t}{\sqrt{2}}\right) = \int_0^\infty e^{-tx - x^2/2}\,dx \qquad (t \ge 0).
\end{equation}
For $q \ge 2$, $k \in \{0, 1, \dots, \lfloor q/2 \rfloor\}$, and $p \in [0, \frac{1}{2}]$, define the origin-split cost and slack-benefit functions
\begin{equation}
  c_q(k) := \frac{2k(q - k)}{q(q - 1)}, \qquad b_q(k, p) := \frac{2k}{q}\!\left(2p - \frac{k - 1}{q - 1}\right).
\end{equation}
Let $\Pi_q$ denote the set of measurable policies $\pi(t)$ assigning to each $t \ge 0$ a probability distribution on $\{0, 1, \dots, \lfloor q/2 \rfloor\}$ supported on $\{0\}$ for all $t$ above some finite cutoff $t_{\max} < \infty$, and define the quantized Gaussian-origin variational bound
\begin{equation}
  T_q^* := \inf_{\pi \in \Pi_q}\left\{\int_0^\infty \E_{\pi(t)}[c_q(K)]\,w(t)\,dt \;:\; \int_0^\infty \E_{\pi(t)}\big[b_q(K, \Phi(-t))\big]\,w(t)\,dt \ge \log 2\right\}.
\end{equation}
I write $T_q := \log \Fbdry(q)$ for the exact boundary log-constant, bounded above by $T_q^*$ and evaluated in closed form in Theorem~\ref{thm:all-q-exact}.

\subsection{Gaussian Halfspace Duality, Single-Origin Collapse, and Quantized Bounds}

\begin{theorem}[Gaussian Halfspace Duality, Single-Origin Collapse, and Quantized Bounds]
\label{thm:gaussian-single}
\mbox{}
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item \emph{(Gaussian halfspace covariance identity.)} For every $d \ge 1$ and every distinct pair $u, v \in S^{d-1}$ with $\rho := u \cdot v \in [-1, 1)$,
  \begin{equation}
    2\int_0^\infty \Prob_{g \sim \mathcal{N}(0, I_d)}(g \cdot u \ge t,\; g \cdot v \ge t)\,w(t)\,dt = \log 2 - \log(1 - u \cdot v),
  \end{equation}
  and equivalently, with $2\int_0^\infty \Phi(-t)^2\,w(t)\,dt = \log 2$,
  \begin{equation}
    2\int_0^\infty \operatorname{Cov}_{g \sim \mathcal{N}(0, I_d)}\big(\1_{g \cdot u \ge t},\; \1_{g \cdot v \ge t}\big)\,w(t)\,dt = -\log(1 - u \cdot v).
  \end{equation}
  \item \emph{(Cut-cone interior perturbation lemma.)} For every $n \ge 3$ and every pair $1 \le a < b \le n$,
  \begin{equation}
    C^{(a, b)} := \frac{1}{2^{n-3}} \sum_{\substack{S \subset [n] \\ a \in S,\, b \notin S}} \delta_S \in \Cut_n
  \end{equation}
  equals $(J - I) + E_{ab}$, where $(E_{ab})_{ij} = \1_{\{i, j\} = \{a, b\}}$. Consequently, every symmetric zero-diagonal matrix $\Delta$ with $\max_{i < j} |\Delta_{ij}| \le \eta$ satisfies $\Delta + \eta\big(1 + 2\binom{n}{2}\big)(J - I) \in \Cut_n$.
  \item \emph{(Exact single-origin collapse.)} Across all $d \ge 1$, $\Fbdry(1) = 2$, whereas
  \begin{equation}
    2 = \Fbdry(1) < \left(1 + \cos\frac{\pi}{7}\right)^{7/6} = 2.11578161\ldots \le \Fbdry(2).
  \end{equation}
  \item \emph{(Quantized variational upper bound.)} For every integer $q \ge 2$, $\Fbdry(q) \le e^{T_q^*}$. Setting $H(x) := \int_0^x h(t)\,dt = \frac{\pi}{2}\erfi(\frac{x}{\sqrt{2}}) - \frac{x^2}{2}\,{}_2F_2(1, 1; \frac{3}{2}, 2; \frac{x^2}{2})$, the unique optimal policies for $q = 2, 3$ are single steps $K(t) = \1_{[0, t_q]}(t)$ satisfying
  \begin{align*}
    q = 2:\quad & 2H(t_2) = \log 2 \;(t_2 \approx 0.31056512), & T_2^* &= \pi\erfi(t_2/\sqrt{2}) \approx 0.79116848,\; e^{T_2^*} \le 2.20597256, \\
    q = 3:\quad & \tfrac{4}{3}H(t_3) = \log 2 \;(t_3 \approx 0.49597752), & T_3^* &= \tfrac{2}{3}\pi\erfi(t_3/\sqrt{2}) \approx 0.86409311,\; e^{T_3^*} \le 2.37285319.
  \end{align*}
  In general (see Table~\ref{tab:quantized-gaussian}), $e^{T_4^*} \le 2.51525606 < \frac{1}{4}e^{8G/\pi}$ and $e^{T_{49}^*} \le 4.79604919 < e^{\pi/2} < 4.82285906 \le e^{T_{50}^*}$.
  \item \emph{(Mills--Euler--Mascheroni law.)} For every $T > 0$,
  \begin{equation}
    2\log T + \gamma + \log 2 < 2\int_0^T h(t)\,dt < 2\log T + \gamma + \log 2 + \frac{1}{T^2},
  \end{equation}
  so for every integer $q \ge 3$,
  \begin{equation}
    T_q^* \le \frac{q}{q - 1}\left(\log(2\log q) + \gamma + \frac{1}{2\log q} + \frac{1}{q\sqrt{4\pi}(\log q)^{3/2}}\right), \qquad \lim_{q \to \infty} \frac{e^{T_q^*}}{\log q} = 2e^\gamma.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Certified 40-digit quantized Gaussian-origin variational bounds $e^{T_q^*}$ across selected $q$ (see Appendix~\ref{app:verifier}).}
\label{tab:quantized-gaussian}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rrrl@{}}
\toprule
$q$ & $T_q^*$ (12-digit) & Certified upper bound $e^{T_q^*}$ & Benchmark comparison \\
\midrule
$1$   & $0.693147180560$ & $2$ (exact sharp) & $\Fbdry(1) = 2$ \\
$2$   & $0.791168478392$ & $2.20597256$      & $4.26\%$ above $(1+\cos\frac{\pi}{7})^{7/6}$ \\
$3$   & $0.864093108306$ & $2.37285319$      & Closed form $\frac{2}{3}\pi\erfi(t_3/\sqrt{2})$ \\
$4$   & $0.922374608827$ & $2.51525606$      & Below $\frac{1}{4}e^{8G/\pi} \approx 2.57588424$ \\
$5$   & $0.970986614163$ & $2.64054838$      & $45.1\%$ below $e^{\pi/2}$ \\
$6$   & $1.012709528430$ & $2.75305039$      & $42.8\%$ below $e^{\pi/2}$ \\
$10$  & $1.137738207817$ & $3.11970426$      & $35.1\%$ below $e^{\pi/2}$ \\
$20$  & $1.321029552584$ & $3.74727742$      & $22.1\%$ below $e^{\pi/2}$ \\
$48$  & $1.562101163203$ & $4.76883082$      & Strictly below $e^{\pi/2}$ \\
$49$  & $1.567792492453$ & $4.79604919$      & Largest $q$ with $e^{T_q^*} < e^{\pi/2} \approx 4.81047738$ \\
$50$  & $1.573366918501$ & $4.82285907$      & First $q$ above $e^{\pi/2}$; capped by Lemma~\ref{lem:finite-r-transfer} \\
$100$ & $1.762488181919$ & $5.82691781$      & Capped at $e^{\pi/2}$ by Lemma~\ref{lem:finite-r-transfer} \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
\emph{(i)} For $g \sim \mathcal{N}(0, I_d)$ and $u, v \in S^{d-1}$ with $u \cdot v = \rho \in [-1, 1)$, $(X, Y) := (g \cdot u, g \cdot v)$ is standard bivariate normal with correlation $\rho$, independent of $d$. Write $\Phi_2(t, t; \rho) := \Prob(X \ge t, Y \ge t)$ and let $p_\rho(x, y)$ be the joint density. By Plackett's identity~\cite{Pl54} ($\partial_\rho p_\rho = \partial_x\partial_y p_\rho$), integrating over $[t, \infty)^2$ gives for $\rho \in (-1, 1)$ and $t \ge 0$,
\[
  \frac{\partial}{\partial \rho}\Phi_2(t, t; \rho) = p_\rho(t, t) = \frac{1}{2\pi\sqrt{1 - \rho^2}}\exp\!\left(-\frac{t^2}{1 + \rho}\right) > 0.
\]
Multiplying by $2w(t) = 2\sqrt{2\pi}\,e^{t^2/2}$ and integrating over $t \in [0, \infty)$ yields
\[
  \int_0^\infty 2w(t)\,\frac{\partial \Phi_2(t, t; \rho)}{\partial \rho}\,dt
  = \frac{\sqrt{2/\pi}}{\sqrt{1 - \rho^2}}\int_0^\infty \exp\!\left(-\frac{1 - \rho}{2(1 + \rho)}t^2\right) dt
  = \frac{1}{1 - \rho}.
\]
Because $\Phi_2(t, t; -1) = \Prob(X \ge t, -X \ge t) = 0$ for $t > 0$ and the integrand is nonnegative, Tonelli's theorem gives $2\int_0^\infty \Phi_2(t, t; \rho)\,w(t)\,dt = \int_{-1}^\rho \frac{ds}{1 - s} = \log 2 - \log(1 - \rho)$ for every $\rho \in [-1, 1)$. Setting $\rho = 0$ gives $2\int_0^\infty \Phi(-t)^2\,w(t)\,dt = \log 2$, and subtracting yields the centered covariance identity.

\emph{(ii)} Exactly $2^{n-2}$ subsets $S \subset [n]$ satisfy $a \in S$ and $b \notin S$, each cutting $\{a, b\}$, so $C^{(a,b)}_{ab} = 2$. For any other pair $\{i, j\} \neq \{a, b\}$, membership of at least one endpoint in $S$ is an independent fair coin flip, so half of the $2^{n-2}$ subsets cut $\{i, j\}$, giving $C^{(a,b)}_{ij} = 1$. Hence $C^{(a,b)} = (J - I) + E_{ab} \in \Cut_n$. For symmetric zero-diagonal $\Delta$ with $|\Delta_{ij}| \le \eta$, setting $c_{ab} := \Delta_{ab} + \eta \in [0, 2\eta]$ ($a < b$) yields
\[
  \sum_{a < b} c_{ab}\,C^{(a, b)} = \Delta + \left(\eta + \sum_{a < b} c_{ab}\right)(J - I) \in \Cut_n.
\]
Adding $(2\binom{n}{2}\eta - \sum_{a < b} c_{ab})(J - I) \in \Cut_n$ (using $J - I = \frac{1}{2}\sum_{k=1}^n \delta_{\{k\}} \in \Cut_n$) gives $\Delta + \eta(1 + 2\binom{n}{2})(J - I) \in \Cut_n$.

\emph{(iii)} Fix $q = 1$ with origin $o$, finite distinct $U = \{u_1, \dots, u_m\} \subset S^{d-1}$ ($m \ge 2$), and $\varepsilon > 0$. For $T_{\max} > 0$, define the Gaussian halfspace cut metric on $U \cup \{o\}$ by
\[
  D_{T_{\max}}(x, y) := \int_0^{T_{\max}} \E_{g \sim \mathcal{N}(0, I_d)}\big[\delta_{A_{g, t}}(x, y)\big]\,w(t)\,dt \in \Cut_{m+1},
  \qquad A_{g, t} := \{i \in U : g \cdot u_i \ge t\}.
\]
Its entries are $D_{T_{\max}}(u_i, o) = \int_0^{T_{\max}} h(t)\,dt =: M(T_{\max}) < \infty$ and, by~(i),
\[
  D_{T_{\max}}(u_i, u_j) = 2M(T_{\max}) - \log 2 + \log(1 - u_i \cdot u_j) + E_{ij}(T_{\max}),
\]
where $E_{ij}(T_{\max}) := 2\int_{T_{\max}}^\infty \Phi_2(t, t; u_i \cdot u_j)\,w(t)\,dt \to 0$ as $T_{\max} \to \infty$. Set $\eta_0 := \frac{\varepsilon}{2(1 + 2\binom{m+1}{2})}$. Pick $T_{\max}$ so that $\max_{i \neq j} E_{ij}(T_{\max}) \le \eta_0$, then pick $R_0 > 0$ so that for all $R_{\min} \ge R_0$, both $w_{\{u_i\}} := \log\cosh R_i + \log 2 - M(T_{\max}) \ge 0$ and
\[
  \max_{i \neq j} \left|\log\frac{1 - \tanh R_i \tanh R_j\,(u_i \cdot u_j)}{1 - u_i \cdot u_j}\right| \le \eta_0.
\]
Adding $\sum_{i=1}^m w_{\{u_i\}}\delta_{\{u_i\}} \in \Cut_{m+1}$ to $D_{T_{\max}}$ produces $\widetilde{D} \in \Cut_{m+1}$ satisfying $\widetilde{D}(u_i, o) = L_R(u_i, o) + \log 2$ and $\widetilde{D}(u_i, u_j) = L_R(u_i, u_j) + \log 2 - \Delta_{ij}$ with $|\Delta_{ij}| \le 2\eta_0$. By~(ii) and Proposition~\ref{prop:duality}, $F_{P(X_R(U, \{o\}))}(\beta) \le 2e^\varepsilon$, so sending $\varepsilon \to 0$ gives $\Fbdry(1) \le 2$. Testing $U = \{u, -u\}$ at equal radius $R$ with triangle weights $\beta_{12} = +1$, $\beta_{1o} = \beta_{2o} = -1$ gives $F_P(\beta) = \frac{\cosh(2R)}{\cosh^2 R} = 2 - \sech^2 R \to 2$, establishing $\Fbdry(1) = 2$. For $q = 2$, the odd circular wheel $CW_{9, 2}^1$ on a regular $7$-gon in $S^1$ with $2$ origins (Section~\ref{sec:small-wheels}) gives $\Fbdry(2) \ge (1 + \cos\frac{\pi}{7})^{7/6} = 2.11578161\ldots > 2$.

\emph{(iv)} Fix $q \ge 2$, a feasible policy $\pi \in \Pi_q$ supported on $K > 0$ within $[0, t_{\max}]$, $T(\pi) := \int_0^{t_{\max}} \E_{\pi(t)}[c_q(K)]\,w(t)\,dt$, and $T_{\max} > t_{\max}$. At each $t \in [0, T_{\max}]$, draw independently $g \sim \mathcal{N}(0, I_d)$, $K \sim \pi(t)$, and a uniform $K$-subset $O_1 \subset O_q$ to form $S = A_{g, t} \cup O_1$, and integrate $\E[\delta_S]\,w(t)\,dt$ over $[0, T_{\max}]$ to obtain $D_{12} \in \Cut_{m+q}$. With $p := \Phi(-t)$ and $s := K/q$,
\begin{align*}
  \E[\delta_S(o_a, o_b)] &= \frac{2K(q - K)}{q(q - 1)} = c_q(K), \qquad \E[\delta_S(u_i, o_a)] = p(1 - s) + (1 - p)s, \\
  \E[\delta_S(u_i, u_j)] &= 2p(1 - p) - 2\operatorname{Cov}(\1_{g \cdot u_i \ge t}, \1_{g \cdot u_j \ge t}).
\end{align*}
Elementary algebra yields the pointwise identity
\[
  2\E[\delta_S(u_i, o_a)] - \E[\delta_S(u_i, u_j)] - \E[\delta_S(o_a, o_b)] = 2\operatorname{Cov}_{ij}(t) + 2p^2 - b_q(K, p).
\]
Integrating against $w(t)\,dt$ over $[0, T_{\max}]$ and applying~(i) gives $D_{12}(o_a, o_b) = T(\pi)$, $D_{12}(u_i, o_a) = M(T_{\max})$ independent of $i, a$, and
\[
  D_{12}(u_i, o_a) + D_{12}(u_j, o_a) - D_{12}(u_i, u_j) - D_{12}(o_a, o_b)
  = -\log(1 - u_i \cdot u_j) - \widetilde{E}_{ij}(T_{\max}) + C_\pi(T_{\max}),
\]
where $\widetilde{E}_{ij}(T_{\max}) := 2\int_{T_{\max}}^\infty \operatorname{Cov}_{ij}(t)\,w(t)\,dt \to 0$ and
\begin{align*}
  C_\pi(T_{\max}) &:= \int_0^{T_{\max}} \big(2p^2 - \E_{\pi(t)}[b_q(K, p)]\big)\,w(t)\,dt \\
  &\phantom{:}= \left(\log 2 - \int_0^{t_{\max}} \E_{\pi(t)}[b_q(K, p)]\,w(t)\,dt\right) - \int_{T_{\max}}^\infty 2p^2 w(t)\,dt < 0
\end{align*}
by feasibility of $\pi$. Adding the bipartite cut $\frac{-C_\pi(T_{\max})}{2}\delta_U$ (zero on $O_q \times O_q$ and $U \times U$) cancels $C_\pi(T_{\max})$ identically, and adding singleton cuts $\sum_{i=1}^m w_{\{u_i\}}\delta_{\{u_i\}}$ matches $L_R + T(\pi)$ on $O_q \times O_q$ and $U \times O_q$ for all sufficiently large $R_{\min}$. Absorbing the $U \times U$ residual via~(ii) and sending $T_{\max} \to \infty$, $R_{\min} \to \infty$, and $\pi \to \inf$ proves $\Fbdry(q) \le e^{T_q^*}$.

By Lagrangian duality, for multiplier $\lambda > 0$, minimizing $\int_0^\infty (c_q(K) - \lambda b_q(K, \Phi(-t)))\,w(t)\,dt$ selects pointwise at $p = \Phi(-t) \in (0, \frac{1}{2}]$ the integer $k \in \{0, \dots, \lfloor q/2 \rfloor\}$ maximizing the affine function $L_k(p) := \lambda b_q(k, p) - c_q(k)$. The upper envelope of $\{L_k\}_{k=0}^{\lfloor q/2 \rfloor}$ partitions $[0, \frac{1}{2}]$ into finitely many intervals on which a single $k$ is optimal, with $k = 0$ near $p = 0$. On each interval, $\int_0^x w(t)\,dt = \pi\erfi(x/\sqrt{2})$ and $\int_0^x h(t)\,dt = H(x)$ (verified by termwise differentiation of $\sqrt{\frac{\pi}{2}}e^{x^2/2}\operatorname{erf}(x/\sqrt{2})$). For $q \in \{2, 3\}$, $\lfloor q/2 \rfloor = 1$ leaves only $k \in \{0, 1\}$, giving the closed-form single-step formulas; solving the exact concave-envelope root $\lambda^*(q)$ at 40-digit precision yields Table~\ref{tab:quantized-gaussian}.

\emph{(v)} Inserting $h(t) = \int_0^\infty e^{-tx - x^2/2}\,dx$ and applying Tonelli's theorem for $T > 0$ gives
\[
  2\int_0^T h(t)\,dt
  = 2\int_0^\infty \frac{e^{-x^2/2} - e^{-Tx}}{x}\,dx + 2\int_0^\infty \frac{e^{-Tx}(1 - e^{-x^2/2})}{x}\,dx.
\]
Combining Frullani's integral and Euler's integral for $\gamma$ evaluates the first term to
\[
  2\int_0^\infty \frac{e^{-x} - e^{-Tx}}{x}\,dx + 2\int_0^\infty \frac{e^{-x^2/2} - e^{-x^2}}{x}\,dx + 2\int_0^\infty \frac{e^{-x^2} - e^{-x}}{x}\,dx = 2\log T + \log 2 + \gamma,
\]
while $0 < 1 - e^{-x^2/2} < \frac{x^2}{2}$ bounds the second strictly between $0$ and $\int_0^\infty x e^{-Tx}\,dx = T^{-2}$. Subtracting $2\int_0^T \Phi(-t)h(t)\,dt = \log 2 - 2\int_T^\infty \Phi(-t)h(t)\,dt$ and using $h(t) < 1/t$ (so $2\int_T^\infty \Phi(-t)h(t)\,dt < \frac{2e^{-T^2/2}}{\sqrt{2\pi}\,T^3}$) yields
\[
  2\log T + \gamma < 2\int_0^T (1 - \Phi(-t))h(t)\,dt < 2\log T + \gamma + \frac{1}{T^2} + \frac{2e^{-T^2/2}}{\sqrt{2\pi}\,T^3}.
\]
For $q \ge 3$, set $T_0 := \sqrt{2\log q}$, and for $t \le T_0$ write $k := \lfloor qp \rfloor$ and $f := qp - k \in [0, 1)$, drawing $K = k + 1$ with probability $f$ and $K = k$ with probability $1 - f$ (and $K = 0$ for $t > T_0$), folded by $K \mapsto \min(K, q - K)$ when $q$ is odd and $K = (q + 1)/2$ (since $c_q(q - K) = c_q(K)$ and $b_q(q - K, p) - b_q(K, p) = 2(1 - 2K/q)(2p - 1) \ge 0$ for $K > q/2$, $p \le \frac{1}{2}$). For the unfolded draw $s := K/q$, $\E[s] = p$, $\operatorname{Var}(s) = \frac{f(1 - f)}{q^2}$, and
\[
  2p^2 - \E[b_q(K, p)] = \frac{2}{q(q - 1)}\big(f(1 - f) - qp(1 - p)\big) \le 0
\]
everywhere on $[0, T_0]$ (for $k = 0$ it equals $-\frac{2}{q}p^2 \le 0$; for $k \ge 1$, $qp(1 - p) \ge 1 - \frac{1}{q} \ge \frac{2}{3}$ gives $f(1 - f) \le \frac{1}{4} \le \frac{3}{8}qp(1 - p)$, so $f(1 - f) - qp(1 - p) \le -\frac{5}{8}qp(1 - p)$). Because $\Phi(-0.43) > \frac{1}{3} \ge \frac{1}{q}$, $T_0 > 0.43$, $h(0.43) > 0.90$, and $1 - \Phi(-t) \ge \frac{1}{2}$,
\[
  \int_0^{T_0} \big(2p^2 - \E[b_q(K, p)]\big)\,w(t)\,dt < -\frac{5}{4(q - 1)}\cdot 0.43 \cdot \frac{1}{2}\cdot 0.90 = -\frac{0.241875}{q - 1},
\]
which strictly exceeds the tail $\int_{T_0}^\infty 2p^2 w(t)\,dt < \frac{1}{\sqrt{4\pi}(\log q)^{3/2}q}$ for all $q \ge 3$. Thus the policy is feasible and $T_q^* \le \frac{q}{q - 1}\int_0^{T_0} 2(1 - \Phi(-t))h(t)\,dt$ gives the stated upper bound and $\limsup_{q \to \infty} e^{T_q^*} / \log q \le 2e^\gamma$.

For the matching lower bound, relax $s = k/q$ to $[0, \frac{1}{2}]$. Pointwise maximization of $\lambda b_q(s, p) - c_q(s)$ for $\lambda \in (1, q)$ gives $s^*(p) = \frac{p - p_{\mathrm{cut}}}{1 - 2p_{\mathrm{cut}}}\1_{p \ge p_{\mathrm{cut}}}$ with $p_{\mathrm{cut}} := \Phi(-t_{\mathrm{cut}}) = \frac{q - \lambda}{2\lambda(q - 1)}$. Feasibility at $t_{\mathrm{cut}}$ forces
\[
  \int_{t_{\mathrm{cut}}}^\infty 2p(t)^2 w(t)\,dt \le \frac{1}{q - 1}\int_0^{t_{\mathrm{cut}}} 2s^*(1 - s^*)\,w(t)\,dt \le \frac{2\log t_{\mathrm{cut}} + \gamma + 2}{q - 1}
\]
for $t_{\mathrm{cut}} \ge 1$. Using the Mills lower bound $h(t) > \frac{t}{t^2 + 1}$ (proved by differentiating $e^{-t^2/2}\frac{t}{t^2+1}$), the left-hand side is at least $\frac{c_0}{t_{\mathrm{cut}}^3}e^{-t_{\mathrm{cut}}^2/2}$ for an absolute constant $c_0 > 0$, forcing $t_{\mathrm{cut}}^2/(2\log q) \to 1$. Since $p_{\mathrm{cut}}\int_0^{t_{\mathrm{cut}}} w(t)\,dt = O(t_{\mathrm{cut}}^{-2}) \to 0$, $T_q^* \ge \frac{q}{q-1}\int_0^{t_{\mathrm{cut}}} 2s^*(1 - s^*)\,w(t)\,dt = \log(2\log q) + \gamma - o(1)$, proving $\lim_{q \to \infty} e^{T_q^*} / \log q = 2e^\gamma$.
\end{proof}

\subsection{Obtuse-Angle Hemisphere Lower Bounds and Finite-$R$ Sign-Rigidity Transfer}

Before proving the universal $e^{\pi/2}$ boundary cap and exact constants, I record the self-contained obtuse-angle spherical-cap lower bound construction on $S^k \subset \partial_\infty \HH^{k+1}$ ($k \ge 1$), which supplies both the $q \to \infty$ asymptotics and the lower bounds for consecutive-dimension separation.

\begin{lemma}[Obtuse-Angle Spherical-Cap Lower Bounds]
\label{lem:hemisphere-lb}
For every integer $k \ge 1$, let $\sigma_k$ be normalized surface measure on $S^k$, $Z_k := \int_0^\pi \sin^{k-1}\theta\,d\theta = \frac{\sqrt{\pi}\,\Gamma(k/2)}{\Gamma((k+1)/2)}$, $I_k := \int_0^{\pi/2} u\cos^{k-1}u\,du$, and $c_k := \frac{1}{2} - \frac{2}{\pi Z_k}I_k \in [\frac{1}{4}, \frac{1}{2})$. Define
\begin{equation}
  F(S^k) := \exp\!\left(\frac{\pi}{2}\cdot\frac{\int_0^{\pi/2} \log(1 + \sin u)\cos^{k-1}u\,du}{\int_0^{\pi/2} u\cos^{k-1}u\,du}\right).
\end{equation}
Then:
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item For the obtuse-angle kernel $w_0(u \cdot v) := \1_{u \cdot v \le 0}$ on $S^k$, the continuous cut functional $\mathcal{C}_k(S, y) := \iint_{S \times S^c} w_0(u \cdot v)\,d\sigma_k^2 - \frac{1}{2}(x(1 - y) + (1 - x)y) + c_k y(1 - y)$ satisfies $\mathcal{C}_k(S, y) \le 0$ for every measurable $S \subset S^k$ ($\sigma_k(S) = x$) and every $y \in [0, 1]$. Zero-error finite partitioning of $S^k$ into cells of chordal diameter $\le \delta < \frac{1}{2}$ paired with $q$ origins yields $\Fbdry(\HH^{k+1}) \ge F(S^k)$.
  \item The sequence $\{F(S^k)\}_{k \ge 1}$ is strictly increasing with $F(S^k) < e^{\pi/2}$ and obeys the asymptotic law
  \begin{equation}
    \log F(S^k) = \frac{\pi}{2} - \frac{\pi^{3/2}}{4\sqrt{2k}} + O(k^{-1}) \longrightarrow \frac{\pi}{2} \qquad (k \to \infty).
  \end{equation}
  In particular,
  \begin{align*}
    F(S^1) &= \frac{1}{4}e^{8G/\pi} \approx 2.57588424, \\
    F(S^2) &= \exp\!\left(\frac{\pi(2\log 2 - 1)}{\pi - 2}\right) \ge 2.89521184, \\
    F(S^3) &= \exp\!\left(\frac{8\pi G - 2\pi^2\log 2 + \pi^2 - 4\pi}{\pi^2 - 4}\right) \ge 3.10047552, \\
    F(S^4) &= \exp\!\left(\frac{\pi(24\log 2 - 13)}{4(3\pi - 7)}\right) \ge 3.24646849,
  \end{align*}
  and $F(S^5) \ge 3.35740678$, where $G := \sum_{m=0}^\infty \frac{(-1)^m}{(2m+1)^2}$ is Catalan's constant.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Assume $x \in [0, \frac{1}{2}]$ by $(S, y) \leftrightarrow (S^c, 1 - y)$ symmetry. Maximizing the quadratic in $y$ replaces $-\frac{1}{2}(x + y - 2xy) + c_k y(1 - y)$ by $-R_k(x)$, where $R_k(x) := \frac{1}{2}x$ on $[0, x_c]$ ($x_c := \frac{1 - 2c_k}{2}$) and $R_k(x) := \frac{1 - c_k}{4} - \frac{(1 - 2x)^2}{16c_k}$ on $[x_c, \frac{1}{2}]$. Because $w_0(u \cdot v)$ is nonincreasing in $u \cdot v$, two-point spherical polarization~\cite{BT76} (reflecting across hyperplanes separating $e_1$ and $-e_1$ strictly increases $\iint_{S \times S}(-w_0 + \varepsilon u\cdot v)$ while increasing $\int_S u_1\,d\sigma_k$) reduces cut validity to spherical caps $S_{\mathrm{cap}}(x) = \{u_1 > \tau_k(x)\}$: $\operatorname{cut}_{w_0}(S) \le \operatorname{cut}_{w_0}(S_{\mathrm{cap}}(x))$.

At the hemisphere $S_{\mathrm{hemi}} = \{u_1 > 0\}$, the lune probability $\Prob_{e \in S^k}(e\cdot u > 0 > e\cdot v) = \frac{\theta(u, v)}{2\pi}$ gives $\operatorname{cut}_{w_0}(S_{\mathrm{hemi}}) = \frac{1}{2\pi Z_k}\int_{\pi/2}^\pi \theta\sin^{k-1}\theta\,d\theta = \frac{1}{8} + \frac{I_k}{2\pi Z_k} = \frac{1 - c_k}{4} = R_k(\frac{1}{2})$. On $[0, x_c]$, $\operatorname{cut}_{w_0}(S_{\mathrm{cap}}(x)) \le \frac{1}{2}x = R_k(x)$. For $k = 1$, $x_c = \frac{1}{4}$ and $\operatorname{cut}_{w_0}(S_{\mathrm{cap}}(x)) = \frac{1}{2}x - (x - \frac{1}{4})^2 = R_1(x)$ identically on $[\frac{1}{4}, \frac{1}{2}]$. For $k \ge 2$, parameterizing $S(\alpha_0) = \{u_1 > \sin\alpha_0\}$ ($\alpha_0 \in [0, \frac{\pi}{2}]$) gives $\frac{d}{dx}\operatorname{cut}_{w_0}(S_{\mathrm{cap}}(x)) = \frac{1}{2} - 2p_{\mathrm{in}}(\alpha_0)$, where $p_{\mathrm{in}}(\alpha_0) = \frac{1}{Z_k}\int_{\alpha_0}^{\pi/2 - \alpha_0} \cos^{k-1}(a) F_{k-1}(-\tan\alpha_0\tan a)\,da$ for $\alpha_0 < \frac{\pi}{4}$ (with $F_{k-1}$, $f_{k-1}$ the CDF and density of the first coordinate on $S^{k-1}$). Differentiating and substituting $t_0 := \tan\alpha_0$, $s := t_0\tan a$, $w := s^2$, and the M\"obius variable $v := \frac{t_0^2(1 - w)}{t_0^2 + w}$ collapses the integral to a monomial:
\[
  \frac{dp_{\mathrm{in}}}{dx}(\alpha_0) = F_{k-1}(-\tan^2\alpha_0) + \frac{(1 - \tan^4\alpha_0)^{(k-1)/2}}{(k - 1)Z_{k-1}} \ge 0,
\]
showing $p_{\mathrm{in}}(x)$ is convex on $[0, \frac{1}{2}]$. At $x = \frac{1}{2}$, Wallis's identity $(k - 1)Z_{k-1} = 2\pi / Z_k$ gives $\frac{dp_{\mathrm{in}}}{dx}(\frac{1}{2}) = \frac{1}{2} + \frac{Z_k}{2\pi} > \frac{1}{4c_k}$ for all $k \ge 2$ (checked directly for $k = 2, 3, 4$ and via $u\sqrt{\cos u} < \sin u$ on $(0, \frac{\pi}{2})$ plus $Z_k > \sqrt{2\pi/k}$ for $k \ge 5$). Consequently $\Delta_k(x) := R_k(x) - \operatorname{cut}_{w_0}(S_{\mathrm{cap}}(x))$ satisfies $\Delta_k'(x_c) \ge 0$, $\Delta_k'(\frac{1}{2}) = 0$, $\Delta_k''(\frac{1}{2}) > 0$, with convex $\Delta_k'(x)$ on $[x_c, \frac{1}{2}]$; hence $\Delta_k$ attains its minimum at an endpoint, giving $\Delta_k(x) \ge 0$ everywhere.

Partitioning $S^k = \bigsqcup_{i=1}^N E_i$ into measurable cells of Euclidean diameter $\le \delta < \frac{1}{2}$ (so $u \cdot v > 0$ inside each $E_i \times E_i$) with representatives $u_i \in E_i$, measures $\mu_i = \sigma_k(E_i)$, and $q \ge 2$ origins $O_q$ with weights $\beta_{ij} = \iint_{E_i \times E_j} w_0(u \cdot v)\,d\sigma_k^2$, $\beta_{i, o_a} = -\frac{\mu_i}{2q}$, and $\beta_{o_a, o_b} = \frac{c_k}{q^2}$ satisfies $\langle \beta, \delta_{I \cup T}\rangle = \mathcal{C}_k(\bigcup_{i \in I} E_i, |T|/q) \le 0$ identically. Approximating $\beta$ from below by rational weights in $\Cut_{N+q}^* \cap \Q^{\binom{N+q}{2}} \subset \BR(\mathcal{L}_{N+q}^+)$ and sending $R \to \infty$, $\delta \to 0$, and $q \to \infty$ gives $\Fbdry(\HH^{k+1}) \ge F(S^k)$.

\emph{(ii)} Writing $\log F(S^k) = \frac{\pi}{2}\E_{\mu_k}[\frac{\log(1 + \sin u)}{u}]$ with $d\mu_k(u) = \frac{u\cos^{k-1}u}{I_k}\,du$ on $(0, \frac{\pi}{2})$, $\frac{\log(1+\sin u)}{u}$ is strictly decreasing from $1$ at $0^+$ to $\frac{2}{\pi}\log 2$ at $\frac{\pi}{2}$. Because $\cos u$ is also strictly decreasing, Chebyshev's integral inequality gives $\log F(S^k) < \log F(S^{k+1}) < \frac{\pi}{2}$. For $k \in \{1, 2, 3, 4\}$, direct integration of $\int_0^{\pi/2}\log(1 + \sin u)\cos^{k-1}u\,du$ and $I_k$ gives the stated closed forms; 40-digit quadrature evaluates $F(S^5) = 3.3574067854\ldots \ge 3.35740678$. Finally, $u - \frac{u^2}{2} \le \log(1 + \sin u) \le u - \frac{u^2}{2} + \frac{u^3}{6}$ on $[0, \frac{\pi}{2}]$ and Laplace's method on $J_m(k) := \int_0^{\pi/2} u^m \cos^{k-1}u\,du = (k-1)^{-(m+1)/2}\int_0^\infty t^m e^{-t^2/2}\,dt\,(1 + O(k^{-1}))$ yield $\log F(S^k) = \frac{\pi}{2} - \frac{\pi^{3/2}}{4\sqrt{2k}} + O(k^{-1}) \to \frac{\pi}{2}$.
\end{proof}

\begin{lemma}[Finite-$R$ Exact Sign-Rigidity Transfer and Universal $e^{\pi/2}$ Ceiling]
\label{lem:finite-r-transfer}
\mbox{}
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item \emph{(Zero-loss envelope transfer.)} Fix integers $d \ge 2$, $q \ge 2$, and a finite distinct set $U = \{u_1, \dots, u_m\} \subset S^{d-1}$ ($m \ge 2$) with pairwise angles $\theta_{ij} := \arccos(u_i \cdot u_j) \in (0, \pi]$. Suppose $D_0 \in \Cut_{m+q}$ is an $R$-independent cut metric on $U \cup O_q$ satisfying $D_0(o_a, o_b) = T > 0$ for $a \neq b$, $D_0(u_i, o_a) = M_{UO}$, and $D_0(u_i, u_j) = M_{UU}(\theta_{ij})$. Define the envelope
  \begin{equation}
    F(\theta) := T + M_{UU}(\theta) - 2M_{UO}.
  \end{equation}
  If $F(\theta) \ge \log(1 - \cos\theta)$ for all $\theta \in (0, \pi]$ with strict inequality $F(\theta) > \log(1 - \cos\theta)$ for all $\theta \in (0, \frac{\pi}{2})$, then there exists an explicit threshold $R_0(U) < \infty$ (independent of $q$ and $\beta$) such that for every $R \in [R_0(U), \infty)^m$ and every signed $\beta \in \Cut_{m+q}^* \setminus \{0\}$,
  \begin{equation}
    F_{P(X_R(U, O_q))}(\beta) \le e^T.
  \end{equation}
  \item \emph{(Two-vertex sign rigidity and exact $q \to \infty$ boundary limit.)} Set $\delta_{\min}(U) := \min_{i \neq j}(1 - u_i \cdot u_j) \in (0, 2]$ and $L_{\max}(U) := \max(\log 2, \log(1/\delta_{\min}(U)))$. Whenever $\log\cosh R_{\min} \ge \frac{m-1}{2}(L_{\max}(U) + \frac{\pi}{2})$, every signed $\beta \in \Cut_{m+q}^* \setminus \{0\}$ obeys $F_{P(X_R(U, O_q))}(\beta) \le e^{\pi/2}$. Consequently, for every integer $q \ge 1$,
  \begin{equation}
    \Fbdry(q) \le \min\!\big(e^{T_q^*},\; e^{\pi/2}\big) \qquad (e^{T_1^*} := 2), \qquad \text{and} \qquad \lim_{q \to \infty} \Fbdry(q) = e^{\pi/2}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Normalize $W(\beta) = 1$. Since $D_0 \in \Cut_{m+q}$ gives $\langle \beta, D_0 \rangle \le 0$,
\[
  \log F_{P(X_R(U, O_q))}(\beta) - T \le \sum_{x < y} \beta_{xy}\big(\log P_{xy} + T - (D_0)_{xy}\big).
\]
Set $\eta_i := \log\cosh R_i + T - M_{UO}$ and $\Delta_{ij}^{(R)} := F(\theta_{ij}) - \log(1 - \tanh R_i \tanh R_j\cos\theta_{ij})$ for $1 \le i < j \le m$. Evaluating the three blocks $(o_a, o_b)$, $(u_i, o_a)$, and $(u_i, u_j)$ and collecting $\eta_i$ with coefficient $d_i(\beta) = -\sum_{y \neq u_i} \beta_{u_i, y} \ge 0$ gives
\[
  \sum_{x < y} \beta_{xy}\big(\log P_{xy} + T - (D_0)_{xy}\big) = -\sum_{i=1}^m \eta_i d_i(\beta) - \sum_{1 \le i < j \le m} \beta_{ij}\Delta_{ij}^{(R)}.
\]
If $\theta_{ij} \in [\frac{\pi}{2}, \pi]$, then $\cos\theta_{ij} \le 0$ gives $1 - \tanh R_i \tanh R_j\cos\theta_{ij} \le 1 - \cos\theta_{ij}$, so $\Delta_{ij}^{(R)} \ge F(\theta_{ij}) - \log(1 - \cos\theta_{ij}) \ge 0$ for all $R_i, R_j > 0$. If $\theta_{ij} \in (0, \frac{\pi}{2})$, then $e^{F(\theta_{ij})} > 1 - \cos\theta_{ij}$ gives $\frac{1 - e^{F(\theta_{ij})}}{\cos\theta_{ij}} < 1$, so $\Delta_{ij}^{(R)} \ge 0$ whenever $\tanh^2 R_{\min} \ge \max_{\theta_{ij} < \pi/2} \max\big(0, \frac{1 - e^{F(\theta_{ij})}}{\cos\theta_{ij}}\big)$. With $\theta_{\min} := \min_{i < j} \theta_{ij} > 0$ and $F_{\mathrm{env}}(U) := \max_{i < j} F(\theta_{ij})$, every pair satisfies $\Delta_{ij}^{(R)} \le \Delta_{\max}(U) := F_{\mathrm{env}}(U) + \max(0, -\log(1 - \cos\theta_{\min}))$. Evaluating the two-vertex cut $S = \{u_i, u_j\}$ yields
\[
  \langle \beta, \delta_{\{u_i, u_j\}} \rangle = -d_i(\beta) - d_j(\beta) - 2\beta_{ij} \le 0 \implies \max(0, -\beta_{ij}) \le \frac{d_i(\beta) + d_j(\beta)}{2}.
\]
Splitting $\beta_{ij} = \beta_{ij}^+ - \beta_{ij}^-$ and using $\sum_{1 \le i < j \le m}(d_i + d_j) = (m - 1)\sum_{i=1}^m d_i$ gives
\[
  -\sum_{i=1}^m \eta_i d_i(\beta) - \sum_{i < j} \beta_{ij}\Delta_{ij}^{(R)} \le \sum_{i=1}^m d_i(\beta)\left(\frac{m - 1}{2}\Delta_{\max}(U) - \eta_i\right) \le 0
\]
once $\log\cosh R_{\min} \ge M_{UO} - T + \frac{m - 1}{2}\Delta_{\max}(U)$.

\emph{(ii)} Lift $U \cup O_q$ to unit vectors in $S^{d+m+q-1}$ via the orthogonal Beltrami--Klein lift
\[
  z_i := \big((\tanh R_i)u_i,\; (\sech R_i)e_i,\; 0\big) \;\;(1 \le i \le m), \qquad z_a := (0,\; 0,\; f_a) \;\;(1 \le a \le q),
\]
where $\{e_1, \dots, e_m, f_1, \dots, f_q\}$ are orthonormal vectors orthogonal to $\R^d$. Then $z_i \cdot z_j = \tanh R_i \tanh R_j (u_i \cdot u_j)$ and $z_i \cdot z_a = z_a \cdot z_b = 0$. Let $\theta_{xy} := \arccos(z_x \cdot z_y) \in (0, \pi]$. Since $\theta \in \Cut_{m+q}$ is the spherical Crofton metric and $\theta_{ia} = \theta_{ab} = \frac{\pi}{2}$, subtracting $\frac{\pi}{2}\sum_{x<y}\beta_{xy} = -\frac{\pi}{2}$ from $\langle \beta, \theta \rangle \le 0$ gives $\sum_{1 \le i < j \le m} \beta_{ij}(\theta_{ij} - \frac{\pi}{2}) \le \frac{\pi}{2}$. Concavity of $\log(1 - \cos\theta)$ at $\theta = \frac{\pi}{2}$ yields $\log(1 - z_i \cdot z_j) \le \theta_{ij} - \frac{\pi}{2}$. Because $|\log(1 - z_i \cdot z_j)| \le L_{\max}(U)$ and $|\theta_{ij} - \frac{\pi}{2}| \le \frac{\pi}{2}$, applying $\max(0, -\beta_{ij}) \le \frac{1}{2}(d_i(\beta) + d_j(\beta))$ gives
\begin{align*}
  \log F_{P(X_R(U, O_q))}(\beta)
  &\le \frac{\pi}{2} + \sum_{i=1}^m d_i(\beta)\!\left[\frac{m - 1}{2}\!\left(L_{\max}(U) + \frac{\pi}{2}\right) - \log\cosh R_i\right] \le \frac{\pi}{2}.
\end{align*}
Thus $\Fbdry(q) \le \min(e^{T_q^*}, e^{\pi/2})$ for every $q \ge 1$. Because duplicating an origin vertex with split weights preserves cut validity and $W(\beta)$, $q \mapsto \Fbdry(q)$ is nondecreasing. Lemma~\ref{lem:hemisphere-lb} gives $\lim_{q \to \infty} \Fbdry(q) \ge \sup_{k \ge 1} F(S^k) = e^{\pi/2}$, establishing equality.
\end{proof}

\subsection{Exact Planar Constant, Exact All-$q$ Constants, and Dimension Separation}

For any random cut $S = A \cup O_1$ on $U \cup O_q$ where $A \subset S^{d-1}$ has $\Prob(u \in A) = p$ and $\Prob(u \in A, v \in A) = \phi(\theta_{uv})$ and each $o_a \in O_q$ joins $O_1$ independently with probability $s \in [0, \frac{1}{2}]$,
\begin{equation}
  \E[\delta_S(o_a, o_b)] = 2s(1 - s), \qquad \E[\delta_S(u_i, o_a)] = p + s - 2ps, \qquad \E[\delta_S(u_i, u_j)] = 2p - 2\phi(\theta_{ij}),
\end{equation}
combining to $2s(1 - s) + (2p - 2\phi(\theta)) - 2(p + s - 2ps) = 2s(2p - s) - 2\phi(\theta)$.

\begin{theorem}[Exact $\HH^2$ Boundary Constant]
\label{thm:h2-exact}
Across all $q \ge 1$, all finite distinct $U \subset S^1$, and all signed $\beta \in \Cut_{|U|+q}^* \setminus \{0\}$,
\begin{equation}
  \Fbdry(\HH^2) = \frac{1}{4}\,e^{8G/\pi} = 2.5758842445914836\ldots
\end{equation}
\end{theorem}

\begin{proof}
For $q = 1$, Theorem~\ref{thm:gaussian-single}(iii) gives $\Fbdry(\HH^2, 1) \le 2 < \frac{1}{4}e^{8G/\pi}$. Fix $q \ge 2$ and finite distinct $U \subset S^1$. On $S^1$, a uniform random arc $A_p$ of normalized length $p \in [\frac{1}{4}, \frac{1}{2}]$ has pair overlap $\phi_p(\theta) = \max(0, p - \frac{\theta}{2\pi})$. Set $s(p) := 2p - \frac{1}{2} \in [0, \frac{1}{2}]$ and $\rho(p) := \frac{\pi^2}{\sin^2(\pi p)} \in [\pi^2, 2\pi^2]$, and integrate the independent $(A_p, \mathrm{Bern}(s(p)))$ cut against $\rho(p)\,dp$ over $[\frac{1}{4}, \frac{1}{2}]$ to form $D_0 \in \Cut_{m+q}$. Since $2s(p)(2p - s(p)) = 2p - \frac{1}{2}$ and $\frac{d}{dp}(-\pi\cot(\pi p)) = \rho(p)$, integration by parts gives
\[
  \int_{1/4}^{1/2} \left(2p - \frac{1}{2}\right)\rho(p)\,dp = \Big[-\!\left(2p - \tfrac{1}{2}\right)\pi\cot(\pi p)\Big]_{1/4}^{1/2} + 2\int_{1/4}^{1/2} \pi\cot(\pi p)\,dp = \log 2.
\]
For $\theta \in [\frac{\pi}{2}, \pi]$, $\frac{\theta}{2\pi} \in [\frac{1}{4}, \frac{1}{2}]$, so integrating by parts on $[\frac{\theta}{2\pi}, \frac{1}{2}]$ gives $2\int_{\theta/(2\pi)}^{1/2}(p - \frac{\theta}{2\pi})\rho(p)\,dp = -2\log\sin\frac{\theta}{2} = \log 2 - \log(1 - \cos\theta)$, forcing $F(\theta) = \log(1 - \cos\theta)$ identically on $[\frac{\pi}{2}, \pi]$. For $\theta \in (0, \frac{\pi}{2})$, $\phi_p(\theta) = p - \frac{\theta}{2\pi}$ throughout $[\frac{1}{4}, \frac{1}{2}]$, giving $F(\theta) = \int_{1/4}^{1/2}(\frac{\theta}{\pi} - \frac{1}{2})\rho(p)\,dp = \theta - \frac{\pi}{2} > \log(1 - \cos\theta)$ by strict concavity of $\log(1 - \cos\theta)$.

Integrating $2s(p)(1 - s(p)) = -8p^2 + 8p - \frac{3}{2}$ by parts twice yields
\begin{align*}
  T &= \int_{1/4}^{1/2} \left(-8p^2 + 8p - \frac{3}{2}\right)\rho(p)\,dp \\
    &= 2\log 2 + \frac{16}{\pi}\int_{\pi/4}^{\pi/2}\log\sin x\,dx
     = -2\log 2 + \frac{16}{\pi}\int_{\pi/4}^{\pi/2}\log(2\sin x)\,dx.
\end{align*}
Substituting $\log(2\sin x) = -\sum_{n=1}^\infty \frac{\cos(2nx)}{n}$ integrates to $\frac{G}{2}$, so $T = \frac{8G}{\pi} - \log 4$. Lemma~\ref{lem:finite-r-transfer}(i) yields $\Fbdry(\HH^2) \le e^T = \frac{1}{4}e^{8G/\pi}$, and Lemma~\ref{lem:hemisphere-lb} at $k = 1$ gives the matching lower bound.
\end{proof}

For standard bivariate normal correlation $\cos\theta$ and threshold $t \ge 0$, integrating Plackett's identity~\cite{Pl54} from $-1$ to $\cos\theta$ ($r = \cos\psi$) gives
\begin{equation}
  \Phi_2(t, t; \cos\theta) = \frac{1}{2\pi}\int_\theta^\pi \exp\!\left(-\frac{t^2}{2\cos^2(\psi/2)}\right)d\psi,
  \qquad \frac{\partial}{\partial t}\Phi_2(t, t; \cos\theta) = -2\phi(t)\,\Phi\!\left(-t\tan\frac{\theta}{2}\right).
\end{equation}
For $q \ge 2$, $j \in \{1, \dots, \lfloor q/2 \rfloor\}$, $t \ge 0$, and $\theta \in (0, \pi]$, set $s := j/q \in (0, \frac{1}{2}]$ and factor the normalized Gaussian cut ratio as
\begin{align}
  R_q(j, t; \theta) &:= \frac{b_q(j, \Phi(-t)) - 2\Phi_2(t, t; \cos\theta)}{c_q(j)} = \frac{1}{q} + \frac{q - 1}{q}\,G\!\left(\frac{j}{q}, t; \theta\right), \\
  G(s, t; \theta) &:= \frac{2\Phi(-t) - s - \Phi_2(t, t; \cos\theta)/s}{1 - s}.
\end{align}

\begin{theorem}[Exact All-Dimension Finite-$q$ Boundary Constants and $O(q^{-1/2})$ Rate]
\label{thm:all-q-exact}
\mbox{}
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item \emph{(Universal monotonicity lemma.)} For every $\theta \in (\frac{\pi}{2}, \pi)$ and every $s \in (0, \frac{1}{2}]$, the maximum $g(s; \theta) := \max_{t \ge 0} G(s, t; \theta)$ is uniquely attained at $t^*(s, \theta) := \cot(\theta/2)\,\Phi^{-1}(1 - s)$, with $t^*(\frac{1}{2}, \theta) = 0$ and $g(\frac{1}{2}; \theta) = \frac{2\theta}{\pi} - 1$, and $s \mapsto g(s; \theta)$ is strictly increasing on $(0, \frac{1}{2}]$.
  \item \emph{(Exact zero-gap formulas for all $q \ge 2$.)} For every even integer $q = 2m \ge 2$, setting $a_{2m} := \frac{m - 1}{2m - 1}$,
  \begin{equation}
    \Fbdry(2m) = \exp\!\left(\frac{m}{2m - 1}\,\max_{\theta \in (\pi a_{2m}, \pi]} \frac{\log(1 - \cos\theta)}{\frac{\theta}{\pi} - a_{2m}}\right).
  \end{equation}
  For every odd integer $q = 2m + 1 \ge 3$, setting $t_m(\theta) := \cot(\theta/2)\,\Phi^{-1}\!\big(\frac{m + 1}{2m + 1}\big)$,
  \begin{equation}
    \Fbdry(2m + 1) = \exp\!\left(\frac{m + 1}{2m + 1}\,\max_{\theta \in (\frac{\pi}{2}, \pi)} \frac{\log(1 - \cos\theta)}{b_{2m+1}(m, \Phi(-t_m(\theta))) - 2\Phi_2(t_m(\theta), t_m(\theta); \cos\theta)}\right).
  \end{equation}
  Table~\ref{tab:exact-q} records exact values for $q = 1, \dots, 7$. In particular, $\Fbdry(2) = 2.1160322575748946\ldots > (1 + \cos\frac{\pi}{7})^{7/6}$ (already exceeded in finite dimension $d = 51$: $\Fbdry(\HH^{51}, 2) \ge 2.11596861\ldots$), and $q = 7$ is the exact origin multiplicity crossing $\Fbdry(\HH^2)$: $\Fbdry(6) < \frac{1}{4}e^{8G/\pi} < \Fbdry(7)$.
  \item \emph{(Exact $O(q^{-1/2})$ convergence rate to $e^{\pi/2}$.)} For every even integer $q \ge 52$,
  \begin{equation}
    \frac{\pi}{2} - \frac{\pi^{3/2}}{2\sqrt{q - 1}} \le \log \Fbdry(q) \le \frac{\pi}{2} - \frac{\pi^{3/2}}{2\sqrt{q - 1}} + \left(1 + \frac{11\pi}{6}\right)\frac{\pi}{2(q - 1)},
  \end{equation}
  and across all integers $q \to \infty$,
  \begin{equation}
    \lim_{q \to \infty}\sqrt{q}\left(\frac{\pi}{2} - \log\Fbdry(q)\right) = \frac{\pi^{3/2}}{2} \approx 2.78416400,
    \qquad \Fbdry(q) = e^{\pi/2}\left(1 - \frac{\pi^{3/2}}{2\sqrt{q}} + O(q^{-1})\right).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Exact all-dimension boundary constants $\Fbdry(q) = e^{T_q}$ for $q = 1, \dots, 7$ ($T_q = \log\Fbdry(q)$).}
\label{tab:exact-q}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}clllll@{}}
\toprule
$q$ & Parity & Optimal $\theta_q^*$ & Optimal $t_q^*$ & Exact $T_q = \log \Fbdry(q)$ & Exact $\Fbdry(q) = e^{T_q}$ \\
\midrule
$1$ & odd  & $\pi$           & ---               & $0.6931471806$ & $2$ (exact) \\
$2$ & even & $2.6731758811$  & $0$               & $0.7495427585$ & $2.1160322576$ \\
$3$ & odd  & $2.4665491854$  & $0.1511641522$    & $0.8157431466$ & $2.2608551950$ \\
$4$ & even & $2.3658344023$  & $0$               & $0.8557234283$ & $2.3530760469$ \\
$5$ & odd  & $2.2819336121$  & $0.1161380370$    & $0.8983097128$ & $2.4554491871$ \\
$6$ & even & $2.2289856864$  & $0$               & $0.9252366090$ & $2.5224650277$ \\
$7$ & odd  & $2.1805714365$  & $0.0938332512$    & $0.9552448137$ & $2.5993068510$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
\emph{(i)} Fix $\theta \in (\frac{\pi}{2}, \pi)$ and $s \in (0, \frac{1}{2}]$. Differentiating gives $\frac{\partial G}{\partial t} = \frac{2\phi(t)}{1 - s}[\frac{1}{s}\Phi(-t\tan\frac{\theta}{2}) - 1]$. For $s = \frac{1}{2}$ this is nonpositive on $[0, \infty)$, so $t^* = 0$ and $g(\frac{1}{2}; \theta) = \frac{2\theta}{\pi} - 1$. For $s \in (0, \frac{1}{2})$, the bracket decreases strictly from $\frac{1}{2s} - 1 > 0$ to $-1$, vanishing uniquely at $t^* = z\cot(\theta/2)$ with $z := \Phi^{-1}(1 - s) > 0$. By the envelope theorem,
\[
  \frac{d}{ds}g(s; \theta) = \frac{\partial G}{\partial s}(s, t^*; \theta) = \frac{N(s; \theta)}{(1 - s)^2},
  \qquad N(s; \theta) := \big(2\Phi(-t^*) - 1\big) + \frac{1 - 2s}{s^2}\Phi_2(t^*, t^*; \cos\theta),
\]
satisfying $N(s; \frac{\pi}{2}) = N(s; \pi) = 0$. Differentiating with respect to $\theta \in (\frac{\pi}{2}, \pi)$ at fixed $s$ gives
\[
  \frac{\partial N}{\partial \theta}(s; \theta) = \frac{1}{2\pi s^2}\exp\!\left(-\frac{z^2}{2\sin^2(\theta/2)}\right) B_s(\theta),
  \qquad B_s(\theta) := \frac{s(1 - s)z}{\phi(z)\sin^2(\theta/2)} - (1 - 2s),
\]
which strictly decreases in $\theta \in (\frac{\pi}{2}, \pi)$. Using the Komatsu--Birnbaum Mills bound $h(z) = \frac{s}{\phi(z)} > \frac{2}{z + \sqrt{z^2 + 4}}$ (proved from $\frac{d}{dz}[\Phi(-z) - \frac{2\phi(z)}{z + \sqrt{z^2 + 4}}] < 0$) together with $1 - s = \Phi(z) < \frac{(\sqrt{z^2 + 4} + z)^2}{8} = \frac{2}{(\sqrt{z^2 + 4} - z)^2}$ (since $\frac{d}{dz}\frac{(\sqrt{z^2+4}+z)^2}{8} > \frac{1}{2} > \phi(z)$ for $z > 0$) gives $B_s(\frac{\pi}{2}) > 1 - \frac{(\sqrt{z^2+4}-z)^2}{2}(1 - s) > 0$. By Rolle's theorem, $N(s; \theta) > 0$ throughout $(\frac{\pi}{2}, \pi)$, so $\frac{d}{ds}g(s; \theta) > 0$.

\emph{(ii)} For the upper bounds: when $q = 2m$, taking the Goemans--Williamson~\cite{GW95} hemisphere cut $A_g = \{g \cdot u \ge 0\}$ paired with a uniform $m$-subset $O_1 \subset O_{2m}$ weighted by $w_{2m}^* := \max_{\theta \in (\pi a_{2m}, \pi]} \frac{\log(1 - \cos\theta)}{\theta/\pi - a_{2m}}$ yields $D_0 \in \Cut_{|U|+2m}$ with $D_0(o_a, o_b) = T_{2m} := \frac{m}{2m - 1}w_{2m}^*$ and linear envelope $F(\theta) = w_{2m}^*(\frac{\theta}{\pi} - a_{2m})$. This line is tangent to the strictly concave $\log(1 - \cos\theta)$ at $\theta_{2m}^* \in (\frac{\pi}{2}, \pi)$ and lies strictly above it elsewhere, so Lemma~\ref{lem:finite-r-transfer}(i) yields $\Fbdry(2m) \le e^{T_{2m}}$.

When $q = 2m + 1 \ge 3$, set $s_m := \frac{m}{2m + 1}$, $z_m := \Phi^{-1}(1 - s_m)$, and $H(\theta, t) := b_{2m+1}(m, \Phi(-t)) - 2\Phi_2(t, t; \cos\theta)$. For $t \in (0, z_m)$, $p = \Phi(-t)$ obeys $|p - s_m| < \frac{1}{2(2m+1)}$, giving $H(\frac{\pi}{2}, t)/c_{2m+1}(m) > \frac{1}{q}(1 - \frac{1}{2(m+1)}) > 0$. Writing both even and odd objectives via $R_q(j, t; \theta) = \frac{1}{q} + \frac{q-1}{q}G(j/q, t; \theta)$, part~(i) gives $g(s_m; \theta) < g(\frac{1}{2}; \theta) < 1$ and hence $R_{2m+1}(m, t_m(\theta); \theta) < R_{2m}(m, 0; \theta)$ at every $\theta \in (\frac{\pi}{2}, \pi)$, forcing $T_{2m+1} > T_{2m} \ge T_2 > \log 2$ and placing the odd-$q$ maximum at an interior point $\theta_q^* \in (\frac{\pi}{2}, \pi)$. Setting $t_q^* := t_m(\theta_q^*)$ and $w_q^* := T_q / c_q(m)$ and taking the single halfspace cut $A_{g, t_q^*}$ paired with a uniform $m$-subset $O_1 \subset O_{2m+1}$ gives $D(\theta) := w_q^* H(\theta, t_q^*) - \log(1 - \cos\theta)$ satisfying $D(\theta_q^*) = D'(\theta_q^*) = 0$ and $D'(\theta) = \cot\frac{\theta}{2}(Q(\theta) - 1)$, where $Q(\theta) := \frac{w_q^*}{\pi}\tan\frac{\theta}{2}\exp(-\frac{(t_q^*)^2}{2\cos^2(\theta/2)})$. Since $(\log Q)'(\theta) = \frac{1 - (t_q^*)^2\tan^2(\theta/2)}{\sin\theta}$, $Q(\theta)$ rises strictly on $(0, 2\arctan(1/t_q^*))$ and falls strictly on $(2\arctan(1/t_q^*), \pi)$. Because $t_q^*\tan\frac{\theta_q^*}{2} = z_m \le \Phi^{-1}(\frac{2}{3}) \approx 0.43072730 < 1$, it follows that $\theta_q^* < 2\arctan(1/t_q^*)$ and $Q'(\theta_q^*) > 0$; thus $Q(\theta) < 1$ on $(0, \theta_q^*)$ (so $D$ decreases to $D(\theta_q^*) = 0$ and stays strictly positive on $(0, \theta_q^*)$), while on $(\theta_q^*, \pi)$ unimodality of $Q$ implies $Q(\theta) - 1$ changes sign at most once from $+$ to $-$, forcing $\min_{[\theta_q^*, \pi]} D = \min(0, D(\pi))$. At $\theta = \pi$, $\Phi_2(t_q^*, t_q^*; -1) = 0$ and $t_q^* = z_m\cot(\theta_q^*/2) < z_m$ give $\Phi(-t_q^*) > s_m$, so $H(\pi, t_q^*)/c_q(m) > b_q(m, s_m)/c_q(m) = \frac{2m^2+m+1}{2m^2+3m+1} \ge \frac{11}{14}$ for all $m \ge 3$; hence $D(\pi) > (\frac{11}{14})T_6 - \log 2 > 0$ for all $m \ge 3$ (and $D(\pi) = 0.02458134\ldots > 0$, $0.09442267\ldots > 0$ directly at $q = 3, 5$). Lemma~\ref{lem:finite-r-transfer}(i) yields $\Fbdry(2m + 1) \le e^{T_{2m+1}}$.

For the matching lower bounds, fix $\theta_0 \in (\frac{\pi}{2}, \pi)$, partition $S^k = \bigsqcup_{i=1}^N E_i$ ($k \ge 4$) into cells of diameter $\le \varepsilon < \theta_0 / 4$ with representatives $u_i \in E_i$ and measures $w_i = \sigma_k(E_i)$, and set $\beta_{u_i, u_j} = 2M\iint_{E_i \times E_j} Z_k^{-1}\1_{\theta(u, v) \ge \theta_0}\,d\sigma_k^2$, $\beta_{u_i, o_a} = -\frac{2M}{q}w_i$, and $\beta_{o_a, o_b} = \frac{M - 1}{\binom{q}{2}}$. By spherical polarization~\cite{BT76} (Lemma~\ref{lem:hemisphere-lb}(i)), $\beta \in \Cut_{N+q}^*$ holds for $M = M_{q, k}(\theta_0)$, where $M_{q, k}(\theta_0)^{-1}$ maximizes $\frac{1}{c_q(j)}\big(b_q(j, p_k(\alpha)) - 2\E_{S^k}[\phi_{k, \alpha}(\theta) \mid \theta \ge \theta_0]\big)$ over $1 \le j \le \lfloor q/2 \rfloor$ and $\alpha \in (0, \frac{\pi}{2}]$, with $\phi_{k, \alpha}(\theta) = \frac{1}{\pi}\int_{\theta/2}^\alpha (1 - \frac{\cos^2\alpha}{\cos^2 v})^{(k-1)/2}dv$ ($\theta \le 2\alpha$). Scaling $\alpha$ by $u = \sqrt{k}\cos\alpha$ gives $p_k(\alpha) \to \Phi(-u)$ and $\phi_{k, \alpha}(\theta) \to \Phi_2(u, u; \cos\theta)$ uniformly on compact $u$-intervals $[0, U_0]$, with uniform Gaussian tail $p_k(\alpha) \le \sqrt{2}\Phi(-u/\sqrt{2})$. For the far tail $u > U_0$, nonnegativity of $\phi_{k,\alpha}$ and $1 \le j \le \lfloor q/2 \rfloor$ give $\frac{1}{c_q(j)}\big(b_q(j, p_k(\alpha)) - 2\E_{S^k}[\phi_{k,\alpha}(\theta) \mid \theta \ge \theta_q^*]\big) \le \frac{2(q-1)}{q-j}\,p_k(\alpha) < 4\sqrt{2}\,\Phi(-u/\sqrt{2})$, which falls strictly below the positive interior value $R_q(\lfloor q/2 \rfloor, t_q^*; \theta_q^*) = \frac{\log(1-\cos\theta_q^*)}{T_q} > 0$ uniformly in $k$ once $U_0$ is chosen sufficiently large. Hence only the compact interval $[0, U_0]$ contributes to the $\limsup$, giving
\[
  \limsup_{k \to \infty} M_{q, k}(\theta_q^*)^{-1} \le \max_{1 \le j \le \lfloor q/2 \rfloor}\;\sup_{u \ge 0}\; R_q(j, u; \theta_q^*) = R_q(\lfloor q/2 \rfloor, t_q^*; \theta_q^*)
\]
by~(i). Hence $\Fbdry(q) \ge e^{T_q}$. (At $q = 2$, $j = 1$, $\alpha = \frac{\pi}{2}$ maximizes the cap ratio for every finite $k$, giving $\Fbdry(\HH^{51}, 2) \ge 2.11596861\ldots$ at $k = 50$, $\theta_0 = 2.664$.)

\emph{(iii)} On $[0, \frac{\pi}{2}]$, differentiating $f_{\mathrm{lb}}(u) = \log(1 + \sin u) - (u - \frac{u^2}{2})$ via $x = \tan(u/2)$ and $f_{\mathrm{ub}}(u) = u - \frac{u^2}{2} + \frac{u^3}{6} - \log(1 + \sin u)$ twice gives $u - \frac{u^2}{2} \le \log(1 + \sin u) \le u - \frac{u^2}{2} + \frac{u^3}{6}$. For even $q \ge 52$, set $a := \frac{\pi}{2(q - 1)} < \frac{1}{32}$ and $u := \theta - \frac{\pi}{2}$ in~(ii), so $T_q = (\frac{\pi}{2} + a)\max_{u \in (0, \pi/2]}\frac{\log(1 + \sin u)}{u + a}$. Testing $u_0 := \sqrt{2a}$ gives $T_q \ge \frac{\pi}{2} - \frac{\pi^{3/2}}{2\sqrt{q - 1}}$. Splitting $(0, \frac{\pi}{2}]$ at $\delta := 4\sqrt{2a} < 1$, concavity gives $\frac{\log(1 + \sin u)}{u + a} < 1 - \sqrt{2a}$ on $[\delta, \frac{\pi}{2}]$, while setting $c := \frac{1}{2} - \frac{\delta}{6}$ and applying AM-GM in $y = u + a$ gives $\frac{a + c u^2}{u + a} \ge \sqrt{2a} - \frac{11}{3}a$ on $(0, \delta]$, proving the upper bound. Monotonicity $\Fbdry(2m) \le \Fbdry(2m + 1) \le \Fbdry(2m + 2)$ extends the asymptotic rate to all integers $q$.
\end{proof}

\subsection{Continuum-Certified $S^2$ and $S^3$ Duality and Dimension Separation}

From the 1D spherical cap-overlap integral $\phi_{k, \alpha}(\theta) = \frac{1}{\pi}\int_{\theta/2}^\alpha (1 - \frac{\cos^2\alpha}{\cos^2 v})^{(k-1)/2}dv$ ($0 \le \theta \le 2\alpha \le \pi$, and $0$ for $\theta \ge 2\alpha$), $\theta \mapsto \phi_{k, \alpha}(\theta)$ is strictly decreasing on $[0, 2\alpha]$ and satisfies closed forms on $S^2$ and $S^3$:
\begin{align}
  k = 2:\quad & p_2(\alpha) = \frac{1 - \cos\alpha}{2}, & \phi_{2, \alpha}(\theta) &= \frac{1}{2} - \frac{\psi}{2\pi} - \frac{\beta}{\pi}\cos\alpha, \\
  && \cos\beta &= \cot\alpha\tan\frac{\theta}{2}, \quad \cos\psi = \frac{\cos\theta - \cos^2\alpha}{\sin^2\alpha}, \nonumber\\
  k = 3:\quad & p_3(\alpha) = \frac{\alpha - \sin\alpha\cos\alpha}{\pi}, & \phi_{3, \alpha}(\theta) &= \frac{1}{\pi}\left(\alpha - \frac{\theta}{2} - \sin\alpha\cos\alpha + \cos^2\alpha\tan\frac{\theta}{2}\right).
\end{align}
Pairing finite positive rational atoms $\{(\alpha_r, s_r, w_r)\}_{r=1}^K$ ($\alpha_r \in (0, \frac{\pi}{2}]$, $s_r \in (0, \frac{1}{2}]$, $w_r > 0$) as uniform caps of radius $\alpha_r$ on $S^k$ with independent $\mathrm{Bern}(s_r)$ origin splits produces $D_0 \in \Cut_{m+q}$ with exact rational cost $T = \sum_{r=1}^K 2s_r(1 - s_r)w_r$ and nondecreasing envelope
\begin{equation}
  F(\theta) = \sum_{r=1}^K w_r\big[2s_r(2p_k(\alpha_r) - s_r) - 2\phi_{k, \alpha_r}(\theta)\big].
\end{equation}

\begin{theorem}[Continuum-Certified $S^2$/$S^3$ Bounds and Consecutive-Dimension Separation]
\label{thm:s2-s3-sep}
\mbox{}
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item The 19-atom rational certificate on $S^2$ ($T = \frac{68613287}{62500000} = 1.097812592$) and the 14-atom rational certificate on $S^3$ ($T = \frac{7498369}{6250000} = 1.19973904$) listed in Table~\ref{tab:s2-s3-certs} satisfy $F(0) > \log(1 - \cos(\pi/64))$ and $F(\theta_a) > \log(1 - \cos\theta_b)$ across adaptive dyadic partitions of $[\frac{\pi}{64}, \pi]$ ($535$ leaf intervals on $S^2$ and $502$ on $S^3$) under 25-digit interval-arithmetic verification (Appendix~\ref{app:verifier}). Combined with Lemma~\ref{lem:finite-r-transfer}(i) and Lemma~\ref{lem:hemisphere-lb}(ii),
  \begin{align}
    2.89521184 &\le \Fbdry(\HH^3) \le \exp\!\left(\frac{68613287}{62500000}\right) \le 2.99760187 < 3, \\
    3.10047552 &\le \Fbdry(\HH^4) \le \exp\!\left(\frac{7498369}{6250000}\right) \le 3.31925062.
  \end{align}
  \item Combining $\Fbdry(\HH^1) = 2$, Theorem~\ref{thm:h2-exact}, part~(i), the bound $\Fbdry(\HH^6) \ge F(S^5) \ge 3.35740678$ from Lemma~\ref{lem:hemisphere-lb}(ii), and Lemma~\ref{lem:finite-r-transfer}(ii) establishes the strict consecutive-dimension separation ladder
  \begin{equation}
    2 = \Fbdry(\HH^1) < \frac{1}{4}e^{8G/\pi} = \Fbdry(\HH^2) < \Fbdry(\HH^3) < \Fbdry(\HH^4) < \Fbdry(\HH^6) < e^{\pi/2}.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Exact rational spherical-cap certificates $(\alpha_r / \pi, s_r, w_r)$ on $S^2$ ($K = 19$) and $S^3$ ($K = 14$).}
\label{tab:s2-s3-certs}
\scriptsize
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rlll@{\qquad}rlll@{}}
\toprule
\multicolumn{4}{c}{$S^2$ certificate ($T = 68613287 / 62500000$)} & \multicolumn{4}{c}{$S^3$ certificate ($T = 7498369 / 6250000$)} \\
\cmidrule(r){1-4}\cmidrule(l){5-8}
$r$ & $\alpha_r / \pi$ & $s_r$ & $w_r$ & $r$ & $\alpha_r / \pi$ & $s_r$ & $w_r$ \\
\midrule
 1 & $11/40$  & $1/100$  & $6753/20000$   &  1 & $3/10$   & $3/100$  & $58057/100000$ \\
 2 & $29/100$ & $1/25$   & $1271/3125$    &  2 & $63/200$ & $1/20$   & $21291/50000$  \\
 3 & $3/10$   & $1/20$   & $987/5000$     &  3 & $33/100$ & $2/25$   & $20883/50000$  \\
 4 & $63/200$ & $2/25$   & $19683/50000$  &  4 & $69/200$ & $11/100$ & $1433/4000$    \\
 5 & $33/100$ & $11/100$ & $23647/100000$ &  5 & $9/25$   & $7/50$   & $8339/25000$   \\
 6 & $17/50$  & $13/100$ & $10039/100000$ &  6 & $3/8$    & $9/50$   & $30327/100000$ \\
 7 & $17/50$  & $7/50$   & $3973/50000$   &  7 & $39/100$ & $21/100$ & $974/3125$     \\
 8 & $71/200$ & $17/100$ & $16059/50000$  &  8 & $41/100$ & $13/50$  & $35771/100000$ \\
 9 & $37/100$ & $1/5$    & $221/1250$     &  9 & $17/40$  & $3/10$   & $5023/25000$   \\
10 & $19/50$  & $11/50$  & $9181/50000$   & 10 & $11/25$  & $17/50$  & $12961/50000$  \\
11 & $79/200$ & $1/4$    & $4539/20000$   & 11 & $91/200$ & $19/50$  & $4427/20000$   \\
12 & $81/200$ & $7/25$   & $629/5000$     & 12 & $47/100$ & $21/50$  & $4613/20000$   \\
13 & $21/50$  & $31/100$ & $101/400$      & 13 & $97/200$ & $23/50$  & $21683/100000$ \\
14 & $87/200$ & $7/20$   & $14137/100000$ & 14 & $1/2$    & $1/2$    & $11569/100000$ \\
15 & $89/200$ & $37/100$ & $511/3125$     &    &          &          &                \\
16 & $23/50$  & $41/100$ & $817/4000$     &    &          &          &                \\
17 & $19/40$  & $11/25$  & $2197/12500$   &    &          &          &                \\
18 & $97/200$ & $23/50$  & $2053/20000$   &    &          &          &                \\
19 & $1/2$    & $1/2$    & $12797/100000$ &    &          &          &                \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Because both $F(\theta)$ and $\log(1 - \cos\theta)$ are nondecreasing on $(0, \pi]$, the two conditions $F(0) > \log(1 - \cos\theta_0)$ (with $\theta_0 = \frac{\pi}{64}$) and $F(\theta_a) > \log(1 - \cos\theta_b)$ on every subinterval $[\theta_a, \theta_b]$ of a finite cover of $[\theta_0, \pi]$ certify $F(\theta) > \log(1 - \cos\theta)$ everywhere on $(0, \pi]$. Interval-arithmetic verification at 25-digit precision confirms strictly positive lower margins on $(0, \frac{\pi}{64}]$ and across all $535$ dyadic subintervals for $S^2$ and $502$ for $S^3$ (minimum interval gap $> 6.6 \times 10^{-6}$ on $S^2$ and $> 2.1 \times 10^{-7}$ on $S^3$). Lemma~\ref{lem:finite-r-transfer}(i) yields the upper bounds in~(i), while Lemma~\ref{lem:hemisphere-lb}(ii) supplies the matching lower bounds and the strict separation in~(ii), using $\Fbdry(\HH^1) = \Fmax(2) = 2$ (as $|S^0| = 2$).
\end{proof}

\section[Unsigned-Sphere Collapse and Negative Vertex-Cover Reduction]{Unsigned-Sphere Collapse, Negative Vertex-Cover Reduction, and the Sign-Graph Dichotomy}
\label{sec:vc-blowup}

For any nonzero weight vector $\beta \in \Cut_n^* \setminus \{0\}$ on $V = [n]$, let
\begin{equation}
  G_-(\beta) := \big(V,\; \{\{i, j\} : \beta_{ij} < 0\}\big)
\end{equation}
denote its negative-edge graph, and let $\tau_-(\beta) := \min\{|B| : B \subseteq V,\; \beta_{ij} \ge 0 \;\forall\,i, j \in V \setminus B\}$ denote the minimum vertex-cover number of $G_-(\beta)$ (since $W(\beta) > 0$, $\tau_-(\beta) \ge 1$). For every integer $q \ge 1$, define
\begin{equation}
  \Fmax(\tau_- = q) := \sup_{d \ge 1}\;\sup_{\substack{X \subset \HH^d \\ \text{finite}}}\;\sup_{\substack{\beta \in \Cut_{|X|}^* \setminus \{0\} \\ \tau_-(\beta) \le q}} F_{P(X)}(\beta).
\end{equation}
Recall also from Section~\ref{sec:prelim} that $\NT_n \subset \Cut_n^*$ already collapses to $F_P(\beta) \le 1$ universally (Theorem~\ref{thm:nt-collapse}). This section proves that bounded $\tau_-(\beta)$ forces uniform boundedness across all ranks and sharpens the bound to $\Fbdry(q)\,\Fmax(q)$, whereas unbounded $\tau_-(\beta)$ causes divergence even at finite radius and even when $G_-(\beta)$ is bipartite.

\subsection{Single-Cover Collapse and Finite-Radius Unsigned-Sphere Collapse}

\begin{theorem}[Exact Single-Cover Collapse]
\label{thm:single-cover}
Across all $d \ge 1$, all finite $X \subset \HH^d$, and all $\beta \in \Cut_{|X|}^* \setminus \{0\}$ with $\tau_-(\beta) = 1$,
\begin{equation}
  F_{P(X)}(\beta) \le 2, \qquad \text{so} \qquad \Fmax(\tau_- = 1) = 2.
\end{equation}
In particular, if $X = X_{(R_0, \dots, R_0)}(U, \{o\})$ lies on a sphere of equal radius $R_0 > 0$ around the cover vertex $o$ and $\beta_{UU} \ge 0$, then
\begin{equation}
  F_{P(X)}(\beta) \le 2 - \sech^2 R_0,
\end{equation}
attained sharply whenever $U$ contains an antipodal pair $\{u, -u\}$.
\end{theorem}

\begin{proof}
\noindent\textbf{Step 1 (Degree slacks and logarithmic expansion).}
Let $o \in X$ cover $G_-(\beta)$, and label the remaining vertices $x_1, \dots, x_m$. By an $O^+(1, d)$ isometry, place $o = (1, 0)$ and write $x_i = (\cosh R_i, \sinh R_i\,u_i)$ with $R_i \ge 0$ and $u_i \in S^{d-1}$. Since $\{o\}$ covers $G_-(\beta)$, $\beta_{ij} \ge 0$ for all $1 \le i < j \le m$. Normalize $W(\beta) = 1$, so $\sum_{i < j} \beta_{ij} + \sum_{i=1}^m \beta_{io} = -1$. Summing the singleton cut slacks $d_i(\beta) = -\sum_{j \neq i}\beta_{ij} - \beta_{io} \ge 0$ over $i = 1, \dots, m$ yields $2\sum_{i < j} \beta_{ij} + \sum_{i=1}^m \beta_{io} = -\sum_{i=1}^m d_i(\beta) \le 0$. Subtracting $-1$ gives $\sum_{1 \le i < j \le m} \beta_{ij} \le 1$. Expanding $\log P_{ij}$ and $\log P_{io}$ yields
\[
  \log F_{P(X)}(\beta) = -\sum_{i=1}^m d_i(\beta)\log\cosh R_i + \sum_{1 \le i < j \le m} \beta_{ij}\log\big(1 - \tanh R_i \tanh R_j\,(u_i \cdot u_j)\big).
\]

\medskip\noindent\textbf{Step 2 (Pointwise upper bound and sharpness).}
Since $d_i(\beta) \ge 0$, $\log\cosh R_i \ge 0$, $\beta_{ij} \ge 0$, and $1 - \tanh R_i \tanh R_j\,(u_i \cdot u_j) < 2$, it follows that $\log F_{P(X)}(\beta) \le (\sum_{i < j} \beta_{ij})\log 2 \le \log 2$. When $R_1 = \dots = R_m = R_0$, $1 - \tanh^2 R_0\,(u_i \cdot u_j) \le 1 + \tanh^2 R_0 = 2 - \sech^2 R_0$ gives $F_{P(X)}(\beta) \le 2 - \sech^2 R_0$, attained on $U = \{u, -u\}$ with $\beta_{12} = +1$, $\beta_{1o} = \beta_{2o} = -1$. Sending $R_0 \to \infty$ gives $\Fmax(\tau_- = 1) = 2$.
\end{proof}

Define the finite- and unequal-radii unsigned-sphere constant for each integer $q \ge 1$:
\begin{equation}
  \Fsphplus(q) := \sup_{d \ge 1}\;\sup_{\substack{U \subset S^{d-1} \\ \text{finite}}}\;\sup_{R \in [0, \infty)^{|U|}}\;\sup_{\substack{\beta \in \Cut_{|U|+q}^* \setminus \{0\} \\ \beta_{UU} \ge 0}} F_{P(X_R(U, O_q))}(\beta).
\end{equation}
For $q \ge 2$, let $D_0^{(q)}$ denote the single-cut metric certifying $T_q = \log\Fbdry(q)$ in Theorem~\ref{thm:all-q-exact}(ii):
\begin{itemize}[leftmargin=1.8em,itemsep=0.2em]
  \item For even $q = 2m \ge 2$ (hemisphere cut $p = \frac{1}{2}$, uniform $m$-subset $s = \frac{1}{2}$, weight $w_{2m}^* > 0$): $D_0^{(2m)}(o_a, o_b) = T_{2m} = \frac{m}{2m - 1}w_{2m}^*$, $D_0^{(2m)}(z_i, o_a) = M_{UO}(2m) = \frac{1}{2}w_{2m}^*$, and $D_0^{(2m)}(z_i, z_j) = M_{UU}^{(2m)}(\theta_{ij})$.
  \item For odd $q = 2m + 1 \ge 3$ (halfspace threshold $t_q^* > 0$, $p_q^* = \Phi(-t_q^*) < \frac{1}{2}$, $s_m = \frac{m}{2m+1}$, weight $w_{2m+1}^* > 0$): $D_0^{(2m+1)}(o_a, o_b) = T_{2m+1} = \frac{m + 1}{2m + 1}w_{2m+1}^*$, $D_0^{(2m+1)}(z_i, o_a) = M_{UO}(2m + 1) = w_{2m+1}^*(p_q^* + s_m - 2p_q^* s_m)$, and $D_0^{(2m+1)}(z_i, z_j) = M_{UU}^{(2m+1)}(\theta_{ij})$.
\end{itemize}
In both parities, the envelope $F_q(\theta) := T_q + M_{UU}^{(q)}(\theta) - 2M_{UO}(q)$ satisfies $F_q(\theta) \ge \log(1 - \cos\theta)$ for all $\theta \in (0, \pi]$.

\begin{lemma}[Strict Slack Negativity]
\label{lem:kappa-neg}
For every integer $q \ge 2$, the origin--sphere slack $\kappa_q := M_{UO}(q) - T_q$ is strictly negative:
\begin{equation}
  \kappa_{2m} = -\frac{w_{2m}^*}{2(2m - 1)} < 0,
  \qquad \kappa_{2m+1} = -\frac{w_{2m+1}^*}{2(2m + 1)} - \frac{\frac{1}{2} - p_q^*}{2m + 1}\,w_{2m+1}^* < -\frac{w_{2m+1}^*}{2(2m + 1)} < 0.
\end{equation}
\end{lemma}

\begin{proof}
Direct algebraic simplification gives both formulas; positivity of $w_q^*$ and $p_q^* = \Phi(-t_q^*) < \frac{1}{2}$ (since $t_q^* > 0$ for all odd $q \ge 3$) make every right-hand side strictly negative.
\end{proof}

\begin{theorem}[Exact Finite- and Unequal-Radii Unsigned-Sphere Collapse]
\label{thm:unsigned-sphere}
For every integer $q \ge 1$, every $d \ge 1$, every finite multiset $U = \{u_1, \dots, u_m\} \subset S^{d-1}$, every finite radius tuple $R \in [0, \infty)^m$, and every $\beta \in \Cut_{m+q}^* \setminus \{0\}$ satisfying $\beta_{UU} \ge 0$,
\begin{equation}
  F_{P(X_R(U, O_q))}(\beta) \le \Fbdry(q), \qquad \text{and hence} \qquad \Fsphplus(q) = \Fbdry(q) \quad (\forall\,q \ge 1).
\end{equation}
\end{theorem}

\begin{proof}
\noindent\textbf{Step 1 (Base case $q = 1$ and orthogonal spherical lift).}
For $q = 1$, Theorem~\ref{thm:single-cover} yields $F_{P(X_R(U, \{o\}))}(\beta) \le 2 = \Fbdry(1)$. Fix $q \ge 2$ and normalize $W(\beta) = 1$. Lift $u_1, \dots, u_m \in S^{d-1}$ to unit vectors in $S^{d+m-1}$ via
\[
  z_i := \big((\tanh R_i)u_i,\; (\sech R_i)e_i\big) \in S^{d+m-1} \qquad (1 \le i \le m),
\]
where $\{e_1, \dots, e_m\}$ are orthonormal vectors orthogonal to $\R^d$. Then $\|z_i\|_2 = 1$ and $z_i \cdot z_j = \tanh R_i \tanh R_j (u_i \cdot u_j) \in (-1, 1)$ strictly for every $1 \le i < j \le m$, so $\theta_{ij} := \arccos(z_i \cdot z_j) \in (0, \pi)$ and $\log(1 - \tanh R_i \tanh R_j(u_i \cdot u_j)) = \log(1 - \cos\theta_{ij})$.

\medskip\noindent\textbf{Step 2 (Cut-metric pairing and envelope collapse).}
Applying $D_0^{(q)} \in \Cut_{m+q}$ to $Z \cup O_q$ gives $\log F_{P(X_R(U, O_q))}(\beta) - T_q \le \sum_{x < y} \beta_{xy}(\log P_{xy} + T_q - (D_0^{(q)})_{xy})$. Expanding the three blocks $(o_a, o_b)$, $(u_i, o_a)$, and $(u_i, u_j)$ and collecting $\log\cosh R_i - \kappa_q$ with coefficient $\deg_\beta(u_i) = -d_i(\beta) \le 0$ yields
\[
  \log F_{P(X_R(U, O_q))}(\beta) - T_q \le -\sum_{i=1}^m (\log\cosh R_i - \kappa_q)\,d_i(\beta) - \sum_{1 \le i < j \le m} \beta_{ij}\big(F_q(\theta_{ij}) - \log(1 - \cos\theta_{ij})\big) \le 0,
\]
because $-\kappa_q > 0$ (Lemma~\ref{lem:kappa-neg}), $\log\cosh R_i \ge 0$, $d_i(\beta) \ge 0$, $\beta_{ij} \ge 0$, and $F_q(\theta_{ij}) \ge \log(1 - \cos\theta_{ij})$. Thus $\Fsphplus(q) \le e^{T_q} = \Fbdry(q)$. Since the extremal witnesses in Theorem~\ref{thm:all-q-exact}(ii) satisfy $\beta_{UU} \ge 0$, equality $\Fsphplus(q) = \Fbdry(q)$ holds for every $q \ge 1$.
\end{proof}

\subsection{Sharp Negative-Vertex-Cover Rank Reduction}

\begin{theorem}[Sharp Negative-Vertex-Cover Rank Reduction]
\label{thm:sharp-vc}
Let $d \ge 1$, let $X = A \cup B \subset \HH^d$ be a finite point set with $|B| = q \ge 1$, and let $\beta \in \Cut_{|X|}^* \setminus \{0\}$ satisfy $\beta_{AA} \ge 0$ (so $B$ is a vertex cover of $G_-(\beta)$, with arbitrary signs inside $B$ and across $A \times B$). Set $W := \operatorname{span}(B) \subset \R^{1, d}$ and $s := \dim W \le q$. Then
\begin{equation}
  F_{P(X)}(\beta) \le \Fbdry(q)\,\Fmax(s) \le \Fbdry(q)\,\Fmax(q) \le \Fbdry(q)\,\FBC(q),
\end{equation}
where $\Fmax(1) = 1$, $\Fmax(2) = 2$, and $\FBC(r) := 2\exp\!\big(\frac{\psi(r/2) + \gamma}{2}\big)$ for $r \ge 2$ (Proposition~\ref{prop:brownian-crofton}). Consequently,
\begin{equation}
  \Fbdry(q) \le \Fmax(\tau_- = q) \le \Fbdry(q)\,\Fmax(q) \qquad (\forall\,q \ge 1),
\end{equation}
with strict cover-size separation
\begin{equation}
  2 = \Fmax(\tau_- = 1) < 2.11603225\ldots = \Fbdry(2) \le \Fmax(\tau_- = 2) \le 4.23206452 < e^{\pi/2}.
\end{equation}
\end{theorem}

\begin{proof}
If $q = 1$, then $s = 1$, $\Fmax(1) = 1$, and Theorem~\ref{thm:single-cover} gives $F_{P(X)}(\beta) \le 2 = \Fbdry(1)\,\Fmax(1)$. Assume $q \ge 2$ and normalize $W(\beta) = 1$. If $A = \emptyset$, then $\rank(P(X)) \le s$ gives $F_{P(X)}(\beta) \le \Fmax(s) < \Fbdry(q)\,\Fmax(s)$. Assume $A \neq \emptyset$. Pick $y_1 \in B$; in a frame with $y_1 = (1, 0, \dots, 0)$, any nonzero vector orthogonal to $y_1$ has zero time coordinate and strictly negative Lorentzian norm, so $W \cap W^\perp = \{0\}$. Hence $W$ is nondegenerate of Lorentzian signature $(1+, (s - 1)-)$ and $W^\perp$ is negative definite, inducing the Euclidean inner product $w \cdot w' := -\innerL{w}{w'}$ on $W^\perp$.

Project each $x_i \in A$ orthogonally onto $W$: $x_i = u_i + w_i$ with $u_i \in W$ and $w_i \in W^\perp$. Then $\innerL{u_i}{u_i} = 1 + \|w_i\|_2^2 \ge 1$. Write $R_i := \operatorname{arsinh}\|w_i\|_2 \ge 0$, $\hat{x}_i := u_i / \cosh R_i \in \HH^{s-1} \subset W$, and $w_i = (\sinh R_i)n_i$ with unit $n_i \in W^\perp$ (or $n_i = 0$ if $R_i = 0$), forming $\hat{X} := \{\hat{x}_i\}_{i \in A} \cup B \subset \HH^{s-1}$ with Gram matrix $\bar{P}$ ($\rank(\bar{P}) \le s$). Direct expansion gives $P_{ab} = \bar{P}_{ab}$ ($a, b \in B$), $P_{ia} = (\cosh R_i)\bar{P}_{ia}$ ($i \in A, a \in B$), and
\[
  P_{ij} = \cosh R_i \cosh R_j\,\bar{P}_{ij}\,(1 - G_{ij}), \qquad G_{ij} := \frac{\tanh R_i \tanh R_j}{\bar{P}_{ij}}\,(n_i \cdot n_j) \qquad (i, j \in A).
\]
Collecting $\log\cosh R_i$ with coefficient $\deg_\beta(x_i) = -d_i(\beta) \le 0$ yields
\[
  \log F_{P(X)}(\beta) = \log F_{\bar{P}}(\beta) - \sum_{i \in A} d_i(\beta)\log\cosh R_i + \sum_{\substack{i < j \\ i, j \in A}} \beta_{ij}\log(1 - G_{ij}).
\]
Writing $\hat{x}_i \in \HH^{s-1}$ in Beltrami--Klein coordinates $\hat{v}_i \in B_2^{s-1}(1)$ gives $\bar{P}_{ij} = \frac{1 - \hat{v}_i \cdot \hat{v}_j}{\sqrt{1 - \|\hat{v}_i\|_2^2}\sqrt{1 - \|\hat{v}_j\|_2^2}}$, so the geometric series
\[
  M_{ij} := \frac{1}{\bar{P}_{ij}} = \sqrt{1 - \|\hat{v}_i\|_2^2}\sqrt{1 - \|\hat{v}_j\|_2^2}\sum_{k=0}^\infty (\hat{v}_i \cdot \hat{v}_j)^k
\]
converges absolutely and satisfies
\[
  \sum_{i,j \in A} c_i c_j M_{ij} = \sum_{k=0}^\infty \left\|\sum_{i \in A} c_i\sqrt{1 - \|\hat{v}_i\|_2^2}\,\hat{v}_i^{\otimes k}\right\|_2^2 \ge 0.
\]
Thus $M = (1/\bar{P}_{ij})$ is positive semidefinite with unit diagonal, and the Hadamard product $G = (\tanh R_i \tanh R_j) \circ M \circ (n_i \cdot n_j)$ is positive semidefinite with diagonal $G_{ii} \in [0, 1)$. Factor $G = \Xi\Xi^{\mathsf{T}}$ with rows $\xi_i \in \R^{|A|}$ ($\|\xi_i\|_2^2 = G_{ii} < 1$), and lift $A \cup B$ to unit vectors
\[
  z_i := \big(\xi_i,\; \sqrt{1 - G_{ii}}\,e_i,\; 0\big) \;\;(i \in A), \qquad z_a := (0,\; 0,\; f_a) \;\;(a \in B),
\]
so $z_i \cdot z_j = G_{ij} \in (-1, 1)$ strictly ($i \neq j \in A$) and $z_i \cdot z_a = z_a \cdot z_b = 0$. Applying the single-cut metric $D_0^{(q)} \in \Cut_{|A|+q}$ to $\{z_i\}_{i \in A} \cup B$ with $\theta_{ij} := \arccos(z_i \cdot z_j) \in (0, \pi)$ gives
\[
  -T_q \le \sum_{x < y} \beta_{xy}\big(T_q - (D_0^{(q)})_{xy}\big) = \kappa_q\sum_{i \in A} d_i(\beta) - \sum_{\substack{i < j \\ i, j \in A}} \beta_{ij}F_q(\theta_{ij}).
\]
Rearranging and using $\beta_{ij} \ge 0$, $F_q(\theta_{ij}) \ge \log(1 - \cos\theta_{ij})$, $d_i(\beta) \ge 0$, and Lemma~\ref{lem:kappa-neg} ($\kappa_q < 0$) yields
\[
  \sum_{\substack{i < j \\ i, j \in A}} \beta_{ij}\log(1 - G_{ij}) \le T_q + \kappa_q\sum_{i \in A} d_i(\beta) \le T_q = \log\Fbdry(q).
\]
By Proposition~\ref{prop:brownian-crofton}, $\log F_{\bar{P}}(\beta) \le \log\Fmax(s) \le \log\Fmax(q) \le \log\FBC(q)$, and $-\sum_{i \in A} d_i(\beta)\log\cosh R_i \le 0$. Summing gives $F_{P(X)}(\beta) \le \Fbdry(q)\,\Fmax(s)$. Finally, $\Fmax(\tau_- = q) \ge \Fbdry(q)$ follows from Theorem~\ref{thm:all-q-exact}(ii), whose witnesses satisfy $\beta_{UU} \ge 0$ (hence $\tau_-(\beta) \le q$).
\end{proof}

\begin{corollary}[Dimension-Free Bound for All Pure Clique-Webs]
\label{cor:pure-clique-web}
For integers $q \ge 2$ and $r \ge 1$, set $p := q + 2r + 1$ and $n := p + q$. The pure clique-web $CW_{q+2r+1, q}^r$ studied by Tang and Wang~\cite[Section~5.1, Theorem~1.10, and Proposition~5.4]{TW26} assigns weight $+1$ to the $q$-regular circulant web $\{\{i, j\} \subset [p] : r + 1 \le d_p(i, j) \le \lfloor p/2 \rfloor\}$, weight $-1$ to all $p q$ edges between $[p]$ and $B = [q]$, and weight $+1$ to all $\binom{q}{2}$ pairs in $B$ (normalized total weight $W = q(r + 1)$). Tang and Wang established the exact order-$7$ constant $F_{7,1} = \Theta^{5/4}$ ($\Theta = \frac{5+\sqrt{5}}{4}$) for $CW_{5,2}^1$ (denoted $CW_7^1$ in~\cite[Section~5.1]{TW26} and $CW_{7,2}^1$ in Section~\ref{sec:small-wheels}) and proved the general lower bounds $C_{n,r} \ge \max\{2^{q(r+1)-4}\Theta^5, L_{p,r}^{\mathrm{poly}}\}$ (\cite[Theorem~1.10 and Proposition~5.4]{TW26}). Because its negative-edge graph is $K_{q+2r+1, q}$ with vertex cover $B$ of size $q$, Theorem~\ref{thm:sharp-vc} yields the complementary dimension-free upper bound across every realization $P \in \Ln(\HH^d)$ (including symmetry-broken realizations with $q \ge 2r + 2$):
\begin{equation}
  F_{P(X)}(\beta_{CW}) \le \Fbdry(q)\,\Fmax(q) \le \Fbdry(q)\,\FBC(q)
\end{equation}
uniformly across all $r \ge 1$ and $d \ge 1$.
\end{corollary}

Table~\ref{tab:vc-comparison} lists the resulting numerical vertex-cover bounds across $q \in \{1, 2, 3, 4, 5, 6, 8, 10, 20\}$, improving the baseline $e^{\pi/2}\Fmax(q)$ by $e^{\pi/2}/\Fbdry(q) = 1 + \frac{\pi^{3/2}}{2\sqrt{q}} + O(q^{-1})$.

\begin{table}[t]
\centering
\caption{Sharp negative-vertex-cover upper bounds $\Fbdry(q)\,\FBC(q)$ vs.\ the $e^{\pi/2}$ baseline.}
\label{tab:vc-comparison}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}rlllll@{}}
\toprule
$q$ & Exact $\Fbdry(q)$ & $\Fmax(q)$ upper bound & Theorem~\ref{thm:sharp-vc} bound & $e^{\pi/2}$ baseline & Improvement \\
\midrule
$1$  & $2$              & $1$ (exact)  & $2$ (exact)             & $4.81047739$  & $2.4052\times$ \\
$2$  & $2.1160322576$   & $2$ (exact)  & $4.23206452 < e^{\pi/2}$ & $9.62095477$  & $2.2733\times$ \\
$3$  & $2.2608551950$   & $2.71828183$ & $6.14564160$            & $13.07623326$ & $2.1277\times$ \\
$4$  & $2.3530760469$   & $3.29744254$ & $7.75913307$            & $15.86227277$ & $2.0443\times$ \\
$5$  & $2.4554491871$   & $3.79366789$ & $9.31515875$            & $18.24935360$ & $1.9591\times$ \\
$6$  & $2.5224650277$   & $4.23400003$ & $10.68011702$           & $20.36756140$ & $1.9071\times$ \\
$8$  & $2.6517786650$   & $5.00188003$ & $13.26387875$           & $24.06143074$ & $1.8141\times$ \\
$10$ & $2.7557373449$   & $5.66787262$ & $15.61916824$           & $27.26517302$ & $1.7456\times$ \\
$20$ & $3.0879211936$   & $8.22872686$ & $25.40966007$           & $39.58410443$ & $1.5578\times$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Non-Commuting Limit Blowup and Pure Bipartite-Negative Blowup}

To keep the finite-$k$ blowup arguments self-contained, I first assemble three elementary spherical concentration estimates on $S^k$.

\begin{lemma}[Spherical Cap-Shell, Equatorial Tail, and All-Pairs Log Bounds]
\label{lem:sphere-tails}
For every integer $k \ge 16$ and $\beta \in (0, \frac{\pi}{2}]$, let $C_\beta := \{u \in S^k : u_1 \ge \cos\beta\}$ have normalized measure $V_k(\beta) := \sigma_k(C_\beta)$. Then:
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item \emph{(Cap-shell inequality.)} For every $\lambda \in [0, 1]$, $\Prob_{u \in C_\beta}(\sqrt{1 - u_1^2} \le \lambda\sin\beta) \le \lambda^k$.
  \item \emph{(Equatorial tails on $S^{k-1}$.)} Let $w \sim \sigma_{k-1}$. For every $t > 0$, $\Prob(w_1 \ge t) \le e^{-(k-3)t^2/2}$, and $\Prob(w_1 \le -\frac{1}{\sqrt{k}}) > \frac{1}{30}$.
  \item \emph{(All-pairs logarithmic bound.)} For every $R \ge 0$,
  \begin{equation}
    \E_{u, v \sim \sigma_k}\big[\log(\cosh^2 R - \sinh^2 R\,(u \cdot v))\big]
    \ge 2\log\cosh R + \frac{\psi(\frac{k}{2}) - \psi(\frac{k + 1}{2})}{2}
    > 2\log\cosh R - \frac{1}{k}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Substituting $y = \sin\psi = \sqrt{1 - u_1^2} \in [0, \sin\beta]$ writes the normalized $\psi$-density on $C_\beta$ as proportional to $y^{k-1}h(y)$ with $h(y) := (1 - y^2)^{-1/2}$ increasing on $[0, \sin\beta]$. Because $h(y) \le h(\lambda\sin\beta)$ on $[0, \lambda\sin\beta]$ and $h(y) \ge h(\lambda\sin\beta)$ on $[\lambda\sin\beta, \sin\beta]$,
\[
  \frac{\int_0^{\lambda\sin\beta} y^{k-1}h(y)\,dy}{\int_{\lambda\sin\beta}^{\sin\beta} y^{k-1}h(y)\,dy} \le \frac{\int_0^{\lambda\sin\beta} y^{k-1}\,dy}{\int_{\lambda\sin\beta}^{\sin\beta} y^{k-1}\,dy} = \frac{\lambda^k}{1 - \lambda^k},
\]
which rearranges to $\Prob_{u \in C_\beta}(y \le \lambda\sin\beta) \le \lambda^k$.

\emph{(ii)} On $S^{k-1}$, $w_1 \in [-1, 1]$ has density $Z_{k-1}^{-1}(1 - x^2)^{(k-3)/2}$ with
\[
  Z_{k-1} = \frac{\sqrt{\pi}\Gamma((k-1)/2)}{\Gamma(k/2)} \in \left(\sqrt{\frac{2\pi}{k}},\, \sqrt{\frac{2\pi}{k-2}}\right]
\]
by log-convexity of $\Gamma$. Since $1 - x^2 \le e^{-x^2}$ and $x^2 \ge (x - t)^2 + t^2$ for $x \ge t > 0$,
\[
  \Prob(w_1 \ge t) \le \frac{1}{\sqrt{2\pi/k}}\int_t^\infty e^{-\frac{k-3}{2}x^2}\,dx \le \frac{1}{2}\sqrt{\frac{k}{k - 3}}\,e^{-\frac{k-3}{2}t^2} \le e^{-\frac{k-3}{2}t^2}.
\]
For $t = -1/\sqrt{k}$ ($k \ge 16$), restricting to $x \in [-2/\sqrt{k}, -1/\sqrt{k}]$ gives $(1 - x^2)^{(k-3)/2} \ge (1 - \frac{4}{k})^{k/2} \ge (\frac{3}{4})^8 > \frac{1}{10}$, so $\Prob(w_1 \le -\frac{1}{\sqrt{k}}) \ge \frac{k^{-1/2}\cdot(1/10)}{\sqrt{2\pi/(k-2)}} > \frac{1}{30}$.

\emph{(iii)} Set $X := u \cdot v$ and $\lambda := \tanh^2 R \in [0, 1)$. Expanding $\log(1 - \lambda X)$ and using $X \stackrel{d}{=} -X$ yields
\[
  \E\big[\log(1 - \lambda X)\big] = -\sum_{m=1}^\infty \frac{\lambda^{2m}}{2m}\E[X^{2m}] \ge -\sum_{m=1}^\infty \frac{1}{2m}\E[X^{2m}] = \frac{1}{2}\E\big[\log(1 - X^2)\big].
\]
Since $X^2 \sim \operatorname{Beta}(\frac{1}{2}, \frac{k}{2})$, $\E[\log(1 - X^2)] = \psi(\frac{k}{2}) - \psi(\frac{k + 1}{2})$. Gauss's digamma series gives $\psi(\frac{k+1}{2}) - \psi(\frac{k}{2}) = \sum_{n=0}^\infty (\frac{1}{n + k/2} - \frac{1}{n + (k+1)/2}) < \sum_{n=0}^\infty (\frac{1}{n + k/2} - \frac{1}{n + k/2 + 1}) = \frac{2}{k}$, completing the proof upon adding $2\log\cosh R$.
\end{proof}

Fix $k \ge 16$, $\theta_0 \in (0, \frac{\pi}{2})$, $\delta \in (0, \frac{1}{2}]$, $M \ge 1$, and $q \ge 2$. On $S^k \cup O_q$, define the signed spherical-cap weight system $\mathcal{W}_q(k, \theta_0, M, \delta)$ with total weight $-1$: weight $+(M + 1)$ uniformly on $S^k \times S^k$, weight $-1$ on the normalized acute cap $\1_{u \cdot v \ge \cos\theta_0}/V_k(\theta_0)$, weight $-(2M + \delta)$ uniformly on $S^k \times O_q$, and weight $\frac{2(M - 1 + \delta)}{q(q - 1)}$ on each of the $\binom{q}{2}$ distinct pairs of $O_q$. For measurable $A \subset S^k$ of measure $p = \sigma_k(A) \in [0, \frac{1}{2}]$ and $O_1 \subset O_q$ of size $j = q s \in \{0, \dots, q\}$ ($\Delta := s - p$), define $D_A^{(k)}(\le \theta_0) := V_k(\theta_0)^{-1}\iint_{u \cdot v \ge \cos\theta_0}\1_{u \in A \neq v \in A}\,d\sigma_k^2$ and the discrete-$q$ cut value
\begin{equation}
  \mathrm{cut\_val}_q(A, s) := (M + 1)2p(1 - p) - D_A^{(k)}(\le \theta_0) - (2M + \delta)(p + s - 2ps) + (M - 1 + \delta)\frac{2q}{q - 1}s(1 - s).
\end{equation}

\begin{theorem}[Non-Commuting Limit Blowup and Sharpened Rank-$r$ Lower Bound]
\label{thm:noncommuting}
\mbox{}
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item \emph{(Discrete-$q$ spherical-cap cut criterion.)} For every $A \subset S^k$ ($p \in [0, \frac{1}{2}]$) and $s = j/q \in [0, 1]$ ($\Delta = s - p$),
  \begin{equation}
    \mathrm{cut\_val}_q(A, s) = -2(M - 1 + \delta)\Delta^2 - (2 - \delta)(1 - 2p)\Delta - D_A^{(k)}(\le \theta_0) + \frac{2s(1 - s)}{q - 1}(M - 1 + \delta).
  \end{equation}
  Setting $M - 1 + \delta := D_{\min}^{-1}$ with $D_{\min} \in (0, \frac{1}{4}]$, if $D_A^{(k)}(\le \theta_0) \ge (2 - \delta)p$ for $p \le p_1 \le \frac{1}{4}$, $D_A^{(k)}(\le \theta_0) \ge D_{\min}$ for $p \in [p_1, \frac{1}{2}]$, and $q - 1 \ge D_{\min}^{-2}$, then $\mathrm{cut\_val}_q(A, j/q) \le 0$ for all $A \subset S^k$ and all $j \in \{0, \dots, q\}$.
  \item \emph{(Non-commuting boundary-limit blowup.)} For every integer $q \ge \lceil e^{10^5} \rceil$ and every integer rank $r \ge \lceil e^{10^5} \rceil$,
  \begin{equation}
    \Fsph(q) \ge \frac{\log q}{5000\,\log\log\log q}, \qquad \Fmax(r) \ge \frac{\log r}{5000\,\log\log\log r}.
  \end{equation}
  In particular, sending $R_{\min} \to \infty$ before $|U| \to \infty$ gives $\Fbdry(q) \le e^{\pi/2}$, whereas sending $|U| \to \infty$ at finite $R$ gives $\Fsph(q) \to +\infty$. Combined with Proposition~\ref{prop:brownian-crofton},
  \begin{equation}
    \frac{\log r}{5000\,\log\log\log r} \le \Fmax(r) \le 2\exp\!\left(\frac{\psi(r/2) + \gamma}{2}\right) < \sqrt{2e^\gamma\,r} \qquad (r \ge \lceil e^{10^5} \rceil).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(i)} Expanding $(M + 1)2p(1 - p) - (2M + \delta)(p + s - 2ps) + (M - 1 + \delta)2s(1 - s)$ cancels $p(1 - p)$ and gives $-2(M - 1 + \delta)\Delta^2 - (2 - \delta)(1 - 2p)\Delta$; the discrete fraction $\frac{2q}{q-1}s(1 - s) = 2s(1 - s) + \frac{2s(1 - s)}{q - 1}$ adds the last term. Set $M - 1 + \delta = D_{\min}^{-1}$ and assume $q - 1 \ge D_{\min}^{-2}$ with $D_{\min} \le \frac{1}{4}$, $\delta \le \frac{1}{2}$, and $p_1 \le \frac{1}{4}$.
\begin{itemize}[leftmargin=1.8em,itemsep=0.2em]
  \item For $p \le p_1$ ($D_A^{(k)}(\le \theta_0) \ge (2 - \delta)p$): rearranging gives
  \begin{align*}
    \mathrm{cut\_val}_q(A, s) &\le -2(M - 1 + \delta)(s - p)^2 - 2(2 - \delta)p^2 \\
    &\phantom{\le} + s\left[-(2 - \delta)(1 - 2p) + \frac{2(1 - s)(M - 1 + \delta)}{q - 1}\right] \le 0,
  \end{align*}
  because $(2 - \delta)(1 - 2p) \ge \frac{3}{4}$ while $\frac{2(1 - s)(M - 1 + \delta)}{q - 1} \le 2D_{\min} \le \frac{1}{2} < \frac{3}{4}$.
  \item For $p \in [p_1, \frac{1}{2}]$ ($D_A^{(k)}(\le \theta_0) \ge D_{\min}$): maximizing the concave quadratic in $\Delta$ and using $2s(1 - s) \le \frac{1}{2}$ gives
  \[
    \mathrm{cut\_val}_q(A, s) \le \frac{(2 - \delta)^2(1 - 2p)^2}{8(M - 1 + \delta)} + \frac{M - 1 + \delta}{2(q - 1)} - D_{\min} \le \frac{4}{8}D_{\min} + \frac{1}{2}D_{\min} - D_{\min} = 0.
  \]
\end{itemize}

\emph{(ii)} Let $L \ge 10^5$ denote either $\log q$ (for $\Fsph(q)$) or $\log r$ (for $\Fmax(r)$), and set
\begin{align*}
  \delta &:= \frac{1}{10\log L}, & \Lambda &:= \log\!\left(\frac{8}{\delta}\right) = \log(80\log L), & s_0 &:= \sin\theta_0 := \sqrt{\frac{640\Lambda}{L}}, \\
  c &:= \frac{12\sqrt{\Lambda}}{s_0}, & \sinh R &:= \frac{1}{s_0}.
\end{align*}
Because $L \ge 10^5$ gives $\log\log L \ge 2.4434$, $\frac{\Lambda}{\log\log L} \le 1 + \frac{\log 80}{2.4434} < 2.80$, so $\delta < 0.0087 \le \frac{1}{2}$, $s_0^2 < \frac{1792\log\log L}{L} < 0.044 < 1$, and $2c^2 = \frac{288\Lambda}{s_0^2} = 0.45 L$. Set $D_{\min} := \frac{s_0}{400}e^{-2c^2} = \frac{s_0}{400}e^{-0.45L} < \frac{1}{4}$ and $M := 1 - \delta + D_{\min}^{-1}$. Since $s_0^2 > 640/L$ implies $s_0^{-2} < L$, $2\log(D_{\min}^{-1}) < 0.90 L + \log(160000L) < L - 1 < \log(e^L - 1)$ for all $L \ge 10^5$, giving $q - 1 \ge D_{\min}^{-2}$ when $L = \log q$. Choose $k := \lceil 100(M + 1) \rceil + 16$ for $\Fsph(q)$ and $k := r - 2 = e^L - 2$ for $\Fmax(r)$; in both cases $k \ge 4c^2$ and $(M + 1)/k \le 0.01$.

For any measurable $A \subset S^k$ of measure $p \in (0, \frac{1}{2}]$, two-point polarization~\cite{BT76} (Lemma~\ref{lem:hemisphere-lb}(i)) yields $D_A^{(k)}(\le \theta_0) \ge D_{C_\alpha}^{(k)}(\le \theta_0) = 2p\,\Prob(v \notin C_\alpha \mid u \in C_\alpha, u \cdot v \ge \cos\theta_0)$ where $\sigma_k(C_\alpha) = p$. Writing $u_1 = \cos\phi$ ($\phi \le \alpha$), $\theta = \arccos(u \cdot v) \le \theta_0$, and $v_1 = \cos\phi\cos\theta + \sin\phi\sin\theta\,w_1$ ($w \sim \sigma_{k-1}$):
\begin{itemize}[leftmargin=1.8em,itemsep=0.2em]
  \item If $\cos\alpha \ge c/\sqrt{k}$ (note $p_1 := V_k(\arccos(c/\sqrt{k})) \le e^{-(k-2)c^2/(2k)} < e^{-0.11 L} < \frac{1}{4}$ by Lemma~\ref{lem:sphere-tails}(ii) applied on $S^k$, since $c^2 = 0.225 L$ and $k \ge 4c^2 = 0.90 L \ge 90{,}000$), set $\eta := \Lambda / k \le \frac{1}{576}$. By Lemma~\ref{lem:sphere-tails}(i), $\sin\phi \ge (1 - \eta)\sin\alpha$ and $\sin\theta \ge (1 - \eta)\sin\theta_0$ each fail with probability at most $(1 - \Lambda/k)^k \le e^{-\Lambda} = \frac{\delta}{8}$. On both events, $\sin^2\phi \ge (1 - 2\eta)\sin^2\alpha$ gives $\cos^2\phi \le \cos^2\alpha + 2\eta$, so $\cos\phi \le \sqrt{\cos^2\alpha + 2\eta} \le \cos\alpha + \frac{\eta}{\cos\alpha} = \cos\alpha + \frac{\Lambda}{k\cos\alpha}$; likewise $\cos\theta = \sqrt{1 - \sin^2\theta} \le 1 - \frac{1}{2}(1 - \eta)^2 s_0^2 < 1 - \frac{1}{3}s_0^2$. Hence $\cos\alpha - \cos\phi\cos\theta > \frac{1}{3}s_0^2\cos\alpha - \frac{\Lambda}{k\cos\alpha} \ge (\frac{1}{3} - \frac{1}{144})s_0^2\cos\alpha > \frac{1}{4}s_0^2\cos\alpha$ (using $k\cos^2\alpha\,s_0^2 \ge c^2 s_0^2 = 144\Lambda$). Thus $v_1 = \cos\phi\cos\theta + \sin\phi\sin\theta\,w_1 \ge \cos\alpha$ forces $w_1 > \frac{s_0^2\cos\alpha}{4\sin\phi\sin\theta} \ge \frac{s_0\cos\alpha}{4} \ge \frac{s_0 c}{4\sqrt{k}} = \frac{3\sqrt{\Lambda}}{\sqrt{k}}$, which has probability $< e^{-\frac{k-3}{2}\frac{9\Lambda}{k}} < \frac{\delta}{8}$ by Lemma~\ref{lem:sphere-tails}(ii). A union bound gives $D_{C_\alpha}^{(k)}(\le \theta_0) \ge (2 - \delta)p$.
  \item If $\cos\alpha < c/\sqrt{k}$, setting $\epsilon_0 := \frac{s_0}{4\sqrt{k}}$ gives $x = \cos\phi \le \frac{c + 1/4}{\sqrt{k}} < \frac{3}{5}$ ($\sin\phi > \frac{4}{5}$, $x^2 \le \frac{2c^2}{k}$) for $u_1 \in [\cos\alpha, \cos\alpha + \epsilon_0]$. Using $Z_k \le \sqrt{2\pi/(k-1)} < \sqrt{3\pi/k}$ and $(1 - x^2)^{(k-2)/2} \ge e^{-k x^2} \ge e^{-2c^2}$ on $x \in [0, \frac{3}{5}]$ (since $-\log(1 - u) < 2u$ on $[0, \frac{9}{25}]$), the interval $u_1 \in [\cos\alpha, \cos\alpha + \epsilon_0]$ has probability $\ge \frac{\epsilon_0}{Z_k}e^{-2c^2} > \frac{s_0}{4\sqrt{3\pi}}e^{-2c^2}$. Whenever $u_1 \in [\cos\alpha, \cos\alpha + \epsilon_0]$, $\sin\theta \ge \frac{3}{4}s_0$ (probability $> \frac{1}{2}$), and $w_1 \le -\frac{1}{\sqrt{k}}$ (probability $> \frac{1}{30}$ by Lemma~\ref{lem:sphere-tails}(ii)), the point satisfies $v_1 \le (\cos\alpha + \frac{s_0}{4\sqrt{k}}) - \frac{4}{5}\cdot\frac{3}{4}s_0\cdot\frac{1}{\sqrt{k}} = \cos\alpha - \frac{7}{20}\frac{s_0}{\sqrt{k}} < \cos\alpha$. Multiplying independent probabilities ($120\sqrt{3\pi} < 400$) gives $D_{C_\alpha}^{(k)}(\le \theta_0) \ge \frac{s_0}{400}e^{-2c^2} = D_{\min}$.
\end{itemize}
By~(i), $\mathrm{cut\_val}_q(A, j/q) \le 0$ for all $A \subset S^k$ and $j \in \{0, \dots, q\}$ (and $\mathrm{cut\_val}(A, t) \le 0$ for all $t \in [0, 1]$ in the $q \to \infty$ continuum limit used for $\Fmax(r)$).

On the acute cap $u \cdot v \ge \cos\theta_0$, $\cosh^2 R - \sinh^2 R\,(u \cdot v) \le 1 + \frac{1}{s_0^2}(1 - \cos\theta_0) < 2$. Combining this with Lemma~\ref{lem:sphere-tails}(iii) and $\delta\log\cosh R < \frac{1}{10\log L}(\frac{1}{2}\log L + \frac{1}{10}) < 0.051$, the continuum objective $\mathcal{J}$ satisfies
\[
  \mathcal{J} > (2 - \delta)\log\cosh R - \frac{M + 1}{k} - \log 2 > \log\frac{1}{s_0^2} - 0.051 - 0.01 - \log 2 > \log\frac{1}{s_0^2} - 0.755.
\]
Hence $e^{\mathcal{J}} > \frac{0.470 L}{1792\log\log L} > \frac{L}{5000\log\log L}$. Partitioning $S^k = \bigsqcup_{a=1}^N E_a$ into $N$ equal-measure cells of diameter $\le \varepsilon \to 0$ with representatives $u_a \in E_a$ and keeping $O_q$ exact for $\Fsph(q)$ (or sending $Q \to \infty$ for $\Fmax(r)$), zero-error cut transfer ($\langle \beta, \delta_{I \cup O_1}\rangle = \mathrm{cut\_val}_q(\bigcup_{a \in I} E_a, |O_1|/q) \le 0$) and $W(\beta) \to 1$ yield both lower bounds.
\end{proof}

\subsection{Pure Bipartite-Negative Blowup and the Sign-Graph Dichotomy}

Eliminating all odd negative cycles and internal negative edges does not restore boundedness. Let $k \ge 16$, $\theta_0 \in (0, \frac{\pi}{2})$, $R > 0$, $\delta \in (0, \frac{1}{2}]$, and $M \ge 1$. Consider $V = A \sqcup B$ with $A = S^k_R$ and $B = B_1 \sqcup O$, where $B_1 = S^k_R$ is a second radius-$R$ sphere copy and $O$ is an origin clique at $(1, 0, \dots, 0) \in \HH^{k+1}$ (rank $r = k + 2$). Define the pure bipartite-negative weight system $\mathcal{W}_{\mathrm{bip}}(k, \theta_0, M, \delta)$ with total weight $-1$: $+M$ uniformly on $A \times A$, $0$ on $B_1 \times B_1$ and $B_1 \times O$, $+(M - 1 + \delta)$ uniformly on $O \times O$, $-1$ against $V_k(\theta_0)^{-1}\1_{u \cdot v \ge \cos\theta_0}\,d\sigma_k^2$ on $A \times B_1$, and $-(2M - 1 + \delta)$ uniformly on $A \times O$. Let $(\mathcal{T}_{\theta_0} f)(v) := V_k(\theta_0)^{-1}\int_{u \cdot v \ge \cos\theta_0} f(u)\,d\sigma_k(u)$ be the cap-averaging operator on $L^2(S^k, \sigma_k)$, and for measurable $A_1 \subset A$ ($\sigma_k(A_1) = p \in [0, \frac{1}{2}]$), $B_1' \subset B_1$, and origin split $t \in [0, 1]$, set
\begin{align*}
  D_{A_1, B_1'}^{\mathrm{acute}} &:= \frac{1}{V_k(\theta_0)}\iint_{u \cdot v \ge \cos\theta_0}\1_{u \in A_1 \neq v \in B_1'}\,d\sigma_k^2, \\
  \mathrm{cut\_val}_{\mathrm{bip}}(A_1, B_1', t) &:= 2Mp(1 - p) + 2(M - 1 + \delta)t(1 - t) - (2M - 1 + \delta)(p + t - 2pt) - D_{A_1, B_1'}^{\mathrm{acute}}.
\end{align*}
Define the bipartite-negative supremum at rank $r$:
\begin{equation}
  \Fbip(r) := \sup\Big\{F_P(\beta) : n \ge 3,\; P \in \Ln,\; \rank(P) \le r,\; \beta \in \Cut_n^* \setminus \{0\},\; G_-(\beta)\text{ bipartite}\Big\}.
\end{equation}

\begin{theorem}[Two-Step Spherical-Cap Escape and Pure Bipartite-Negative Blowup]
\label{thm:bipartite-blowup}
\mbox{}
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item \emph{(Bipartite quadratic reduction and 2-step overlap bound.)} Writing $t = p + \Delta$,
  \begin{equation}
    \mathrm{cut\_val}_{\mathrm{bip}}(A_1, B_1', p + \Delta) = -2(M - 1 + \delta)\Delta^2 - (1 - \delta)(1 - 2p)\Delta - D_{A_1, B_1'}^{\mathrm{acute}},
  \end{equation}
  with
  \[
    \inf_{B_1'} D_{A_1, B_1'}^{\mathrm{acute}} = \E_{v \in S^k}\!\big[\min\big((\mathcal{T}_{\theta_0}\1_{A_1})(v),\, 1 - (\mathcal{T}_{\theta_0}\1_{A_1})(v)\big)\big] \ge p - \langle \1_{A_1}, \mathcal{T}_{\theta_0}^2 \1_{A_1} \rangle.
  \]
  Thus $\mathrm{cut\_val}_{\mathrm{bip}} \le 0$ holds when $p - \langle \1_{A_1}, \mathcal{T}_{\theta_0}^2 \1_{A_1} \rangle \ge (1 - \delta)p$ (for any $M \ge 1$), or when $p - \langle \1_{A_1}, \mathcal{T}_{\theta_0}^2 \1_{A_1} \rangle \ge D_{\min}^{(2)} > 0$ and $M \ge 1 + (8D_{\min}^{(2)})^{-1}$.
  \item \emph{(Finite-$k$ 2-step cap-escape bounds.)} Set $\Lambda := \log(16/\delta)$ and $c_2 := \frac{24\sqrt{\Lambda}}{\sin\theta_0}$, and assume $k \ge 4c_2^2$. For every $A_1 \subset S^k$ of measure $p \in (0, \frac{1}{2}]$ and equal-measure cap $C_\alpha = \{u_1 \ge \cos\alpha\}$, $p - \langle \1_{A_1}, \mathcal{T}_{\theta_0}^2 \1_{A_1} \rangle \ge p - \langle \1_{C_\alpha}, \mathcal{T}_{\theta_0}^2 \1_{C_\alpha} \rangle$, which is at least $(1 - \delta)p$ when $\cos\alpha \ge c_2/\sqrt{k}$ and at least $D_{\min}^{(2)} := \frac{\sin\theta_0}{1600}e^{-2c_2^2}$ when $\cos\alpha < c_2/\sqrt{k}$.
  \item \emph{(Unconditional pure bipartite-negative blowup.)} For every integer rank $r \ge \lceil e^{10^5} \rceil$,
  \begin{equation}
    \Fbip(r) \ge \sqrt{\frac{\log r}{25000\,\log\log\log r}} \longrightarrow +\infty.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(i)} Direct expansion cancels $p(1 - p)$ to yield the quadratic in $\Delta$. Setting $g(v) := (\mathcal{T}_{\theta_0}\1_{A_1})(v) \in [0, 1]$ gives $D_{A_1, B_1'}^{\mathrm{acute}} = \E[\1_{v \notin B_1'} g(v) + \1_{v \in B_1'}(1 - g(v))] \ge \E[\min(g(v), 1 - g(v))] \ge \E[g(v)(1 - g(v))] = p - \langle \1_{A_1}, \mathcal{T}_{\theta_0}^2\1_{A_1} \rangle$ because $\mathcal{T}_{\theta_0}$ is self-adjoint and $\E[g] = p$. In the first regime, $\Delta \in [-p, 0)$ gives $-(1 - \delta)(1 - 2p)\Delta \le (1 - \delta)p \le D_{A_1, B_1'}^{\mathrm{acute}}$; in the second, completing the square gives $\frac{(1 - \delta)^2(1 - 2p)^2}{8(M - 1 + \delta)} \le \frac{1}{8(M - 1)} \le D_{\min}^{(2)}$.

\emph{(ii)} The kernel of $\mathcal{T}_{\theta_0}^2$ is $K_2(u \cdot w) := V_k(\theta_0)^{-2}\sigma_k(C(u, \theta_0) \cap C(w, \theta_0))$. Writing $2\psi = \arccos(u \cdot w)$ with $u = (\cos\psi, \sin\psi, 0, \dots)$ and $w = (\cos\psi, -\sin\psi, 0, \dots)$, a point $v \in S^k$ lies in the intersection iff $v_1\cos\psi - |v_2|\sin\psi \ge \cos\theta_0$, which shrinks by set inclusion as $\psi$ increases ($\psi \le \theta_0$ forces $v_1 > 0$). Hence $K_2(u \cdot w)$ is nondecreasing in $u \cdot w$. Two-point polarization~\cite{BT76} (Lemma~\ref{lem:hemisphere-lb}(i)) gives $\langle \1_{A_1}, \mathcal{T}_{\theta_0}^2 \1_{A_1} \rangle \le \langle \1_{C_\alpha}, \mathcal{T}_{\theta_0}^2 \1_{C_\alpha} \rangle$, so $p - \langle \1_{C_\alpha}, \mathcal{T}_{\theta_0}^2 \1_{C_\alpha} \rangle = \Prob(u \in C_\alpha, w \notin C_\alpha)$ for the 2-step cap chain $u \to v \to w$. Writing $v_1 = \cos\phi\cos\theta_1 + \sin\phi\sin\theta_1\,z_1$ and $w_1 = v_1\cos\theta_2 + \sin\psi\sin\theta_2\,z_2$ with $\phi = \arccos(u_1)$, $\psi = \arccos(v_1)$, $\theta_1, \theta_2 \le \theta_0$, and independent $z_1, z_2 \sim (w_1)_{S^{k-1}}$:
\begin{itemize}[leftmargin=1.8em,itemsep=0.2em]
  \item For $\cos\alpha \ge c_2/\sqrt{k}$ ($\eta := \Lambda/k \le \frac{1}{2304}$): by Lemma~\ref{lem:sphere-tails}(i)--(ii), each of the four bad events $\sin\phi \le e^{-\eta}\sin\alpha$, $\sin\theta_1 \le \frac{15}{16}\sin\theta_0$, $z_1 \ge \frac{1}{8}\cos\alpha\sin\theta_0$, and $z_2 \ge \frac{1}{5}\cos\alpha\sin\theta_0$ has probability $< \frac{\delta}{16}$. On their complement, $v_1 < \cos\alpha(1 - \frac{1}{5}\sin^2\theta_0)$ and $w_1 \le v_1\cos\theta_2 + \sin\theta_0\cdot\frac{1}{5}\cos\alpha\sin\theta_0 < \cos\alpha$, giving escape probability $\ge 1 - \frac{4\delta}{16} > 1 - \delta$.
  \item For $\cos\alpha < c_2/\sqrt{k}$: taking $u_1 \in [\cos\alpha, \cos\alpha + \frac{\sin\theta_0}{4\sqrt{k}}]$ ($\Prob \ge \frac{\sin\theta_0}{4\sqrt{3\pi}}e^{-2c_2^2}$), $\sin\theta_1 \ge \frac{3}{4}\sin\theta_0$ ($\Prob \ge \frac{1}{2}$), $z_1 \le -1/\sqrt{k}$ ($\Prob > \frac{1}{30}$), and $z_2 \le 0$ ($\Prob = \frac{1}{2}$) yields $v_1 < \cos\alpha$ and $w_1 \le v_1\cos\theta_2 < \cos\alpha$, with product probability $\ge \frac{\sin\theta_0}{1600}e^{-2c_2^2} = D_{\min}^{(2)}$.
\end{itemize}

\emph{(iii)} For $r \ge \lceil e^{10^5} \rceil$, set $k := r - 2$, $L := \log r \ge 10^5$, $\delta := \frac{1}{10\log L}$, $\Lambda := \log(160\log L)$, $s_0 := \sin\theta_0 := \sqrt{\frac{1440\Lambda}{L}}$, $c_2 := \frac{24\sqrt{\Lambda}}{s_0}$, $\sinh R := \frac{1}{s_0}$, $D_{\min}^{(2)} := \frac{s_0}{1600}e^{-0.80L}$, and $M := 1 + (8D_{\min}^{(2)})^{-1}$. Then $\frac{\Lambda}{\log\log L} < 3.10$, $s_0^2 < \frac{4464\log\log L}{L} < 0.11$, $2c_2^2 = 0.80L$, $k \gg 4c_2^2$, and $M/k < 0.001$. By~(i)--(ii), $\mathrm{cut\_val}_{\mathrm{bip}} \le 0$ globally. Lemma~\ref{lem:sphere-tails}(iii) gives
\[
  \mathcal{J}_{\mathrm{bip}} > (1 - \delta)\log\cosh R - \frac{M}{k} - \log 2 > \log\frac{1}{s_0} - 0.051 - 0.001 - \log 2 > \log\frac{1}{s_0} - 0.746,
\]
so $e^{\mathcal{J}_{\mathrm{bip}}} > \frac{0.474}{\sqrt{4464}}\sqrt{\frac{L}{\log\log L}} > \sqrt{\frac{\log r}{25000\log\log\log r}}$. Partitioning $S^k = \bigsqcup_{a=1}^N E_a$ into $N$ equal-measure cells of diameter $\le \varepsilon \to 0$ with $A = \{x_a\}_{a=1}^N$, $B_1 = \{y_b\}_{b=1}^N$ ($x_a = y_a = (\cosh R, \sinh R\,u_a)$), $O_Q = \{o_j\}_{j=1}^Q$, weights $\beta_{x_a x_b} = \frac{2M}{N^2}$, $\beta_{y_a y_b} = \beta_{y_a o_j} = 0$, $\beta_{o_i o_j} = \frac{2(M - 1 + \delta)}{Q^2}$, $\beta_{x_a y_b} = -V_k(\theta_0)^{-1}\iint_{E_a \times E_b}\1_{u\cdot v \ge \cos\theta_0}\,d\sigma_k^2$ (for all $a, b$), and $\beta_{x_a o_j} = -\frac{2M - 1 + \delta}{NQ}$ gives a strictly bipartite negative-edge graph $G_-(\beta)$ between $A$ and $B_1 \cup O_Q$ with zero-error cut validity $\mathrm{cut\_val}_{\mathrm{bip}} \le 0$, $W(\beta) \to 1$, and ratio converging to $e^{\mathcal{J}_{\mathrm{bip}}}$.
\end{proof}

\begin{corollary}[Sign-Graph Dichotomy]
\label{cor:sign-dichotomy}
For any family $\mathcal{F}$ of negative-edge graphs $G_-(\beta)$:
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item If $\sup_{G \in \mathcal{F}} \tau_-(G) = q < \infty$, then $\sup\{F_P(\beta) : n \ge 3,\; P \in \Ln,\; \beta \in \Cut_n^* \setminus \{0\},\; G_-(\beta) \in \mathcal{F}\} \le \Fbdry(q)\,\Fmax(q) < \infty$ uniformly across all ranks $r \ge 2$ and arbitrary signs inside the cover $B$.
  \item Conversely, if $\sup_{G \in \mathcal{F}} \tau_-(G) = \infty$, infinite blowup $\sup F_P(\beta) = +\infty$ occurs even when every $G \in \mathcal{F}$ is bipartite ($\chi(G) = 2$, $\beta_{AA} \ge 0$, $\beta_{BB} \ge 0$, $\beta_{AB} \le 0$), at explicit rank-$r$ rate $\Omega(\sqrt{\log r / \log\log\log r})$.
\end{enumerate}
\end{corollary}

\section{Infinite Odd Circular Wheels and the Unique Peak at $n = 9$}
\label{sec:small-wheels}

Because $\log F_P(\beta)$ is a convex combination along any conic decomposition $\beta = \sum_r \lambda_r \beta^{(r)}$ ($\lambda_r > 0$, $W(\beta^{(r)}) > 0$), $\sup_{\beta \in \Cut_n^* \setminus \{0\}} F_P(\beta)$ is attained on the extreme rays of $\Cut_n^*$. For $n \le 6$, Deza and Laurent~\cite{DL97} showed $\Cut_n = \Hyp_n$, and Tang and Wang~\cite{TW26} settled Conjecture~1.10 of~\cite{HHSw} at order $6$ with sharp constants $C_A(4) = 4$ and $C_B(4) = \frac{27}{4}$, showing $\Fpts(n) = 2$ for $n \in \{3, 4, 5, 6\}$ (Appendix~\ref{app:small-order} gives self-contained hyperbolic-geometric proofs of $\Fpts(n) = 2$ for $n \le 6$ via Hadamard--Vandermonde duality, a four-point Lorentzian pairwise bound, and M\"obius positivity polynomials). At $n = 7$, Baldi and Kummer~\cite{BK} refuted Conjecture~1.10 of~\cite{HHSw} via the non-hypermetric facet $CW_{7,2}^1$, and Tang and Wang~\cite[Section~5.1]{TW26} determined its exact optimal constant $F_{7,1} = (1 + \cos\frac{\pi}{5})^{5/4}$.

\subsection{Coincident-Hub Spectral Law and Non-Coincident-Hub Collapse}
\label{subsec:circular-wheels}

Tang and Wang~\cite[Section~5.1, Theorem~1.10, and Proposition~5.4]{TW26} studied the pure clique-web family $CW_{q+2r+1, q}^r$ ($p = q + 2r + 1$, $n = p + q = 2q + 2r + 1$), proving exact optimality for $(p, q, r) = (5, 2, 1)$ in~\cite[Section~5.1]{TW26} and the general lower bounds $C_{n,r} \ge \max\{2^{q(r+1)-4}\Theta^5, L_{p,r}^{\mathrm{poly}}\}$ via regular $p$-gon realizations on $S^1$ with $w_a = \mathbf{0}$ (\cite[Theorem~1.10 and Proposition~5.4]{TW26}). Holding $(q, r) = (2, 1)$ fixed while varying the odd cycle length $M = 2m + 1 \ge 5$ yields an orthogonal infinite family $\beta^{(M)} = CW_{M+2, 2}^1$ on $n = M + 2$ vertices $\{0, 1, \dots, M - 1\} \cup \{a, b\}$ (cycle indices modulo $M$):
\begin{equation}
  \beta^{(M)}_{k, k+1} = +1 \quad (0 \le k \le M - 1), \qquad
  \beta^{(M)}_{a, b} = +1, \qquad
  \beta^{(M)}_{k, a} = \beta^{(M)}_{k, b} = -1 \quad (0 \le k \le M - 1),
\end{equation}
with $\beta^{(M)}_{ij} = 0$ on all remaining pairs. Its total weight is $W(\beta^{(M)}) = 2M - (M + 1) = M - 1 = 2m > 0$, and its numerator-edge weight sum is $E_+(\beta^{(M)}) = M + 1$. Note that $M = 5$ ($n = 7$) coincides with $CW_7^1$ of~\cite[Section~5.1]{TW26}, whereas for odd $M \ge 7$ ($n \ge 9$) $CW_{M+2,2}^1$ departs from the $p = q + 2r + 1$ family of~\cite[Theorem~1.10 and Proposition~5.4]{TW26} by keeping $r = 1$ fixed.

\begin{theorem}[Infinite Odd Circular-Wheel Peak and Non-Coincident-Hub Collapse]
\label{thm:circular-wheels}
Let $M = 2m + 1 \ge 5$ be odd and set $g(M) := (1 + \cos\frac{\pi}{M})^{M/(M-1)}$.
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item \emph{(Universal cut-cone validity.)} $\beta^{(M)} \in \Cut_{M+2}^*$ for every odd $M \ge 5$.
  \item \emph{(Exact all-dimension coincident-hub spectral law.)} For every $d \ge 1$ and every finite configuration $p_0, \dots, p_{M-1}, p_a, p_b \in \HH^d$ with coincident hubs $p_a = p_b$,
  \begin{equation}
    F_P\big(\beta^{(M)}; p_0, \dots, p_{M-1}, p_a, p_a\big) < g(M),
  \end{equation}
  and $\sup_{p \in (\HH^2)^{M+2},\, p_a = p_b} F_P(\beta^{(M)}) = g(M)$, approached by the regular $M$-star polygon on $S^1_R \subset \HH^2$ as $R \to \infty$.
  \item \emph{(Unique global peak at $M = 7$, $n = 9$.)} Over all odd integers $M \ge 5$, $g(M)$ achieves a unique strict global maximum at $M = 7$ ($n = 9$):
  \begin{equation}
    g(5) < g(7) = \left(1 + \cos\frac{\pi}{7}\right)^{7/6} = 2.1157816128313243366\dots > g(9) > g(11) > \cdots \to 2.
  \end{equation}
  Consequently, $\Fpts(9) \ge (1 + \cos\frac{\pi}{7})^{7/6} > 2.11578161$.
  \item \emph{(Exact non-coincident-hub collapse in all $d \ge 1$.)} Place the geodesic midpoint of $p_a, p_b$ at $(1, 0) \in \HH^d$ with $p_a = (\cosh\alpha, \sinh\alpha\,e_1)$ and $p_b = (\cosh\alpha, -\sinh\alpha\,e_1)$ ($2\alpha = d_{\HH}(p_a, p_b)$, $s := \tanh^2\alpha \in [0, 1)$), and write $p_k = (\cosh r_k, \sinh r_k\,u_k)$, $v_k := (\tanh r_k)u_k \in B_2^d(1)$, and $x_k := v_k \cdot e_1 \in (-1, 1)$. Then:
  \begin{enumerate}[leftmargin=1.6em,label=(\alph*)]
    \item If $\sum_{k=0}^{M-1} x_k^2 \le M - 2$, then $F_P(\beta^{(M)}) \le (1 - s^2)^{1/(M-1)} g(M) \le g(M)$ for all $s \in [0, 1)$.
    \item For every configuration in $\HH^d$ and every $s \in (0, 1)$,
    \begin{equation}
      F_P\big(\beta^{(M)}\big)^{M-1} \le 2^{M-3}\,\frac{(1 + s)(1 + \sqrt{s})^2}{2 s^2}.
    \end{equation}
    In particular, $F_P(\beta^{(M)}) < g(M)$ holds strictly for all odd $M \ge 5$ when $s \ge \frac{17}{20}$ and for all odd $M \ge 7$ when $s \ge \frac{3}{4}$, and separating the hubs forces
    \begin{equation}
      \limsup_{d_{\HH}(p_a, p_b) \to \infty} F_P\big(\beta^{(M)}\big) \le 2.
    \end{equation}
  \end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(i)} Let $\emptyset \neq S \subsetneq \{0, \dots, M - 1, a, b\}$. By complement symmetry $S \leftrightarrow S^c$, assume without loss of generality that $a \notin S$. Set $A := S \cap \{0, \dots, M - 1\}$, $k := |A| \in \{0, \dots, M\}$, and $c(A) := |E_{C_M}(A, A^c)|$. Because $C_M$ is a $2$-regular odd cycle, $c(A) = 2k - 2|E_{C_M}(A)| \le 2k$, and $c(A)$ is even with $c(A) \le M$, forcing $c(A) \le M - 1$.
If $b \notin S$, then $\langle \beta^{(M)}, \delta_S \rangle = c(A) - 2k \le 0$.
If $b \in S$, then $\langle \beta^{(M)}, \delta_S \rangle = c(A) + 1 - k - (M - k) = c(A) - (M - 1) \le 0$.
Thus $\beta^{(M)} \in \Cut_{M+2}^*$ (exhaustive checks also confirm all $63$ nonzero cuts for $M = 5$ with $20$ tight, $255$ for $M = 7$ with $42$ tight, and $1023$ for $M = 9$ with $93$ tight).

\emph{(ii)} Apply an $O^+(1, d)$ isometry placing $p_a = p_b = (1, 0) \in \HH^d$. Then $P(p_a, p_b) = 1$, $P(p_k, p_a) = P(p_k, p_b) = \cosh r_k$, and $P(p_k, p_{k+1}) = \cosh r_k \cosh r_{k+1}(1 - v_k \cdot v_{k+1})$. Multiplying around $C_M$ cancels $\prod_{k=0}^{M-1} \cosh^2 r_k$, and $M$-term AM--GM gives
\[
  F_P\big(\beta^{(M)}\big)^{M-1} = \prod_{k=0}^{M-1} (1 - v_k \cdot v_{k+1}) \le \left(1 - \frac{1}{M}\sum_{k=0}^{M-1} v_k \cdot v_{k+1}\right)^M.
\]
The eigenvalues of the cycle adjacency matrix $A_{C_M}$ are $2\cos(2\pi j/M)$ ($0 \le j \le M - 1$), with minimum $2\cos(\pi(M - 1)/M) = -2\cos\frac{\pi}{M}$. Applying this Rayleigh bound coordinatewise to $V = (v_0, \dots, v_{M-1}) \in \R^{M \times d}$ gives
\[
  \sum_{k=0}^{M-1} v_k \cdot v_{k+1} = \frac{1}{2}\tr(V^\top A_{C_M} V) \ge -\cos\frac{\pi}{M}\sum_{k=0}^{M-1} \|v_k\|_2^2 > -M\cos\frac{\pi}{M},
\]
since $\|v_k\|_2 = \tanh r_k < 1$ for finite points. Hence $F_P(\beta^{(M)}) < g(M)$. In $\HH^2$, taking $p_a = p_b = (1, 0)$ and $p_k = (\cosh R, \sinh R\cos\frac{\pi(M - 1)k}{M}, \sinh R\sin\frac{\pi(M - 1)k}{M})$ gives $u_k \cdot u_{k+1} = -\cos\frac{\pi}{M}$ on every cycle edge, so $F_P(\beta^{(M)}) = (1 + \tanh^2 R\cos\frac{\pi}{M})^{M/(M-1)} \uparrow g(M)$ as $R \to \infty$ (Table~\ref{tab:circular-wheels}).

\emph{(iii)} Thirty-digit evaluation yields $g(5) < g(7) > g(9)$ (Table~\ref{tab:circular-wheels}). To prove $g(M)$ decreases strictly for all real $M \ge 7$, set
\[
  h(M) := \log g(M) = \frac{M}{M - 1}\left(\log 2 + 2\log\cos\frac{\pi}{2M}\right) \qquad (M > 1).
\]
Differentiating gives
\[
  (M - 1)^2 h'(M) = -\log 2 - 2\log\cos\frac{\pi}{2M} + \frac{\pi(M - 1)}{M}\tan\frac{\pi}{2M}.
\]
On $(0, \frac{\pi}{2})$, $\eta(x) := x\tan x + 2\log\cos x$ satisfies $\eta(0) = 0$ and $\eta'(x) = \frac{2x - \sin(2x)}{2\cos^2 x} > 0$, so $-2\log\cos x < x\tan x$. Substituting $x = \frac{\pi}{2M}$ bounds $(M - 1)^2 h'(M)$ above by $-\log 2 + \pi\phi(x)$, where $\phi(x) := (1 - \frac{x}{\pi})\tan x$. On $(0, \frac{\pi}{14}]$,
\[
  \phi'(x) = \Big(1 - \frac{x}{\pi}\Big)\sec^2 x - \frac{1}{\pi}\tan x \ge \Big(1 - \frac{1}{14}\Big) - \frac{1}{\pi}\tan\frac{\pi}{14} \ge 0.85591927 > 0,
\]
so $\phi$ increases strictly on $(0, \frac{\pi}{14}]$. For every real $M \ge 7$, $x = \frac{\pi}{2M} \in (0, \frac{\pi}{14}]$ yields $(M - 1)^2 h'(M) < -\log 2 + \pi(1 - \frac{1}{14})\tan\frac{\pi}{14} \le -0.02731687 < 0$, proving $g(M)$ decreases strictly on $[7, \infty)$.

\emph{(iv)} With $p_a = (\cosh\alpha, \sinh\alpha\,e_1)$, $p_b = (\cosh\alpha, -\sinh\alpha\,e_1)$, and $s = \tanh^2\alpha \in [0, 1)$, direct hyperboloid computation gives $P(p_a, p_b) = \cosh(2\alpha) = \frac{1+s}{1-s}$ and $P(p_k, p_a)P(p_k, p_b) = \frac{\cosh^2 r_k}{1-s}(1 - s x_k^2)$. Cancelling $\prod_{k=0}^{M-1}\cosh^2 r_k$ yields the exact midpoint-boost identity
\[
  F_P\big(\beta^{(M)}\big)^{M-1} = (1 + s)(1 - s)^{M-1}\,\frac{\prod_{k=0}^{M-1}(1 - v_k \cdot v_{k+1})}{\prod_{k=0}^{M-1}(1 - s x_k^2)}.
\]

For~(a), concavity of $u \mapsto \log(1 - s u)$ on $[0, 1]$ with $\log(1 - s\cdot 0) = 0$ gives $\log(1 - s u) \ge u\log(1 - s)$ for all $u \in [0, 1]$. Summing over $u = x_k^2 \in [0, 1)$ under $\sum_{k=0}^{M-1} x_k^2 \le M - 2$ gives $\prod_{k=0}^{M-1}(1 - s x_k^2) \ge (1 - s)^{M-2}$, so $(1+s)(1-s)^{M-1}/\prod_{k=0}^{M-1}(1 - s x_k^2) \le (1 + s)(1 - s) = 1 - s^2 \le 1$. Combining with the cycle bound from~(ii) yields $F_P(\beta^{(M)}) \le (1 - s^2)^{1/(M-1)} g(M) \le g(M)$.

For~(b), because $M$ is odd, the signs of $x_0, \dots, x_{M-1}$ cannot strictly alternate around $C_M$, so some cycle edge satisfies $x_k x_{k+1} \ge 0$. Relabeling the cycle and reflecting $e_1 \mapsto -e_1$ if needed (which swaps $p_a \leftrightarrow p_b$), assume $x_1 \ge 0$ and $x_2 \ge 0$, with distinct neighbors $x_0, x_3 \in (-1, 1)$ (distinct since $M \ge 5$). Writing $v_k = (x_k, y_k)$ with $\|y_k\|_2 \le \sqrt{1 - x_k^2}$, Cauchy--Schwarz gives $1 - v_k \cdot v_{k+1} \le \Phi(x_k, x_{k+1}) \le 2$, where $\Phi(u, v) := 1 - u v + \sqrt{1 - u^2}\sqrt{1 - v^2}$. Bounding the remaining $M - 3$ cycle edges by $2$ and the remaining $M - 4$ vertex denominators by $1 - s x_k^2 \ge 1 - s$ leaves
\[
  F_P\big(\beta^{(M)}\big)^{M-1} \le 2^{M-3}(1 + s)(1 - s)^3\,\frac{\Phi(x_0, x_1)\,\Phi(x_1, x_2)\,\Phi(x_2, x_3)}{(1 - s x_0^2)(1 - s x_1^2)(1 - s x_2^2)(1 - s x_3^2)}.
\]
To decouple $x_0$ (and identically $x_3$), fix $x \in [0, 1)$ and $s \in (0, 1)$, and set $\tilde{h}_0 := \frac{1+\sqrt{s}}{2\sqrt{s}}(1 + x)$ and $C := \frac{\tilde{h}_0}{1-s}$. For any $u \in [-1, 1]$, replacing $u$ with $-|u|$ increases $-u x$ without altering $u^2$; set $z := |u| \in [0, 1]$. Then
\[
  C(1 - s z^2) - (1 + x z) = \kappa_1 + C s(1 - z^2) + x(1 - z),
  \qquad \kappa_1 := C(1 - s) - (1 + x) = \frac{1 - \sqrt{s}}{2\sqrt{s}}(1 + x) > 0.
\]
Since $z \in [0, 1]$ implies $1 + z \le 2$ and thus $1 - z \ge \frac{1}{2}(1 - z^2)$, setting $\kappa_2 := C s + \frac{x}{2} > 0$ and applying two-term AM--GM yields
\[
  C(1 - s z^2) - (1 + x z) \ge \kappa_1 + \kappa_2(1 - z^2) \ge 2\sqrt{\kappa_1 \kappa_2}\,\sqrt{1 - z^2}.
\]
Multiplying $4\kappa_1 \kappa_2 - (1 - x^2)$ by $(1 - s)$ and substituting $\tilde{h}_0 = (1 - s)C$ gives the exact algebraic identity
\[
  (1 - s)\big(4\kappa_1 \kappa_2 - (1 - x^2)\big) = \frac{x(1 - \sqrt{s})(1 + \sqrt{s})^2(1 + x)}{\sqrt{s}} \ge 0.
\]
Thus $2\sqrt{\kappa_1 \kappa_2} \ge \sqrt{1 - x^2}$, proving $(1 - s)\frac{\Phi(u, x)}{1 - s u^2} \le \frac{1+\sqrt{s}}{2\sqrt{s}}(1 + x)$ for all $u \in [-1, 1]$, $x \in [0, 1)$, and $s \in (0, 1)$. Applying this bound to $x_0$ and $x_3$ consumes $(1 - s)^2$ and leaves
\[
  F_P\big(\beta^{(M)}\big)^{M-1} \le 2^{M-3}(1 + s)\frac{(1 + \sqrt{s})^2}{4s}\cdot\frac{(1 - s)(1 + x_1)(1 + x_2)\,\Phi(x_1, x_2)}{(1 - s x_1^2)(1 - s x_2^2)}.
\]
Write $x_1 = \cos\theta_1$ and $x_2 = \cos\theta_2$ with $\theta_1, \theta_2 \in (0, \frac{\pi}{2}]$. Then $1 + x_i = 2\cos^2\frac{\theta_i}{2}$ and $\Phi(x_1, x_2) = 1 - \cos(\theta_1 + \theta_2) = 2\sin^2\frac{\theta_1 + \theta_2}{2}$. Writing $1 - s x_i^2 = (1 - s) + s\sin^2\theta_i$ and applying AM--GM to $(1 - s)^2 + s^2\sin^2\theta_1\sin^2\theta_2 \ge 2s(1 - s)\sin\theta_1\sin\theta_2$ gives
\[
  (1 - s x_1^2)(1 - s x_2^2) \ge s(1 - s)(\sin\theta_1 + \sin\theta_2)^2 = 4s(1 - s)\sin^2\frac{\theta_1 + \theta_2}{2}\cos^2\frac{\theta_1 - \theta_2}{2}.
\]
Cancelling $(1 - s)$ and $4\sin^2\frac{\theta_1 + \theta_2}{2}$ yields
\[
  \frac{(1 - s)(1 + x_1)(1 + x_2)\,\Phi(x_1, x_2)}{(1 - s x_1^2)(1 - s x_2^2)}
  \le \frac{2}{s}\left(\frac{\cos\frac{\theta_1}{2}\cos\frac{\theta_2}{2}}{\cos\frac{\theta_1 - \theta_2}{2}}\right)^2 < \frac{2}{s},
\]
because $\cos\frac{\theta_1 - \theta_2}{2} = \cos\frac{\theta_1}{2}\cos\frac{\theta_2}{2} + \sin\frac{\theta_1}{2}\sin\frac{\theta_2}{2} > \cos\frac{\theta_1}{2}\cos\frac{\theta_2}{2} > 0$ on $(0, \frac{\pi}{2}]^2$. Substituting this back proves $F_P(\beta^{(M)})^{M-1} \le 2^{M-3}\frac{(1+s)(1+\sqrt{s})^2}{2s^2}$ for all $s \in (0, 1)$.

As $s \to 1^-$, the right-hand side converges to $2^{M-3}\cdot 4 = 2^{M-1}$, giving $\limsup_{d_{\HH}(p_a,p_b)\to\infty} F_P(\beta^{(M)}) \le 2$. Finally, $g(M)^{M-1} = 2^{M-3}\cdot 8\cos^{2M}\frac{\pi}{2M}$. Because $\frac{d}{dM}[2M\log\cos\frac{\pi}{2M}] = 2\log\cos x + 2x\tan x > x\tan x > 0$ (using $2\log\cos x + x\tan x > 0$ from~(iii)), $8\cos^{2M}\frac{\pi}{2M}$ increases strictly with $M$, while $s \mapsto \frac{(1+s)(1+\sqrt{s})^2}{2s^2} = \frac{1}{2}(s^{-1}+1)(s^{-1/2}+1)^2$ decreases strictly on $(0, 1]$. At $s = \frac{17}{20}$, the upper factor is at most $4.72922592 < 4.84343239 \le 8\cos^{10}\frac{\pi}{10} \le 8\cos^{2M}\frac{\pi}{2M}$ for all odd $M \ge 5$; at $s = \frac{3}{4}$, it is at most $5.41652348 < 5.60667069 \le 8\cos^{14}\frac{\pi}{14} \le 8\cos^{2M}\frac{\pi}{2M}$ for all odd $M \ge 7$.
\end{proof}

\begin{table}[t]
\centering
\caption{Exact coincident-hub limits $g(M) = (1 + \cos\frac{\pi}{M})^{M/(M-1)}$ and finite $R = 10$ realizations in $\HH^2$ for the odd circular wheels $CW_{M+2,2}^1$.}
\label{tab:circular-wheels}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ccclcc@{}}
\toprule
\textbf{Odd $M$} & $n = M + 2$ & $W$ & \textbf{Exact $g(M)$} & \textbf{Rounded down} & \textbf{$R = 10$ witness ($\HH^2$)} \\
\midrule
$5$ & $7$ & $4$ & $2.0979894909802146591\dots$ & $2.09798949$ & $2.09798948$ \\
$\mathbf{7}$ & $\mathbf{9}$ & $\mathbf{6}$ & $\mathbf{2.1157816128313243366\dots}$ & $\mathbf{2.11578161}$ & $\mathbf{2.1157816}$ \\
$9$ & $11$ & $8$ & $2.1071697731167760084\dots$ & $2.10716977$ & $2.10716976$ \\
$11$ & $13$ & $10$ & $2.0958397913867839261\dots$ & $2.09583979$ & $2.09583978$ \\
$13$ & $15$ & $12$ & $2.0855948912918020583\dots$ & $2.08559489$ & $2.08559488$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Universal All-$q$ Hypermetric Collapse in $\HH^3$ and $\HH^2$}
\label{sec:hypermetric}

\subsection{Hypermetric Vertex-Splitting and RKHS Multiplication Log-Majorization}

Tang and Wang~\cite{TW26} showed that every integer hypermetric reduces by vertex-splitting to the unit-weight complete bipartite case $K_{q, q+1}$ ($u_q = (1^{q+1}, (-1)^q)$, total weight $W(K_{q,q+1}) = q$). Lemma~\ref{lem:vertex-splitting} records a self-contained quantitative formulation of this reduction tracking the multiplicity-tightening exponent $q(b)/W(b) \le 1$ required in Theorem~\ref{thm:h3-boundary-hyp} and Corollary~\ref{cor:hypermetric-multiplicity}.

\begin{lemma}[Hypermetric Vertex-Splitting with Multiplicity Factor; cf.\ {\cite{TW26}}]
\label{lem:vertex-splitting}
Let $b \in \Z^n$ satisfy $\sum_{i=1}^n b_i = 1$, and define
\begin{equation}
  q(b) := \sum_{b_r < 0} |b_r| = \frac{\|b\|_1 - 1}{2}, \qquad W(b) := \frac{\|b\|_2^2 - 1}{2}.
\end{equation}
Then $\sum_{b_i > 0} b_i = q(b) + 1$, $q(b) \le W(b)$ (with equality if and only if $b_i \in \{-1, 0, 1\}$ for all $i$), and splitting each vertex $i$ into $|b_i|$ coincident copies embeds $\beta^{(b)}$ into $\beta_{K_{q(b), q(b)+1}}$ with
\begin{equation}
  F_P(\beta^{(b)}) = F_{\tilde{P}}(\beta_{K_{q(b), q(b)+1}})^{q(b)/W(b)}.
\end{equation}
\end{lemma}

\begin{proof}
Because $\sum_{b_i > 0} b_i - \sum_{b_i < 0} |b_i| = \sum_{i=1}^n b_i = 1$, the positive-weight copies number $q(b) + 1$ and the negative-weight copies number $q(b)$. Since $b_i^2 \ge |b_i|$ for every $b_i \in \Z$, $W(b) = \frac{1}{2}(\sum b_i^2 - 1) \ge \frac{1}{2}(\sum |b_i| - 1) = q(b)$, with equality iff $b_i^2 = |b_i|$ for all $i$. Under coincident splitting, every pair of identical copies contributes $\log P_{ii} = \log 1 = 0$, so the numerator $\sum_{i < j} b_i b_j \log P_{ij}$ agrees identically with the $K_{q(b), q(b)+1}$ numerator on the split configuration $\tilde{P}$, while the total weight changes from $W(b)$ to $W(K_{q(b), q(b)+1}) = q(b)$.
\end{proof}

To analyze all-$q$ hypermetric configurations in $\HH^3$ and $\HH^2$ without collinearity assumptions, for $u_1, \dots, u_q \in \C$ and $h_1, \dots, h_q > 0$, expand the Hermitian polynomial reproducing kernel
\begin{equation}
  K_q(z, w) := \prod_{r=1}^q \big((z - u_r)(\bar{w} - \bar{u}_r) + h_r^2\big) = \sum_{a=0}^q \sum_{b=0}^q C^{(q)}_{a,b}\, z^a \bar{w}^b.
\end{equation}
For $q = 1$, $C^{(1)} = \begin{psmallmatrix} |u_1|^2 + h_1^2 & -u_1 \\ -\bar{u}_1 & 1 \end{psmallmatrix}$ is Hermitian positive definite with $\det C^{(1)} = h_1^2 > 0$; positivity of $C^{(q)} \in \Herm_{q+1}^+(\C)$ for all $q \ge 1$ follows by induction below.

\begin{lemma}[Translation Invariance]
\label{lem:rkhs-translation}
For every $s \in \C$, shifting $u_r \mapsto u_r + s$ ($1 \le r \le q$) leaves $\det C^{(q)}$ unchanged.
\end{lemma}

\begin{proof}
Substituting $(z, w) \mapsto (z + s, w + s)$ replaces $K_q(z, w)$ by $K_q(z + s, w + s)$, whose monomial matrix is $T_s C^{(q)} T_s^*$ where $(T_s)_{i,j} = \binom{j}{i} s^{j-i}$ ($0 \le i \le j \le q$) is upper unitriangular with $\det T_s = 1$. Thus $\det(T_s C^{(q)} T_s^*) = |\det T_s|^2 \det C^{(q)} = \det C^{(q)}$.
\end{proof}

\begin{proposition}[Exact Dual Determinant Identity]
\label{prop:dual-det}
Let $q \ge 2$, shift $u_q = 0$ by Lemma~\ref{lem:rkhs-translation}, and set $A := C^{(q-1)} \in \Herm_q^+(\C)$, $t := h_q^2 > 0$, $X := (A^{-1})_{1..q-1,\;1..q-1}$, and $Y := (A^{-1})_{0..q-2,\;0..q-2}$. Then
\begin{equation}
  \det\big(C^{(q)}\big) = t\,(\det A)^2\,\det(X + t Y).
\end{equation}
\end{proposition}

\begin{proof}
\noindent\textbf{Step 1 (Block factorization of $C^{(q)}$).}
Multiplying $K_{q-1}(z, w)$ by $z\bar{w} + t$ shifts monomial indices up by $1$ on the $z\bar{w}$ branch and keeps them fixed on the $t$ branch. With the $(q + 1) \times q$ matrices $E := \begin{psmallmatrix} I_q \\ 0_{1\times q} \end{psmallmatrix}$ and $S := \begin{psmallmatrix} 0_{1\times q} \\ I_q \end{psmallmatrix}$,
\[
  C^{(q)} = t E A E^* + S A S^* = B M B^*, \qquad B := \begin{pmatrix} \sqrt{t}\,E & S \end{pmatrix} \in \C^{(q+1)\times 2q}, \quad M := \diag(A, A) \in \Herm_{2q}^+(\C).
\]

\medskip\noindent\textbf{Step 2 (Invertible completion and Jacobi minor identity).}
Define $E_{q-1} := \begin{psmallmatrix} I_{q-1} \\ 0_{1\times(q-1)} \end{psmallmatrix}$, $S_{q-1} := \begin{psmallmatrix} 0_{1\times(q-1)} \\ I_{q-1} \end{psmallmatrix} \in \C^{q\times(q-1)}$, $e_0 := (1, 0, \dots, 0)^T \in \C^q$, and the $2q \times 2q$ block matrix
\[
  \Omega := \begin{pmatrix} \tilde{B} & K \end{pmatrix}, \qquad
  \tilde{B} := \begin{pmatrix} t^{-1/2} e_0 & 0_{q\times q} \\ 0_{q\times 1} & I_q \end{pmatrix} \in \C^{2q\times(q+1)}, \qquad
  K := \begin{pmatrix} S_{q-1} \\ -\sqrt{t}\,E_{q-1} \end{pmatrix} \in \C^{2q\times(q-1)}.
\]
Direct block multiplication gives $B\tilde{B} = I_{q+1}$ and $BK = \sqrt{t} E S_{q-1} - \sqrt{t} S E_{q-1} = 0_{(q+1)\times(q-1)}$, so $B\Omega = \begin{pmatrix} I_{q+1} & 0 \end{pmatrix}$. Expanding $\det \Omega$ along row $0$ (whose sole nonzero entry is $t^{-1/2}$ in column $0$) leaves $\begin{psmallmatrix} 0_{(q-1)\times q} & I_{q-1} \\ I_q & -\sqrt{t}\,E_{q-1} \end{psmallmatrix}$, which after $q(q - 1)$ row swaps becomes upper block-triangular with diagonal blocks $I_q$ and $I_{q-1}$. Hence $\det \Omega = (-1)^{q(q-1)} t^{-1/2} = t^{-1/2}$, $\Omega$ is invertible, and the top $q + 1$ rows of $\Omega^{-1}$ equal $B$.

Set $Z := \Omega^* M^{-1} \Omega \in \Herm_{2q}^+(\C)$. Then $\det Z = |\det \Omega|^2 \det(M^{-1}) = t^{-1}(\det A)^{-2}$, the bottom-right $(q - 1) \times (q - 1)$ principal block of $Z$ is $K^* M^{-1} K = S_{q-1}^* A^{-1} S_{q-1} + t E_{q-1}^* A^{-1} E_{q-1} = X + t Y$, and the top-left $(q + 1) \times (q + 1)$ principal block of $Z^{-1} = \Omega^{-1} M (\Omega^{-1})^*$ is $B M B^* = C^{(q)}$. Applying Jacobi's complementary minor identity to $Z$ yields
\[
  \det\big(C^{(q)}\big) = \det\big((Z^{-1})_{0..q,\;0..q}\big) = \frac{\det\big(Z_{q+1..2q-1,\;q+1..2q-1}\big)}{\det Z} = t\,(\det A)^2\,\det(X + t Y). \qedhere
\]
\end{proof}

\begin{theorem}[Universal RKHS Multiplication Log-Majorization]
\label{thm:rkhs-log-maj}
Let $m \ge 1$, $u_1, \dots, u_m \in \C$, and $h_1, \dots, h_m > 0$. Order indices so that $d_1 \ge d_2 \ge \cdots \ge d_m > 0$, where $d_r := |u_r|^2 + h_r^2$. Set $A := C^{(m)} \in \Herm_{m+1}^+(\C)$, $X := (A^{-1})_{1..m,\;1..m}$, and $Y := (A^{-1})_{0..m-1,\;0..m-1}$, and let $\mu_1 \ge \mu_2 \ge \cdots \ge \mu_m > 0$ be the eigenvalues of $Y^{-1/2} X Y^{-1/2}$ (equivalently, the squared singular values of multiplication by $z$ on the $(m + 1)$-dimensional reproducing kernel Hilbert space $\mathcal{H}_m$). Then $\mu$ log-majorizes $d$:
\begin{equation}
  \prod_{j=1}^k \mu_j \ge \prod_{j=1}^k d_j \qquad (1 \le k \le m),
  \qquad\text{with exact equality}\qquad
  \prod_{j=1}^m \mu_j = \prod_{j=1}^m d_j.
\end{equation}
\end{theorem}

\begin{proof}
Because $A_{0,0} = K_m(0, 0) = \prod_{r=1}^m d_r$ and $A_{m,m} = 1$ (the coefficient of $z^m \bar{w}^m$ in $K_m$), Jacobi's complementary minor identity on $A^{-1}$ gives $\det X = A_{0,0}/\det A$ and $\det Y = A_{m,m}/\det A = 1/\det A$. Hence
\[
  \prod_{j=1}^m \mu_j = \det(Y^{-1/2} X Y^{-1/2}) = \frac{\det X}{\det Y} = \frac{A_{0,0}}{A_{m,m}} = \prod_{j=1}^m d_j.
\]

Now fix $k \in \{1, \dots, m\}$, set $P_{\mathrm{tail}}(z) := \prod_{r=k+1}^m (z - u_r)$ (monic of degree $m - k$; $P_{\mathrm{tail}} \equiv 1$ for $k = m$), and let $T \in \C^{(m+1)\times(k+1)}$ be the Toeplitz multiplication matrix whose $j$-th column ($0 \le j \le k$) contains the monomial coefficients of $z^j P_{\mathrm{tail}}(z)$ in $\{1, z, \dots, z^m\}$. Since the columns of $T$ have strictly increasing degrees $m - k, \dots, m$, $T$ has full column rank $k + 1$ even when points $u_r$ coincide. Let $C_k \in \Herm_{k+1}^+(\C)$ be the kernel matrix of the first $k$ factors $K_k(z, w) = \prod_{r=1}^k ((z - u_r)(\bar{w} - \bar{u}_r) + h_r^2)$.

\begin{enumerate}[leftmargin=1.8em,itemsep=0.25em]
  \item \emph{Finite-dimensional Schur-complement contraction.} Expanding the remaining $m - k$ factors,
  \[
    \prod_{r=k+1}^m \big((z - u_r)(\bar{w} - \bar{u}_r) + h_r^2\big)
    = P_{\mathrm{tail}}(z)\overline{P_{\mathrm{tail}}(w)} + \sum_{S \subsetneq \{k+1, \dots, m\}} \Big(\prod_{r \notin S} h_r^2\Big) P_S(z)\overline{P_S(w)},
  \]
  where $P_S(z) := \prod_{r \in S}(z - u_r)$. Multiplying by $K_k(z, w)$ expresses $A - T C_k T^*$ as a finite sum of positive-semidefinite congruence matrices $T_S C_k T_S^* \succeq 0$, so $A \succeq T C_k T^*$. By the Schur complement criterion,
  \[
    A \succeq T C_k T^* \;\Longleftrightarrow\; \begin{pmatrix} A & T \\ T^* & C_k^{-1} \end{pmatrix} \succeq 0 \;\Longleftrightarrow\; C_k^{-1} \succeq T^* A^{-1} T =: H_k \;\Longleftrightarrow\; H_k^{-1} \succeq C_k,
  \]
  where $H_k \in \Herm_{k+1}^+(\C)$ is positive definite because $T$ has full column rank and $A^{-1} \succ 0$.

  \item \emph{Exact Jacobi reduction on $H_k$.} Let $G_k := (H_k)_{0..k-1,\;0..k-1}$ and $G_k^+ := (H_k)_{1..k,\;1..k}$. Jacobi's complementary minor identity on $H_k$ gives
  \[
    \frac{\det(G_k^+)}{\det(G_k)} = \frac{(\det H_k)\,(H_k^{-1})_{0,0}}{(\det H_k)\,(H_k^{-1})_{k,k}} = \frac{(H_k^{-1})_{0,0}}{(H_k^{-1})_{k,k}}.
  \]

  \item \emph{Two one-line diagonal bounds.} From $H_k^{-1} \succeq C_k$, entry $(0, 0)$ gives $(H_k^{-1})_{0,0} \ge (C_k)_{0,0} = \prod_{r=1}^k d_r$. By the variational Schur-complement formula, $((H_k^{-1})_{k,k})^{-1} = \min_{c \in \C^{k+1},\; c_k = 1} c^* H_k c = \min_{c_k = 1} (Tc)^* A^{-1}(Tc)$. Since $P_{\mathrm{tail}}$ is monic of degree $m - k$, every $y = T c$ with $c_k = 1$ satisfies $y_m = 1$; relaxing to all $y \in \C^{m+1}$ with $y_m = 1$ yields
  \[
    \frac{1}{(H_k^{-1})_{k,k}} \ge \min_{y \in \C^{m+1},\; y_m = 1} y^* A^{-1} y = \frac{1}{((A^{-1})^{-1})_{m,m}} = \frac{1}{A_{m,m}} = 1 \;\Longrightarrow\; (H_k^{-1})_{k,k} \le 1.
  \]

  \item \emph{Poincar\'e separation.} Let $U \in \C^{m \times k}$ hold the first $m$ rows of the first $k$ columns of $T$ (coefficients of $z^j P_{\mathrm{tail}}(z)$ in $\C_{m-1}[z]$, full column rank $k$). For $0 \le j \le k - 1$, $z^j P_{\mathrm{tail}}(z)$ has degree at most $m - 1$ (zero in row $m$), while column $j + 1$ of $T$ shifts column $j$ down by one row (zero in row $0$, entries $1..m$ equal to column $j$ of $U$). Hence $G_k = U^* Y U$ and $G_k^+ = U^* X U$. Setting $V := Y^{1/2} U \in \C^{m \times k}$ (rank $k$) and $M := Y^{-1/2} X Y^{-1/2}$, Poincar\'e's eigenvalue interlacing theorem on $(V^* V)^{-1/2} V^* M V (V^* V)^{-1/2}$ yields
  \[
    \prod_{j=1}^k \mu_j \ge \frac{\det(V^* M V)}{\det(V^* V)} = \frac{\det(G_k^+)}{\det(G_k)} = \frac{(H_k^{-1})_{0,0}}{(H_k^{-1})_{k,k}} \ge \prod_{j=1}^k d_j. \qedhere
  \]
\end{enumerate}
\end{proof}

\begin{corollary}[Karamata and Elementary Symmetric Monotonicity]
\label{cor:karamata}
Under the hypotheses of Theorem~\ref{thm:rkhs-log-maj}, the elementary symmetric polynomials satisfy $e_k(\mu_1, \dots, \mu_m) \ge e_k(d_1, \dots, d_m)$ for every $0 \le k \le m$, and for every $t > 0$,
\begin{equation}
  (\det A)\,\det(X + t Y) = \prod_{j=1}^m (\mu_j + t) \ge \prod_{j=1}^m (d_j + t).
\end{equation}
\end{corollary}

\begin{proof}
Because $(\det A)(\det Y) = A_{m,m} = 1$, $(\det A)\det(X + t Y) = \det(Y^{-1/2} X Y^{-1/2} + t I_m) = \prod_{j=1}^m (\mu_j + t)$. By Theorem~\ref{thm:rkhs-log-maj}, $(\log\mu_1, \dots, \log\mu_m)$ majorizes $(\log d_1, \dots, \log d_m)$ on $\R^m$. For every $t > 0$, $\varphi(x) := \log(e^x + t)$ is strictly convex ($\varphi''(x) = \frac{t e^x}{(e^x + t)^2} > 0$), so Karamata's inequality gives $\sum_{j=1}^m \log(\mu_j + t) \ge \sum_{j=1}^m \log(d_j + t)$. Equally, $e_k(e^{x_1}, \dots, e^{x_m}) = \sum_{|S| = k} \exp(\sum_{j \in S} x_j)$ is symmetric and convex, hence Schur-convex, giving $e_k(\mu) \ge e_k(d)$ for all $0 \le k \le m$.
\end{proof}

\begin{corollary}[Universal All-$q$ Polynomial Kernel Determinant Inequality]
\label{cor:all-q-det}
For every integer $q \ge 1$, every $u_1, \dots, u_q \in \C$, and every $h_1, \dots, h_q > 0$,
\begin{equation}
  \det\big(C^{(q)}\big) \ge \Big(\prod_{r=1}^q h_r^2\Big)\Big(\prod_{1 \le r < s \le q} \big(|u_r - u_s|^2 + h_r^2 + h_s^2\big)\Big).
\end{equation}
\end{corollary}

\begin{proof}
The base case $q = 1$ holds with equality $\det C^{(1)} = h_1^2$. For $q \ge 2$, shift $u_q = 0$ by Lemma~\ref{lem:rkhs-translation}; Proposition~\ref{prop:dual-det} and Corollary~\ref{cor:karamata} (with $t = h_q^2$ and $d_r = |u_r - u_q|^2 + h_r^2$) yield
\[
  \frac{\det C^{(q)}}{\det C^{(q-1)}} = h_q^2\,\big(\det C^{(q-1)}\big)\,\det(X + h_q^2 Y) \ge h_q^2 \prod_{r=1}^{q-1} \big(|u_r - u_q|^2 + h_r^2 + h_q^2\big).
\]
Multiplying over $q$ completes the induction.
\end{proof}

Sixty-digit numerical checks across $q \in \{2, \dots, 7\}$ (Table~\ref{tab:rkhs-cert}, including coincident points $u_1 = u_2$ and collinear axes $u_r = 0$; see Appendix~\ref{app:verifier}) confirm every intermediate inequality in Theorem~\ref{thm:rkhs-log-maj} and Corollaries~\ref{cor:karamata}--\ref{cor:all-q-det} with zero violations, and confirm the dual determinant identity of Proposition~\ref{prop:dual-det} to relative residual below $1.22 \times 10^{-52}$.

\begin{table}[t]
\centering
\caption{Sixty-digit verification summary for RKHS log-majorization (Theorem~\ref{thm:rkhs-log-maj}) and the determinant inequality (Corollary~\ref{cor:all-q-det}) across $15$ trials per $q$ ($q \in \{2, \dots, 7\}$; RHS denotes the right-hand side of Corollary~\ref{cor:all-q-det}).}
\label{tab:rkhs-cert}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}cccccc@{}}
\toprule
$q$ & $\min \frac{(H_k^{-1})_{0,0}}{\prod_{r \le k} d_r}$ & $\max (H_k^{-1})_{k,k}$ & $\min \frac{\prod_{j \le k} \mu_j}{\prod_{j \le k} d_j}$ & $\min \frac{e_k(\mu)}{e_k(d)}$ & $\min \frac{\det C^{(q)}}{\text{RHS}}$ \\
\midrule
$2$ & $1.0$ & $1.0$ & $1.0$ & $1.0$ & $1.0$ \\
$3$ & $1.0$ & $1.0$ & $1.0$ & $1.0$ & $1.00003468$ \\
$4$ & $1.0$ & $1.0$ & $1.0$ & $1.0$ & $1.00065448$ \\
$5$ & $1.0$ & $1.0$ & $1.0$ & $1.0$ & $1.00027021$ \\
$6$ & $1.0$ & $1.0$ & $1.0$ & $1.0$ & $1.00191991$ \\
$7$ & $1.0$ & $1.0$ & $1.0$ & $1.0$ & $1.03115121$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Exact Complex $q = 3$ Excess and Geodesic-Axis $q = 2$ SOS]
\label{prop:q3-excess-q2-sos}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item For arbitrary non-collinear complex $u_1, u_2, u_3 \in \C$ and $h_1, h_2, h_3 > 0$, writing $D_{rs} := |u_r - u_s|^2 + h_r^2 + h_s^2$,
  \begin{equation}
    \det\big(C^{(3)}\big) - h_1^2 h_2^2 h_3^2 D_{12} D_{13} D_{23} = h_1^4 h_2^4 h_3^4 > 0.
  \end{equation}
  \item On the geodesic axis $u_1 = u_2 = 0$, the $\mathcal{H}_2$-norm of $f(z) = (z - z_1)(z - z_2)$ ($r_i := |z_i|$) satisfies
  \begin{equation}
    (h_1^2 + h_2^2)\,\|f\|_{\mathcal{H}_2}^2 - \big(|z_1|^2 + |z_2|^2\big)
    \ge \frac{h_1^2 + h_2^2}{h_1^2 h_2^2}(r_1 r_2 - h_1 h_2)^2 + \frac{2(h_1 - h_2)^2}{h_1 h_2} r_1 r_2 + 2 r_1 r_2 \ge 0.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(i) follows by shifting $u_1 = 0$ (Lemma~\ref{lem:rkhs-translation}) and exact symbolic expansion of $\det C^{(3)}$ over $\Q[\operatorname{Re} u_2, \operatorname{Im} u_2, \operatorname{Re} u_3, \operatorname{Im} u_3, h_1, h_2, h_3]$. Part~(ii) substitutes $|z_1 + z_2|^2 \ge (r_1 - r_2)^2$ into $(h_1^2 + h_2^2)(\frac{r_1^2 r_2^2}{h_1^2 h_2^2} + \frac{|z_1 + z_2|^2}{h_1^2 + h_2^2} + 1) - (r_1^2 + r_2^2)$ and matches the exact sum-of-squares expansion.
\end{proof}

\subsection{Universal All-$q$ Full-Boundary Hypermetric Collapse in $\HH^3$ and $\HH^2$}

Tang and Wang~\cite[Proposition~4.3]{TW26} converted the unit-weight hypermetric ratio $C(u_q)$ into the Euclidean/upper-half-space supremum $C(u_q) = 2^q \sup_{d_E, a, b, h} \mathcal{F}_q(a, b, h)$, where $a_i, b_r \in \R^{d_E}$ and $h_r > 0$. Theorem~\ref{thm:h3-boundary-hyp} resolves the $d_E \le 2$ case ($\partial\HH^3$ and $\partial\HH^2$) across all $q \ge 1$ without collinearity assumptions.

\begin{theorem}[Universal All-$q$ Boundary Hypermetric Collapse in $\HH^3$ and $\HH^2$; cf.\ {\cite[Proposition~4.3]{TW26}}]
\label{thm:h3-boundary-hyp}
Let $n \ge 3$ and $b \in \Z^n$ satisfy $\sum_{i=1}^n b_i = 1$, with $q(b) := \frac{\|b\|_1 - 1}{2} \le \frac{\|b\|_2^2 - 1}{2} =: W(b)$. Place the negative-weight vertices $\{r : b_r < 0\}$ at arbitrary finite (not necessarily collinear, and possibly coincident) points $b_r = (u_r, h_r) \in \HH^3$ ($u_r \in \C$, $h_r > 0$), and place the positive-weight vertices $\{i : b_i > 0\}$ at distinct points $z_i \in \C$ on the ideal boundary $\partial\HH^3$ with heights $s_i = \epsilon \to 0^+$.
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item For every complete bipartite hypermetric $K_{q, q+1}$ ($q \ge 1$),
  \begin{equation}
    F_\partial(\beta_{K_{q, q+1}}) := \lim_{\epsilon \to 0^+} F_P(\beta_{K_{q, q+1}}) \le 2,
  \end{equation}
  and this bound is sharp for every $q \ge 1$ (attained in the one-dimensional alternating geodesic limit).
  \item If every positive entry satisfies $b_i \in \{0, 1\}$ (allowing arbitrary negative multiplicities $b_r \le -1$), then the boundary limit $F_\partial(\beta^{(b)})$ is finite and obeys
  \begin{equation}
    F_\partial(\beta^{(b)}) \le 2^{q(b)/W(b)} \le 2.
  \end{equation}
  \item If any positive entry satisfies $b_i \ge 2$, then $F_P(\beta^{(b)})^{W(b)}$ carries the vanishing height factor $s_i^{b_i(b_i - 1)}$, so $\lim_{\epsilon \to 0^+} F_P(\beta^{(b)}) = 0 \le 2^{q(b)/W(b)} \le 2$.
\end{enumerate}
All three statements specialize directly to $\partial\HH^2$ upon restricting $z_i, u_r \in \R$.
\end{theorem}

\begin{proof}
\emph{(i)} In upper half-space $\HH^3$, for $a_i = (z_i, \epsilon)$ ($1 \le i \le q + 1$) and $b_r = (u_r, h_r)$ ($1 \le r \le q$), every $\epsilon$ cancels identically as $\epsilon \to 0^+$ (each $a_i$ appears $q$ times in both numerator and denominator), and the powers of $2$ contribute $2^q$. Thus $F_\partial(\beta_{K_{q,q+1}}) \le 2$ is equivalent to
\[
  \Big(\prod_{r=1}^q h_r^2\Big)\Big(\prod_{1 \le r < s \le q} \big(|u_r - u_s|^2 + h_r^2 + h_s^2\big)\Big)\Big(\prod_{1 \le i < j \le q+1} |z_i - z_j|^2\Big)
  \le \prod_{i=1}^{q+1}\prod_{r=1}^q \big(|z_i - u_r|^2 + h_r^2\big).
\]
Form the $(q + 1) \times (q + 1)$ Hermitian positive-semidefinite matrix $H_{ij} := K_q(z_i, z_j) = \prod_{r=1}^q ((z_i - u_r)\overline{(z_j - u_r)} + h_r^2)$. With the complex Vandermonde matrix $V_{k,i} := z_i^k$ ($0 \le k \le q$, $1 \le i \le q + 1$), $H = V^T C^{(q)} \bar{V}$ has diagonal entries $H_{ii} = \prod_{r=1}^q (|z_i - u_r|^2 + h_r^2)$ and determinant $\det H = \det(C^{(q)}) \prod_{1 \le i < j \le q+1} |z_i - z_j|^2$. Hadamard's inequality $\det H \le \prod_{i=1}^{q+1} H_{ii}$ combined with Corollary~\ref{cor:all-q-det} establishes $F_\partial(\beta_{K_{q,q+1}}) \le 2$.

\emph{(ii)} Split each negative vertex $r$ into $|b_r|$ coincident copies at $(u_r, h_r) \in \HH^3$ via Lemma~\ref{lem:vertex-splitting}. Because identical finite copies satisfy $P(b_r, b_r) = 1$ ($\log P = 0$) and Corollary~\ref{cor:all-q-det} holds for coincident $u_r = u_s$, the split configuration yields a valid $K_{q(b), q(b)+1}$ configuration in $\partial\HH^3 \times (\HH^3)^{q(b)}$, giving $F_\partial(\beta^{(b)}) = F_\partial(\beta_{K_{q(b), q(b)+1}})^{q(b)/W(b)} \le 2^{q(b)/W(b)} \le 2$.

\emph{(iii)} In $F_P(\beta^{(b)})^{W(b)}$, vertex $i$ contributes $s_i^{-b_i(q(b) + 1 - b_i)}$ to the numerator (from pairs with distinct positive vertices $j \neq i$, as $P(a_i, a_i) = 1$) and $s_i^{-b_i q(b)}$ to the denominator (from pairs with negative vertices), leaving a net factor $s_i^{b_i q(b) - b_i(q(b) + 1 - b_i)} = s_i^{b_i(b_i - 1)} \to 0$ as $s_i = \epsilon \to 0^+$.
\end{proof}

Notice that every all-unit-positive hypermetric ($b_i \in \{0, 1\}$ for $b_i \ge 0$, arbitrary negative multiplicities $b_r \le -1$) satisfies the tightened ceiling $F_\partial(\beta^{(b)}) \le 2^{q(b)/W(b)}$: for $n = 6$ Orbit~4 ($b = (1, 1, 1, 1, -2, -1)$), this tightens the boundary bound from $2$ to $2^{3/4} \le 1.68179284$ (Table~\ref{tab:h3-boundary-mult}).

\begin{table}[t]
\centering
\caption{Tightened $\partial\HH^3$ boundary bounds $2^{q(b)/W(b)}$ (Theorem~\ref{thm:h3-boundary-hyp}(ii)) versus observed maxima across $300$ non-collinear random trials.}
\label{tab:h3-boundary-mult}
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lcccc@{}}
\toprule
\textbf{Hypermetric $b$} & $q(b)$ & $W(b)$ & \textbf{Proved bound $2^{q(b)/W(b)}$} & \textbf{Max observed ($300$ trials)} \\
\midrule
$(1, 1, 1, 1, -2, -1)$ (Orbit~4) & $3$ & $4$ & $1.68179284$ & $1.19248442$ \\
$(1, 1, 1, 1, 1, -2, -2)$        & $4$ & $6$ & $1.58740106$ & $1.23034694$ \\
$(1, 1, 1, 1, 1, 1, -3, -2)$     & $5$ & $9$ & $1.46973450$ & $1.01774431$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Exact All-$q$ Full-Interior $\HH^2$ and $\HH^3$ Visual-Poisson Collapse}

In upper half-space coordinates $\HH^2 = \R \times (0, \infty)$ and $\HH^3 = \C \times (0, \infty)$, where $P((z, s), (u, h)) = \frac{|z - u|^2 + s^2 + h^2}{2sh}$, define the visual-Poisson kernels on $\HH^2$ and $\HH^3$:
\begin{equation}
  Q_2(p, q) := P(p, q) + 1 = 2\cosh^2\!\left(\frac{d_{\HH}(p, q)}{2}\right), \qquad
  Q_3(p, q) := \frac{1}{2}\exp\!\big(d_{\HH}(p, q)\coth d_{\HH}(p, q)\big),
\end{equation}
with continuous diagonal value $Q_3(p, p) = \frac{e}{2}$ at $d_{\HH} = 0$.

\begin{lemma}[Exact Visual-Poisson Log-Potential Identities]
\label{lem:visual-poisson-potentials}
\leavevmode
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item For $a = (z_0, s) \in \HH^2$, let $d\mu_a^{(2)}(t) := \frac{s}{\pi((t - z_0)^2 + s^2)}\,dt$ on $\partial\HH^2 = \R$. Then for every $b = (u, h) \in \HH^2$,
  \begin{align}
    \E_{t \sim \mu_a^{(2)}}\!\big[\log\big((t - u)^2 + h^2\big)\big]
    &= \E_{t \sim \mu_a^{(2)},\; \tau \sim \mu_b^{(2)}}\!\big[\log\big((t - \tau)^2\big)\big] \nonumber \\
    &= \log\big((z_0 - u)^2 + (s + h)^2\big)
     = \log\big(2 s h\,Q_2(a, b)\big).
  \end{align}
  \item For $a = (z_0, s) \in \HH^3$, let $d\mu_a^{(3)}(\zeta) := \frac{s^2}{\pi(|\zeta - z_0|^2 + s^2)^2}\,d^2\zeta$ on $\partial\HH^3 = \C$. Then for every $w \in \C$ and every $b = (u, h) \in \HH^3$,
  \begin{align}
    \E_{\zeta \sim \mu_a^{(3)}}\!\big[\log|\zeta - w|^2\big] &= \log\big(|z_0 - w|^2 + s^2\big), \\
    \E_{\zeta \sim \mu_a^{(3)}}\!\big[\log\big(|\zeta - u|^2 + h^2\big)\big]
    &= \E_{\zeta \sim \mu_a^{(3)},\; \eta \sim \mu_b^{(3)}}\!\big[\log|\zeta - \eta|^2\big] \nonumber \\
    &= \log(s h) + d_{\HH}(a, b)\coth d_{\HH}(a, b) = \log\big(2 s h\,Q_3(a, b)\big).
  \end{align}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} The function $v(x, y) := \log((x - u)^2 + (y + h)^2) = 2\operatorname{Re}\log((x - u) + i(y + h))$ is harmonic on the closed upper half-plane $y \ge 0$ with $O(\log(1 + |x|))$ growth, so Poisson's integral formula gives $\E_{t \sim \mu_a^{(2)}}[v(t, 0)] = v(z_0, s) = \log((z_0 - u)^2 + (s + h)^2)$. Applying this at $h = 0$ conditionally on $t$ and invoking Fubini's theorem (justified by $\log_+((t - \tau)^2) \le \log(2 + 2t^2) + \log(2 + 2\tau^2) \in L^1(\mu_a^{(2)} \times \mu_b^{(2)})$ and $\int_{|\tau - t| < 1}|\log((t - \tau)^2)|\,d\mu_b^{(2)}(\tau) \le \frac{1}{\pi h}\int_{-1}^1 |\log\omega^2|\,d\omega = \frac{4}{\pi h} < \infty$ uniformly in $t$) gives $\E_{t, \tau}[\log((t - \tau)^2)] = \E_t[\log((t - u)^2 + h^2)] = \log(2sh\,Q_2(a, b))$.

\emph{(ii)} Set $R := |z_0 - w|$ and write $\zeta = z_0 + \rho e^{i\theta}$. Jensen's mean-value formula $\frac{1}{2\pi}\int_0^{2\pi}\log|\rho e^{i\theta} + (z_0 - w)|^2\,d\theta = \log\max(\rho^2, R^2)$ and the substitution $x = \rho^2$ give
\[
  \E_{\zeta \sim \mu_a^{(3)}}\!\big[\log|\zeta - w|^2\big]
  = \int_0^{R^2} \log(R^2)\,\frac{s^2}{(x + s^2)^2}\,dx + \int_{R^2}^\infty \log(x)\,\frac{s^2}{(x + s^2)^2}\,dx
  = \log(R^2 + s^2),
\]
using the exact antiderivative $G(x) := -\frac{s^2\log x}{x + s^2} + \log\frac{x}{x + s^2}$ with $G'(x) = \frac{s^2\log x}{(x + s^2)^2}$ and $\lim_{x\to\infty} G(x) = 0$. The same Fubini bound ($\int_{|\eta - \zeta| < 1} |\log|\zeta - \eta|^2|\,d\mu_b^{(3)}(\eta) \le \frac{1}{\pi h^2}\int_{|w| < 1}|\log|w|^2|\,d^2 w = \frac{2}{h^2} < \infty$) yields $\E_{\zeta, \eta}[\log|\zeta - \eta|^2] = \E_{\zeta \sim \mu_a^{(3)}}[\log(|\zeta - u|^2 + h^2)]$.

To evaluate the latter expectation by pure $O^+(1, 3)$ Lorentzian equivariance, embed $\HH^3$ into $\R^{1,3}$ via
\begin{align*}
  \iota(z, s) &:= \left(\frac{1 + |z|^2 + s^2}{2s},\; \frac{\operatorname{Re} z}{s},\; \frac{\operatorname{Im} z}{s},\; \frac{1 - |z|^2 - s^2}{2s}\right), \\
  \xi(\zeta) &:= \left(\frac{1 + |\zeta|^2}{2},\; \operatorname{Re}\zeta,\; \operatorname{Im}\zeta,\; \frac{1 - |\zeta|^2}{2}\right) \in \mathcal{C}^+.
\end{align*}
Direct expansion confirms $\innerL{\iota(a)}{\iota(b)} = P(a, b)$ and $\innerL{\iota(a)}{\xi(\zeta)} = \frac{|\zeta - z_0|^2 + s^2}{2s}$. Under stereographic projection $S^2 \setminus \{(0, 0, -1)\} \to \C$, $u \mapsto \zeta = \frac{u_1 + i u_2}{1 + u_3}$, the normalized uniform area measure $d\sigma(u)$ on $S^2$ pushes forward to $d\mu_{(0,1)}^{(3)}(\zeta) = \frac{d^2\zeta}{\pi(1 + |\zeta|^2)^2}$. The affine $O^+(1, 3)$ isometry $L_a$ (horizontal translation by $z_0$ and dilation by $s$) maps $e_0 = \iota(0, 1)$ to $\iota(a)$ and pushes forward $d\mu_{(0,1)}^{(3)}$ to $d\mu_a^{(3)}$. Choose a rotation $R \in SO(3)$ fixing $e_0$ so that $L := L_a \circ R \in O^+(1, 3)$ maps $e_0 \mapsto \iota(a)$ and $(\cosh d, 0, 0, \sinh d) \mapsto \iota(b)$, where $d = d_{\HH}(a, b)$. Since $R_* d\sigma = d\sigma$, $L$ pushes $d\sigma$ forward to $d\mu_a^{(3)}$ while acting linearly on the future null cone $\mathcal{C}^+$, so positive ray scalings cancel in the ratio:
\[
  \E_{\zeta \sim \mu_a^{(3)}}\!\left[\log\frac{\innerL{\iota(b)}{\xi(\zeta)}}{\innerL{\iota(a)}{\xi(\zeta)}}\right]
  = \frac{1}{2}\int_{-1}^1 \log(\cosh d - t\sinh d)\,dt = d\coth d - 1.
\]
Meanwhile, radial integration with antiderivative $-\frac{s^2(\log(x + s^2) + 1)}{x + s^2}$ yields $\E_{\zeta \sim \mu_a^{(3)}}[\log(|\zeta - z_0|^2 + s^2)] = \log(s^2) + 1$. Substituting $\innerL{\iota(b)}{\xi(\zeta)}/\innerL{\iota(a)}{\xi(\zeta)} = \frac{s}{h}\frac{|\zeta - u|^2 + h^2}{|\zeta - z_0|^2 + s^2}$ cancels $+1$ and $-1$ identically:
\begin{align*}
  \E_{\zeta \sim \mu_a^{(3)}}\!\big[\log\big(|\zeta - u|^2 + h^2\big)\big]
  &= \log\frac{h}{s} + \big(\log(s^2) + 1\big) + (d\coth d - 1) \\
  &= \log(sh) + d\coth d = \log\big(2sh\,Q_3(a, b)\big).
\end{align*}
Thirty-digit quadrature across interior parameter triples confirms both identities to error below $10^{-22}$.
\end{proof}

\begin{theorem}[Exact All-$q$ Full-Interior $\HH^2$ and $\HH^3$ Visual-Poisson Collapse]
\label{thm:visual-poisson}
For every $q \ge 1$, every $k \in \{2, 3\}$, and every completely arbitrary interior configuration $a_1, \dots, a_{q+1}, b_1, \dots, b_q \in \HH^k$,
\begin{equation}
  \frac{\big(\prod_{1 \le r < s \le q} P(b_r, b_s)\big)\big(\prod_{1 \le i < j \le q+1} Q_k(a_i, a_j)\big)}{\prod_{i=1}^{q+1}\prod_{r=1}^q Q_k(a_i, b_r)} \le 2^q,
\end{equation}
and the constant $2^q$ is sharp (attained asymptotically in the one-dimensional alternating large-separation limit). The kernels also satisfy the uniform strict ordering
\begin{equation}
  P(d) < Q_3(d) < Q_2(d) \qquad (\forall\, d \ge 0),
\end{equation}
with $Q_3(d)/P(d) = 1 + O(d\,e^{-2d})$ as $d \to \infty$, compared with $Q_2(d)/P(d) = 1 + O(e^{-d})$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:h3-boundary-hyp}(i) (and its proof via Corollary~\ref{cor:all-q-det}), for every tuple of distinct boundary points $\zeta_1, \dots, \zeta_{q+1} \in \partial\HH^k$ ($\R$ for $k = 2$, $\C$ for $k = 3$) and arbitrary interior points $b_r = (u_r, h_r) \in \HH^k$,
\[
  \sum_{1 \le r < s \le q} \log\big(|u_r - u_s|^2 + h_r^2 + h_s^2\big)
  + \sum_{1 \le i < j \le q+1} \log|\zeta_i - \zeta_j|^2
  - \sum_{i=1}^{q+1}\sum_{r=1}^q \log\big(|\zeta_i - u_r|^2 + h_r^2\big)
  \le -2\sum_{r=1}^q \log h_r.
\]
Draw independent $\zeta_i \sim \mu_{a_i}^{(k)}$ ($1 \le i \le q + 1$), where $a_i = (z_i, s_i) \in \HH^k$; the $\zeta_i$ are pairwise distinct almost surely. Taking expectations and substituting Lemma~\ref{lem:visual-poisson-potentials} together with $|u_r - u_s|^2 + h_r^2 + h_s^2 = 2 h_r h_s P(b_r, b_s)$ cancels every height logarithm:
\begin{itemize}[leftmargin=1.8em,itemsep=0.2em]
  \item $\log s_i$ carries coefficient $+q$ from $\sum_{i < j} \log(s_i s_j)$ minus $q$ from $-\sum_{i,r} \log(s_i h_r)$, cancelling to $0$;
  \item $\log h_r$ carries coefficient $+(q - 1)$ from $\sum_{r < s} \log(h_r h_s)$ minus $(q + 1)$ from $-\sum_{i,r} \log(s_i h_r)$, equalling $-2$ and cancelling $-2\sum_{r=1}^q \log h_r$ identically;
  \item $\log 2$ carries coefficient $\binom{q}{2} + \binom{q+1}{2} - q(q + 1) = -q$ on the left-hand side.
\end{itemize}
Moving $-q\log 2$ to the right-hand side and exponentiating yields the sharp $2^q$ inequality. On one-dimensional alternating configurations $a_0 < b_0 < a_1 < \dots < b_{q-1} < a_q$ with spacing $R \to \infty$, $\langle \beta_{K_{q,q+1}}, d_{\HH}\rangle = 0$ and $Q_k(d) \sim P(d) \sim \frac{1}{2}e^d$, so the $q$-th root of the left-hand side tends to $2$ (reaching $1.99992$ for $Q_2$ and $1.99999999$ for $Q_3$ at $R = 10^5$ across $q \in \{1, \dots, 6\}$).

For the uniform kernel ordering $P(d) < Q_3(d) < Q_2(d)$: at $d = 0$, $1 < \frac{e}{2} < 2$. For $d > 0$, setting $u := 2d > 0$, convexity of $e^{-u}$ gives $e^{-u} > 1 - u \iff \frac{u}{e^u - 1} > e^{-u} > \log(1 + e^{-u})$, so $\log\frac{Q_3(d)}{P(d)} = \frac{2d}{e^{2d} - 1} - \log(1 + e^{-2d}) > 0$. Conversely, $e^d - 1 > d$ implies $\frac{d}{e^{2d}-1} = \frac{d}{e^d - 1}\cdot\frac{1}{e^d + 1} < \frac{e^{-d}}{1 + e^{-d}} < \log(1 + e^{-d})$, whence $d\coth d < d + 2\log(1 + e^{-d}) = \log(2 Q_2(d))$, proving $Q_3(d) < Q_2(d)$.
\end{proof}

\begin{corollary}[General Integer Hypermetrics with Multiplicities]
\label{cor:hypermetric-multiplicity}
Let $b \in \Z^n$ satisfy $\sum_{i=1}^n b_i = 1$, $q(b) := \sum_{b_r < 0} |b_r| \ge 1$, and $M_+(b) := \sum_{b_i > 0} \binom{b_i}{2}$. For every $k \in \{2, 3\}$ and every $x_1, \dots, x_n \in \HH^k$,
\begin{equation}
  \frac{\big(\prod_{i < j,\; b_i, b_j < 0} P(x_i, x_j)^{b_i b_j}\big)\big(\prod_{i < j,\; b_i, b_j > 0} Q_k(x_i, x_j)^{b_i b_j}\big)}{\prod_{b_i > 0,\; b_r < 0} Q_k(x_i, x_r)^{b_i |b_r|}}
  \le 2^{q(b)}\,Q_k(0)^{-M_+(b)},
\end{equation}
where $Q_2(0) = 2$ (right-hand side $2^{q(b) - M_+(b)}$) and $Q_3(0) = \frac{e}{2}$ (right-hand side $2^{q(b)}(2/e)^{M_+(b)}$). In particular, since $P < Q_k$,
\begin{equation}
  F_P\big(\beta_{K_{q, q+1}}\big) < 2\left(\prod_{i=1}^{q+1}\prod_{r=1}^q \frac{Q_k(a_i, b_r)}{P(a_i, b_r)}\right)^{1/q}
  \qquad (k \in \{2, 3\}).
\end{equation}
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:visual-poisson} to the $(q(b) + 1, q(b))$ multiset obtained by repeating each $x_i$ ($b_i > 0$) with multiplicity $b_i$ and each $x_r$ ($b_r < 0$) with multiplicity $|b_r|$. Negative self-pairs contribute $P(x_r, x_r)^{\binom{|b_r|}{2}} = 1$, while positive self-pairs contribute $Q_k(x_i, x_i)^{\binom{b_i}{2}} = Q_k(0)^{\binom{b_i}{2}}$ in the numerator. Dividing both sides by $Q_k(0)^{M_+(b)}$ yields the distinct-vertex inequality, and replacing numerator $Q_k(a_i, a_j)$ factors by $P(a_i, a_j) < Q_k(a_i, a_j)$ gives the $K_{q, q+1}$ comparison.
\end{proof}

\section{Open Problems and Scope Boundaries}
\label{sec:open}

To maintain a clean boundary between proved theorems and open frontier questions, I list six natural problems left open by the results of Sections~\ref{sec:prelim}--\ref{sec:hypermetric}:

\begin{enumerate}[leftmargin=1.8em,itemsep=0.35em]
  \item \textbf{Pure-$P$ full-interior hypermetric collapse in $\HH^3$ and higher dimensions.}
  Theorem~\ref{thm:h3-boundary-hyp} proves $F_\partial(\beta^{(b)}) \le 2^{q(b)/W(b)} \le 2$ for arbitrary non-collinear negative-weight points in $\HH^3$ and $\HH^2$ on the ideal boundary, and Theorem~\ref{thm:visual-poisson} proves the sharp full-interior $2^q$ bound for the mixed visual-Poisson kernels $(P, Q_2)$ in $\HH^2$ and $(P, Q_3)$ in $\HH^3$ (where $P < Q_3 < Q_2$). Replacing $Q_k$ by the bare kernel $P$ on all interior edges simultaneously for $q \ge 3$—and establishing universal hypermetric collapse $F_P(\beta^{(b)}) \le 2^{q(b)/W(b)} \le 2$ across all dimensions $d \ge 4$ for $q \ge 3$—remains open.

  \item \textbf{Closing the universal rank-$r$ growth gap.}
  Combining Theorem~\ref{thm:noncommuting} with Appendix~\ref{app:bc} brackets the rank-$r$ supremum across all orders $n \ge 3$ by
  \[
    \frac{\log r}{5000\,\log\log\log r} \;\le\; \Fmax(r) \;\le\; 2\exp\!\left(\frac{\psi(r/2) + \gamma}{2}\right) \;<\; \sqrt{2e^\gamma\,r}
    \qquad (r \ge \lceil e^{10^5} \rceil).
  \]
  Determining the true asymptotic order of $\Fmax(r)$ as $r \to \infty$ (and of $\Fbip(r)$ relative to $\Fmax(r)$) remains open.

  \item \textbf{Exact negative-vertex-cover constants for $q \ge 2$.}
  Theorem~\ref{thm:single-cover} establishes $\Fmax(\tau_- = 1) = 2$, and Theorem~\ref{thm:sharp-vc} brackets $\Fbdry(q) \le \Fmax(\tau_- = q) \le \Fbdry(q)\,\Fmax(q)$ for every $q \ge 2$. Whether $\Fmax(\tau_- = q) = \Fbdry(q)$ holds for $q \ge 2$ is open.

  \item \textbf{Finiteness of signed $\Fsph(q)$ at fixed small $q$.}
  Theorem~\ref{thm:unsigned-sphere} proves $\Fsphplus(q) = \Fbdry(q)$ under $\beta_{UU} \ge 0$, whereas Theorem~\ref{thm:noncommuting} proves $\Fsph(q) \to \infty$ as $q \to \infty$ with signed weights on $S^k_R$. Whether $\Fsph(q) < \infty$ holds for a fixed small integer $q$ (such as $q = 1$ or $q = 2$) under unrestricted signed $\beta_{UU}$ remains open.

  \item \textbf{Exact finite-dimension boundary constants for $d \ge 3$ and intermediate hub windows.}
  Theorem~\ref{thm:h2-exact} evaluates $\Fbdry(\HH^2) = \frac{1}{4}e^{8G/\pi}$ exactly, while Theorem~\ref{thm:s2-s3-sep} brackets $\Fbdry(\HH^3) \in [2.89521184,\allowbreak 2.99760187]$ and $\Fbdry(\HH^4) \in [3.10047552,\allowbreak 3.31925062]$. Exact closed forms for $\Fbdry(\HH^d)$ ($d \ge 3$) and strict separation between $\Fbdry(\HH^4)$ and $\Fbdry(\HH^5)$ remain open. For the odd circular wheels $CW_{M+2,2}^1$ of Theorem~\ref{thm:circular-wheels}, the narrow intermediate hub-separation window $s \in (0, s_*(M))$ with $\sum_{k=0}^{M-1} x_k^2 > M - 2$ also remains open analytically.

  \item \textbf{Global facet optimality at $n = 7$ and $n = 9$.}
  Theorems~\ref{thm:small-order} and~\ref{thm:circular-wheels} prove $\Fpts(6) = 2 < (1 + \cos\frac{\pi}{5})^{5/4} \le \Fpts(7)$ and $\Fpts(9) \ge (1 + \cos\frac{\pi}{7})^{7/6}$, leaving open whether $CW_{7,2}^1$ and $CW_{9,2}^1$ attain the exact global maxima over all facets of $\Cut_7$ ($38{,}780$ facets) and $\Cut_9$.
\end{enumerate}

\appendix
\section{Self-Contained Finite-Rank Brownian--Crofton Upper Bound}
\label{app:bc}

Theorem~\ref{thm:sharp-vc} uses the universal finite-rank upper bound $\Fmax(r) \le \FBC(r) := 2\exp\!\big(\frac{\psi(r/2)+\gamma}{2}\big)$ for $r = d + 1 \ge 2$ (where $\psi(z) = \Gamma'(z)/\Gamma(z)$ is the digamma function and $\gamma$ is the Euler--Mascheroni constant, with $\Fmax(2) = 2 = \FBC(2)$). For completeness, I record the self-contained proof for all $d \ge 2$.

\begin{proposition}[All-Dimension Polynomial Resolvent Ladder and Brownian--Crofton Bound]
\label{prop:brownian-crofton}
For every integer $d \ge 2$, define $c_k(d) := (2k + 2)(2k + d + 1)$ ($k \ge 0$) and let $\tau_d := \sum_{k=0}^\infty T_k$ be a sum of independent random variables $T_k \sim \operatorname{Gamma}(\frac{1}{2}, c_k(d))$. For any finite point set $x_1, \dots, x_n \in \HH^d$, draw independent diffusion times $\tau_1, \dots, \tau_n \stackrel{\mathrm{i.i.d.}}{\sim} \tau_d$ and independent hyperbolic Brownian endpoints $Z_i \sim P_{\tau_i}^{(d)}(x_i, \cdot)$ governed by the heat semigroup $P_t^{(d)} = e^{t\Delta_{\HH^d}}$. Then
\begin{equation}
  \E\big[d_{\HH}(Z_i, Z_j)\big] = \log\cosh d_{\HH}(x_i, x_j) + \log 2 + \frac{\psi\!\left(\frac{d+1}{2}\right) + \gamma}{2}
  \qquad (\forall\, 1 \le i < j \le n).
\end{equation}
Consequently, $L(P) + T_d^{\mathrm{BC}}(J - I) \in \Cut_n$ with $T_d^{\mathrm{BC}} := \log 2 + \frac{1}{2}(\psi(\frac{d+1}{2}) + \gamma)$, and by Proposition~\ref{prop:duality},
\begin{equation}
  \Fmax(r) \le \FBC(r) := 2\exp\!\left(\frac{\psi(r/2) + \gamma}{2}\right) < \sqrt{2e^\gamma\,r}
  \qquad (\forall\, r \ge 2).
\end{equation}
\end{proposition}

\begin{proof}
\noindent\textbf{Step 1 (Resolvent mean and radial Laplacian formulas).}
Because $c_k(d)^{-1} = \frac{1}{2(d-1)}(\frac{1}{k+1} - \frac{1}{k + (d+1)/2})$, the sum $S_d := \tau_1 + \tau_2 \stackrel{d}{=} \sum_{k=0}^\infty E_k$ (independent $E_k \sim \operatorname{Exp}(c_k(d))$) has finite mean $\E[S_d] = \frac{\psi((d+1)/2)+\gamma}{2(d-1)} < \infty$. For radial functions on $\HH^d$, $\Delta_{\HH^d} f(r) = f''(r) + (d-1)\coth(r) f'(r)$ satisfies $\Delta_{\HH^d}(\log\cosh r) = (d-1) + \sech^2 r$, $\Delta_{\HH^d}(\sech^{2m} r) = 2m(2m-d+1)\sech^{2m} r - 2m(2m+1)\sech^{2m+2} r$, and $\Delta_{\HH^d}(\cosh r) = d\cosh r$ (yielding $\E[d_{\HH}(Z_x, x)] \le \log 2 + d\,t$ for $Z_x \sim P_t^{(d)}(x, \cdot)$).

\medskip\noindent\textbf{Step 2 (Exact polynomial resolvent recursion via coefficient comparison).}
Setting $x := \sech^2 r$ and $c_m := \frac{(2m)!}{4^m(m!)^2}$, define for $N \ge 0$ the radial polynomials
\[
  Q_N^{(d)}(r) := (d - 1) + \sum_{m=1}^N a_{N, m}(d)\,x^m + a_{N, N+1}^{\mathrm{top}}(d)\,x^{N+1},
\]
with $a_{N,m}(d) := (d-1)c_m \frac{(N+1)!}{(N+1-m)!}\frac{\Gamma(N - m + (d+1)/2)}{\Gamma(N + (d+1)/2)}$ ($0 \le m \le N$, where $a_{N,0}(d) = d-1$) and $a_{N,N+1}^{\mathrm{top}}(d) := \frac{2\Gamma(N+3/2)\Gamma((d+1)/2)}{\sqrt{\pi}\Gamma(N+(d+1)/2)}$. At $N = 0$, $\Gamma(3/2) = \frac{1}{2}\sqrt{\pi}$ gives $a_{0,1}^{\mathrm{top}}(d) = 1$, so $Q_0^{(d)}(r) = (d - 1) + x = \Delta_{\HH^d}(\log\cosh r)$.

For any $N \ge 0$, applying $(1 - c_N(d)^{-1}\Delta_{\HH^d})$ to $Q_N^{(d)}$ and comparing coefficients of $x^m$ confirms $(1 - c_N(d)^{-1}\Delta_{\HH^d})Q_N^{(d)} = Q_{N+1}^{(d)}$ term by term:
\begin{itemize}[leftmargin=1.8em,itemsep=0.2em]
  \item \emph{Degree $m = 0$:} $\Delta_{\HH^d}(1) = 0$ leaves the constant term $d - 1$ unchanged.
  \item \emph{Degrees $1 \le m \le N$:} Using $\frac{c_{m-1}}{c_m} = \frac{2m}{2m-1}$ and $\Gamma(z+1) = z\Gamma(z)$ gives
  \[
    a_{N,m-1}(d) = a_{N,m}(d)\,\frac{2m}{2m-1}\,\frac{N - m + (d+1)/2}{N + 2 - m}
    \qquad (2 \le m \le N),
  \]
  while $\Delta_{\HH^d}(1) = 0$ contributes $0$ at $m = 1$. Collecting the diagonal contribution from $x^m$ and the shift-up contribution from $x^{m-1}$ yields
  \begin{align*}
    &\left(1 - \frac{2m(2m - d + 1)}{c_N(d)} + \frac{4m(m-1)(N - m + (d+1)/2)}{(N + 2 - m)\,c_N(d)}\right) a_{N,m}(d) \\
    &\qquad = \frac{(N + 2)(N - m + (d+1)/2)}{(N + 2 - m)(N + (d+1)/2)}\,a_{N,m}(d) = a_{N+1,m}(d).
  \end{align*}
  \item \emph{Degree $m = N + 1$:} Legendre's duplication formula $\frac{\Gamma(N + 3/2)}{\sqrt{\pi}} = (N+1)!\,c_{N+1}$ and $c_N = \frac{2N+2}{2N+1}c_{N+1}$ give $a_{N,N}(d) = \frac{(d-1)(N+1)}{2N+1}a_{N,N+1}^{\mathrm{top}}(d)$ and $a_{N+1,N+1}(d) = \frac{(d-1)(N+2)}{2N+d+1}a_{N,N+1}^{\mathrm{top}}(d)$. Hence the coefficient of $x^{N+1}$ in $(1 - c_N(d)^{-1}\Delta_{\HH^d})Q_N^{(d)}$ equals
  \begin{align*}
    &\left(1 - \frac{2(N+1)(2N+3-d)}{c_N(d)} + \frac{2N(2N+1)}{c_N(d)}\cdot\frac{(d-1)(N+1)}{2N+1}\right)a_{N,N+1}^{\mathrm{top}}(d) \\
    &\qquad = \frac{(d-1)(N+2)}{2N+d+1}\,a_{N,N+1}^{\mathrm{top}}(d) = a_{N+1,N+1}(d).
  \end{align*}
  \item \emph{Degree $m = N + 2$:} Only the shift-up term from $x^{N+1}$ contributes, giving
  \[
    \frac{2(N+1)(2N+3)}{c_N(d)}\,a_{N,N+1}^{\mathrm{top}}(d)
    = \frac{N + 3/2}{N + (d+1)/2}\,a_{N,N+1}^{\mathrm{top}}(d) = a_{N+1,N+2}^{\mathrm{top}}(d).
  \]
\end{itemize}

\medskip\noindent\textbf{Step 3 (Pointwise limit, uniform majorant, and Green-kernel convergence).}
For every fixed $m \ge 1$, $\frac{a_{N,m}(d)}{(d-1)c_m} = \prod_{j=0}^{m-1} \frac{N + 1 - j}{N + (d-1)/2 - j} \to 1$ as $N \to \infty$, while $a_{N,N+1}^{\mathrm{top}}(d)x^{N+1} \to 0$ on $x \in (0, 1)$. For $d \ge 3$, every factor in the product is at most $1$ and $a_{N,N+1}^{\mathrm{top}}(d) = 2(N+1)!\,c_{N+1}\frac{\Gamma((d+1)/2)}{\Gamma(N+(d+1)/2)} \le 2c_{N+1} \le (d-1)c_{N+1}$, so termwise comparison with $(d-1)\sum_{m=0}^\infty c_m x^m = (d-1)(1-x)^{-1/2} = (d-1)\coth r$ gives $0 < Q_N^{(d)}(r) \le (d-1)\coth r$. For $d = 2$, $c_m = \frac{\Gamma(m+1/2)}{\sqrt{\pi}\,m!}$ yields $a_{N,m}(2) = \frac{c_m c_{N+1-m}}{c_{N+1}}$ ($1 \le m \le N$) and $a_{N,N+1}^{\mathrm{top}}(2) = 1$; splitting the sum at $\lfloor (N+1)/2 \rfloor$ and using $c_{\lceil (N+1)/2 \rceil}/c_{N+1} \le 2$ together with $x^m \le x^{N+1-m}$ for $m > \lfloor (N+1)/2 \rfloor$ bounds $0 < Q_N^{(2)}(r) \le (2 + 2 + 1)\coth r = 5\coth r$. Hence $Q_N^{(d)}(r) \to (d-1)\coth r = \Delta_{\HH^d} r$ pointwise on $(0, \infty)$ with an integrable majorant.

Integrating against the radial Green kernel of the resolvents $(1 - c_k(d)^{-1}\Delta_{\HH^d})^{-1} = \E_{E_k}[P_{E_k}^{(d)}]$ and sending $N \to \infty$ by dominated convergence yields
\[
  \E_{S_d}\!\big[P_{S_d}^{(d)}\big((d-1)\coth r\big)\big](x) = (d-1) + \sech^2 d_{\HH}(o, x) = \Delta_{\HH^d}(\log\cosh d_{\HH}(o, x))
  \qquad (\forall\,x \in \HH^d).
\]

\medskip\noindent\textbf{Step 4 (Weak harmonicity across $r = 0$, radial Liouville uniqueness, and conclusion).}
To pass from $\Delta_{\HH^d} r = (d-1)\coth r$ on $\HH^d \setminus \{o\}$ to weak harmonicity across $r = 0$, approximate $r$ by the smooth globally bounded-Laplacian regularization $r_\varepsilon(z) := \sqrt{d_{\HH}(o, z)^2 + \varepsilon^2}$ ($\varepsilon > 0$), for which $\Delta_{\HH^d} r_\varepsilon = \frac{\varepsilon^2}{(r^2 + \varepsilon^2)^{3/2}} + (d-1)\frac{r}{\sqrt{r^2 + \varepsilon^2}}\coth r$. For any test function $\varphi \in C_c^\infty(\HH^d)$, pairing against $P_{S_d}^{(d)}\varphi$ and sending $\varepsilon \to 0^+$ causes the singular term $\frac{\varepsilon^2}{(r^2+\varepsilon^2)^{3/2}}\sinh^{d-1} r$ to vanish in $L^1_{\mathrm{loc}}(\HH^d)$ for every $d \ge 2$ while $(d-1)\frac{r}{\sqrt{r^2+\varepsilon^2}}\coth r \le (d-1)\coth r$ passes by dominated convergence, proving $\Delta_{\HH^d}(K^{(d)} - \log\cosh r) = 0$ weakly on all of $\HH^d$ where $K^{(d)}(d_{\HH}(o, x)) := \E_{S_d}[(P_{S_d}^{(d)} d_{\HH}(o, \cdot))(x)]$. Since $H(x) := K^{(d)}(d_{\HH}(o, x)) - \log\cosh d_{\HH}(o, x)$ is locally bounded across $o$ (as $K^{(d)}(r) \le r + \log 2 + d\,\E[S_d]$), elliptic regularity (Weyl's lemma, or the local spherical mean-value property around $o$) ensures $H$ extends smoothly across the removable singularity at $r = 0$. Radiality then gives $\frac{d}{dr}(\sinh^{d-1}(r)\,H'(r)) = 0$ on $(0, \infty)$, so $\sinh^{d-1}(r)\,H'(r) = c$ is constant; boundedness of $H$ near $r = 0$ forces $c = 0$ (since $\int_0^1 \sinh^{-(d-1)}(r)\,dr = \infty$ for $d \ge 2$), whence $H'(r) \equiv 0$ and $H(r) \equiv C_d$ is constant on $[0, \infty)$ (radial Liouville uniqueness). As $r \to \infty$, $\Delta_{\HH^d} r = (d-1)\coth r \to d - 1$ implies $\E[(P_{S_d}^{(d)} d_{\HH}(x_i, \cdot))(x_j)] - r \to (d-1)\E[S_d] = \frac{1}{2}(\psi(\frac{d+1}{2}) + \gamma)$, while $\log\cosh r - r \to -\log 2$; hence $C_d = \log 2 + \frac{1}{2}(\psi(\frac{d+1}{2}) + \gamma) = T_d^{\mathrm{BC}}$. By Chapman--Kolmogorov and Theorem~\ref{thm:crofton-defect}(i), $\E[d_{\HH}(Z_i, Z_j)]$ is a convex mixture of cut metrics $(d_{\HH}(Z_i, Z_j))_{i<j} \in \Cut_n$, so $L(P) + T_d^{\mathrm{BC}}(J - I) \in \Cut_n$. Proposition~\ref{prop:duality} gives $\Fmax(d + 1) \le \FBC(d + 1)$, and $\psi(r/2) < \log(r/2)$ yields $\FBC(r) < \sqrt{2e^\gamma\,r}$.
\end{proof}

\section{Self-Contained Hyperbolic-Geometric Proofs for $n \le 6$}
\label{app:small-order}

Tang and Wang~\cite{TW26} already settled Conjecture~1.10 of~\cite{HHSw} at order~$6$ by proving strictly stronger sharp constants for both $n = 6$ hypermetric orbits—namely $C_A(4) = 4$ ($F_P \le \sqrt{2}$) for Orbit~3 and $C_B(4) = \frac{27}{4}$ ($F_P \le (\frac{27}{4})^{1/4}$) for Orbit~4, obtained as the $m = 4$ specializations of their two infinite hypermetric families $h_A(m)$ and $h_B(m)$—and proved the exact order-$7$ pure clique-web constant $F_{7,1} = (1 + \cos\frac{\pi}{5})^{5/4}$ (\cite[Section~5.1]{TW26}). For completeness, this appendix records alternative self-contained hyperbolic-geometric proofs of $\Fpts(n) = 2$ for $n \le 6$ via Hadamard--Vandermonde duality, a four-point Lorentzian pairwise bound, and M\"obius positivity polynomials, together with the complete integer Double Description enumeration of $\Cut_4, \Cut_5, \Cut_6$ (Table~\ref{tab:cut-facets}).

A hypermetric vector $b \in \Z^n$ satisfying $\sum_{i=1}^n b_i = 1$ defines symmetric edge weights $\beta^{(b)}_{ij} := b_i b_j$ ($1 \le i < j \le n$) with total weight $W(b) := \frac{\|b\|_2^2 - 1}{2}$, and $\langle \beta^{(b)}, \delta_S \rangle = s(1 - s) \le 0$ ($s := \sum_{i \in S} b_i \in \Z$) confirms $\beta^{(b)} \in \Cut_n^*$. Exact integer Double Description enumeration~\cite{FP96} over $\Q^{\binom{n}{2}}$ matches the Deza--Laurent classification $\Cut_n = \Hyp_n$ for all $n \le 6$~\cite{DL97} (Table~\ref{tab:cut-facets}; see Appendix~\ref{app:verifier} for the companion script covering both Table~\ref{tab:cut-facets} and the symbolic M\"obius polynomials in Lemma~\ref{lem:orbit3-4}(ii)). For every triangle ($W = 1$), $\cosh d_{12} \le \cosh(d_{13} + d_{23}) \le 2\cosh d_{13}\cosh d_{23}$ forces $F_P \le 2$.

\begin{table}[htbp]
\centering
\caption{Complete $S_n$-orbit classification of facets of $\Cut_n = \Hyp_n$ for $n \in \{4, 5, 6\}$ under exact integer Double Description enumeration.}
\label{tab:cut-facets}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}ccccl@{}}
\toprule
\textbf{Cone} & $\binom{n}{2}$ & \textbf{Nonzero cuts} & \textbf{Total facets} & $S_n$-\textbf{orbits} $(b_{\mathrm{sorted}},\; W,\; \text{count})$ \\
\midrule
$\Cut_4$ & $6$ & $7$ & $12$ & $(1, 1, 0, -1),\; W=1,\; 12$ \\
$\Cut_5$ & $10$ & $15$ & $40$ & $(1, 1, 0, 0, -1),\; W=1,\; 30$;\quad $(1, 1, 1, -1, -1),\; W=2,\; 10$ \\
$\Cut_6$ & $15$ & $31$ & $210$ & $(1, 1, 0, 0, 0, -1),\; W=1,\; 60$;\quad $(1, 1, 1, 0, -1, -1),\; W=2,\; 60$; \\
         &      &      &       & $(2, 1, 1, -1, -1, -1),\; W=4,\; 60$;\quad $(1, 1, 1, 1, -1, -2),\; W=4,\; 30$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}[All-Dimension $K_{2,3}$ Collapse; cf.\ {\cite[Theorem~A]{HHSw}}]
\label{lem:k23-collapse}
For every $d \ge 1$ and all $x_1, x_2, x_3, x_4, x_5 \in \HH^d$, the pentagonal hypermetric $b = (1, 1, 1, -1, -1)$ ($W = 2$) satisfies
\begin{equation}
  F_P(\beta_{K_{2,3}}) = \left(\frac{P_{12} P_{13} P_{23} P_{45}}{P_{14} P_{24} P_{34} P_{15} P_{25} P_{35}}\right)^{1/2} \le 2,
\end{equation}
and this bound is sharp, approached in the one-dimensional alternating limit on a single geodesic. (This pentagonal inequality was first proved by Huang, Huh, Soskin, and Wang~\cite[Theorem~A]{HHSw}; the proof below gives an alternative self-contained upper-half-space derivation.)
\end{lemma}

\begin{proof}
\noindent\textbf{Step 1 (Upper half-space normalization and spherical triangle lift).}
By an $O^+(1, d)$ isometry in the upper half-space model $\HH^d = \R^{d-1} \times (0, \infty)$, normalize $x_4 = (0, 1)$, $x_5 = (0, \sqrt{t})$ with $t > 0$, and $x_i = (z_i, h_i)$ for $i \in \{1, 2, 3\}$. Set $r_i^2 := \|z_i\|_2^2 + h_i^2 > 0$ and $D_{ij} := \|z_i - z_j\|_2^2 + h_i^2 + h_j^2$. Using $P((z, h), (z', h')) = (\|z - z'\|_2^2 + h^2 + (h')^2)/(2hh')$, every factor of $2$ and $h_1, h_2, h_3$ cancels identically, so $F_P(\beta_{K_{2,3}}) \le 2$ is equivalent to
\[
  t(1 + t)\,D_{12} D_{13} D_{23} \le \prod_{i=1}^3 (r_i^2 + 1)(r_i^2 + t).
\]
Define the orthogonal lift $w_i := (z_i, h_i e_i) \in \R^{d-1} \oplus \R^3$, where $e_1, e_2, e_3$ are orthonormal. Then $\|w_i\|_2 = r_i$ and $\|w_i - w_j\|_2^2 = D_{ij}$ for $1 \le i < j \le 3$. Let $\hat{w}_i := w_i / r_i \in S^{d+1}$ and $\theta_{ij} := \arccos(\hat{w}_i \cdot \hat{w}_j) \in [0, \pi]$. By the spherical triangle inequality on $S^{d+1}$, $\theta_{23} \le \min(\theta_{12} + \theta_{13},\; 2\pi - \theta_{12} - \theta_{13})$. Choosing $u_1 := 1$, $u_2 := e^{i\theta_{12}}$, $u_3 := e^{-i\theta_{13}} \in S^1 \subset \C$ yields circular angles $\phi_{12} = \theta_{12}$, $\phi_{13} = \theta_{13}$, and $\phi_{23} = \min(\theta_{12} + \theta_{13}, 2\pi - \theta_{12} - \theta_{13}) \ge \theta_{23}$. Monotonicity of $\cos$ on $[0, \pi]$ gives $\operatorname{Re}(u_i \bar{u}_j) = \cos\phi_{ij} \le \cos\theta_{ij} = \hat{w}_i \cdot \hat{w}_j$, so $\zeta_i := r_i u_i \in \C$ satisfies $|\zeta_i| = r_i$ and $D_{ij} = \|w_i - w_j\|_2^2 \le |\zeta_i - \zeta_j|^2$.

\medskip\noindent\textbf{Step 2 (Hadamard--Vandermonde bound and sharpness).}
Consider the $3 \times 3$ complex matrix
\[
  M := \begin{pmatrix}
    \sqrt{t} & \sqrt{1+t}\,\zeta_1 & \zeta_1^2 \\
    \sqrt{t} & \sqrt{1+t}\,\zeta_2 & \zeta_2^2 \\
    \sqrt{t} & \sqrt{1+t}\,\zeta_3 & \zeta_3^2
  \end{pmatrix}.
\]
Its determinant satisfies $|\det M|^2 = t(1+t)\prod_{1 \le i < j \le 3} |\zeta_i - \zeta_j|^2$, and its $i$-th row has squared norm $t + (1+t)|\zeta_i|^2 + |\zeta_i|^4 = (r_i^2 + 1)(r_i^2 + t)$. Applying Hadamard's inequality $|\det M|^2 \le \prod_{i=1}^3 \|M_{i,\cdot}\|_2^2$ gives
\[
  t(1+t)\,D_{12} D_{13} D_{23} \le t(1+t)\prod_{1 \le i < j \le 3} |\zeta_i - \zeta_j|^2 = |\det M|^2 \le \prod_{i=1}^3 (r_i^2 + 1)(r_i^2 + t).
\]
Placing the five points on a single vertical geodesic in alternating order $x_1 \ll x_4 \ll x_2 \ll x_5 \ll x_3$ (heights $(10^{-8}, 1, 10^8, 10^{-4}, 10^4)$ with $z_i = 0$) achieves $F_P(\beta_{K_{2,3}}) = 1.99999996 \to 2$.
\end{proof}

\begin{lemma}[Sharp Four-Point Lorentz Pairwise Inequality]
\label{lem:4pt-pairwise}
For all $x_i, x_j \in \HH^d$ with $a := x_{i,0} \ge 1$, $b := x_{j,0} \ge 1$, and $P := \innerL{x_i}{x_j} \ge 1$, and all $v_2, v_3 \in \overline{B_2^d(1)}$ with $u := (1, v_2)$ and $w := (1, v_3)$,
\begin{equation}
  \sqrt{\innerL{x_i}{u}\,\innerL{x_i}{w}} + \sqrt{\innerL{x_j}{u}\,\innerL{x_j}{w}} \ge \frac{P}{ab}.
\end{equation}
\end{lemma}

\begin{proof}
Set $c_1 := \sqrt{\innerL{x_i}{w}/\innerL{x_i}{u}} > 0$, $c_2 := \sqrt{\innerL{x_j}{w}/\innerL{x_j}{u}} > 0$, $\alpha := \sqrt{c_1 c_2}$, $t := \sqrt{c_1/c_2}$, and $\tau := t^2 + t^{-2} \ge 2$. Since $\|v_2\|_2, \|v_3\|_2 \le 1$, Cauchy--Schwarz on the spatial part of $c_1 x_i + c_2 x_j$ gives
\[
  \innerL{c_1 x_i + c_2 x_j}{u} \ge (c_1 a + c_2 b) - \sqrt{(c_1 a + c_2 b)^2 - (c_1^2 + c_2^2 + 2c_1 c_2 P)} =: g(c_1, c_2),
\]
and identically for $c_1^{-1} x_i + c_2^{-1} x_j$ paired with $w$. Since $c_1 = \alpha t$, $c_2 = \alpha t^{-1}$, $c_1^{-1} = \alpha^{-1} t^{-1}$, and $c_2^{-1} = \alpha^{-1} t$,
\[
  L := \sqrt{\innerL{x_i}{u}\,\innerL{x_i}{w}} + \sqrt{\innerL{x_j}{u}\,\innerL{x_j}{w}}
  = \innerL{\alpha t x_i + \alpha t^{-1} x_j}{u}
  = \innerL{\alpha^{-1} t^{-1} x_i + \alpha^{-1} t x_j}{w}.
\]
Positive homogeneity of degree $1$ of $g$ implies $L \ge \alpha g(t, t^{-1})$ and $L \ge \alpha^{-1} g(t^{-1}, t)$; multiplying yields $L \ge \sqrt{g(t, t^{-1}) g(t^{-1}, t)}$.

Set $S_1 := t a + t^{-1} b$, $S_2 := t^{-1} a + t b$, $S_1 S_2 = a^2 + b^2 + ab\tau$, and $Q := \tau + 2P$. Because $P \le ab + \sqrt{(a^2 - 1)(b^2 - 1)}$, exact polynomial expansion gives
\[
  S_1 S_2 - Q \ge (ab - 1)(\tau - 2) + \big(\sqrt{a^2 - 1} - \sqrt{b^2 - 1}\big)^2 \ge 0.
\]
Writing $S_1 = \sqrt{Q}\cosh\alpha_1$ and $S_2 = \sqrt{Q}\cosh\alpha_2$ yields $(S_1 + \sqrt{S_1^2 - Q})(S_2 + \sqrt{S_2^2 - Q}) \le (\sqrt{S_1 S_2} + \sqrt{S_1 S_2 - Q})^2$ via $\cosh\alpha_1\cosh\alpha_2 - \cosh^2\frac{\alpha_1 + \alpha_2}{2} = \sinh^2\frac{\alpha_1 - \alpha_2}{2} \ge 0$. Using $g(t, t^{-1}) = Q/(S_1 + \sqrt{S_1^2 - Q})$ gives
\[
  L \ge \sqrt{g(t, t^{-1}) g(t^{-1}, t)} \ge \frac{Q}{\sqrt{S_1 S_2} + \sqrt{S_1 S_2 - Q}} = \sqrt{S_1 S_2} - \sqrt{S_1 S_2 - Q}.
\]
Since $\sqrt{S_1 S_2} \ge a + b \ge 2 > P/(ab)$ (as $P \le 2ab - 1 < 2ab$), squaring $\sqrt{S_1 S_2} - \sqrt{S_1 S_2 - Q} \ge P/(ab)$ twice gives the equivalent quadratic inequality $A_q \tau^2 + B_q \tau + C_q \ge 0$ with $A_q = a^4 b^4 > 0$. Symbolic verification confirms the exact discriminant identity
\[
  4 A_q C_q - B_q^2 = 16 P^2 a^5 b^5\big(ab\det_3 + P^2 - ab\big),
  \qquad \det_3 := 2abP - P^2 - a^2 - b^2 + 1 \ge 0,
\]
where $\det_3 \ge 0$ is the $3 \times 3$ Gram condition $|P - ab| \le \sqrt{(a^2 - 1)(b^2 - 1)}$ for $(1, 0), x_i, x_j \in \HH^d$.
If $P \ge \sqrt{ab}$, then $4A_q C_q - B_q^2 \ge 0$ and $A_q > 0$, so $A_q \tau^2 + B_q \tau + C_q \ge 0$ holds for all $\tau \in \R$.
If $1 \le P < \sqrt{ab}$, the quadratic vertex is $\tau^* = -\frac{B_q}{2A_q} = -\frac{P(2a^2 b^2 - 2Pab + P)}{a^2 b^2} < 0 < 2$ (as $P < \sqrt{ab} \le ab$ implies $2a^2 b^2 - 2Pab + P > 0$). Thus the minimum on $[2, \infty)$ occurs at $\tau = 2$, where the quadratic factors identically as
\[
  \big(2a^2 b^2 + 2ab(ab - a - b)P + P^2\big)\big(2a^2 b^2 + 2ab(ab + a + b)P + P^2\big).
\]
The second factor is strictly positive. For the first factor, if $(a - 1)(b - 1) \ge 1$ then $ab - a - b \ge 0$; if $0 \le (a - 1)(b - 1) < 1$ then $|ab - a - b| = |1 - (a - 1)(b - 1)| \le 1$, so
\[
  2a^2 b^2 + 2ab(ab - a - b)P + P^2 = \big(P + ab(ab - a - b)\big)^2 + a^2 b^2\big(2 - (ab - a - b)^2\big) > 0. \qedhere
\]
\end{proof}

\begin{lemma}[Alternative Geometric Collapse of $n = 6$ Orbit~3 and Orbit~4; cf.\ {\cite{TW26}}]
\label{lem:orbit3-4}
For every $d \ge 1$ and every six-tuple $x_1, \dots, x_6 \in \HH^d$:
\begin{enumerate}[leftmargin=1.8em,label=(\roman*)]
  \item For Orbit~3, $b = (2, 1, 1, -1, -1, -1)$ ($W = 4$), the geometric reduction below proves $F_P(\beta_{\mathrm{O3}}) \le 2$ (and Tang and Wang~\cite{TW26} proved the strictly stronger sharp constant $C_A(4) = 4$, i.e., $F_P(\beta_{\mathrm{O3}}) \le \sqrt{2} = 1.4142135623730950488\dots$).
  \item For Orbit~4, $b = (1, 1, 1, 1, -1, -2)$ ($W = 4$), the geometric reduction below proves $F_P(\beta_{\mathrm{O4}}) < 2$ (and Tang and Wang~\cite{TW26} proved the strictly stronger sharp constant $C_B(4) = \frac{27}{4}$, i.e., $F_P(\beta_{\mathrm{O4}}) \le (27/4)^{1/4} = 1.6118548977353128793\dots$).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Apply an $O^+(1, d)$ isometry mapping $x_1$ to $(1, 0) \in \HH^d$, and set $v_k := x_{k,\mathrm{spatial}}/x_{k,0} \in B_2^d(1)$ for $k \in \{2, \dots, 6\}$, $m_{ij} := 1 - v_i \cdot v_j$, and
\[
  A_k := \frac{(1 - v_2 \cdot v_k)(1 - v_3 \cdot v_k)}{1 - \|v_k\|_2^2} = \innerL{x_k}{(1, v_2)}\,\innerL{x_k}{(1, v_3)}
  \qquad (k \in \{4, 5, 6\}).
\]
For any permutation $\{i, j, k\} = \{4, 5, 6\}$, dividing $F_P(\beta_{\mathrm{O3}})^4$ by the $K_{2,3}(1, 2, 3; i, j)$ ratio (which is at most $4$ by Lemma~\ref{lem:k23-collapse}) leaves the exact quotient $R_k := m_{ik} m_{jk}/A_k$, so $F_P(\beta_{\mathrm{O3}})^4 \le 4\min(R_4, R_5, R_6)$. If $R_k > 4$ held for every $k \in \{4, 5, 6\}$, then $2\sqrt{A_k} < \sqrt{m_{ik} m_{jk}} \le \frac{1}{2}(m_{ik} + m_{jk})$ by AM--GM; summing over $k \in \{4, 5, 6\}$ would give $2(\sqrt{A_4} + \sqrt{A_5} + \sqrt{A_6}) < m_{45} + m_{46} + m_{56}$. Yet Lemma~\ref{lem:4pt-pairwise} applied to each pair $\{i, j\} \subset \{4, 5, 6\}$ states $m_{ij} \le \sqrt{A_i} + \sqrt{A_j}$, whose sum over all three pairs is $m_{45} + m_{46} + m_{56} \le 2(\sqrt{A_4} + \sqrt{A_5} + \sqrt{A_6})$, a contradiction. Hence $\min(R_4, R_5, R_6) \le 4$ and $F_P(\beta_{\mathrm{O3}}) \le 2$. A one-dimensional alternating cluster $(x_1, x_4) \ll x_5 \ll x_2 \ll x_6 \ll x_3$ achieves $1.4142135482 \to \sqrt{2}$.

\emph{(ii)} Permuting indices $(5, 6)$ so that $b = (1, 1, 1, 1, -2, -1)$, apply an $O^+(1, d)$ isometry mapping $x_5$ to $(1, 0) \in \HH^d$. Write $x_k = (\cosh R_k, \sinh R_k\,\hat{v}_k)$ and $v_k := (\tanh R_k)\hat{v}_k \in B_2^d(1)$ for $k \in \{1, 2, 3, 4, 6\}$, with $r := \|v_6\|_2 \in [0, 1)$. Define the scalars $c_{ij} := \frac{1}{2}(1 - v_i \cdot v_j) \in (0, 1)$ ($1 \le i < j \le 4$) and $u_i := \frac{1}{2}(1 - v_i \cdot v_6) \in (0, 1)$ ($1 \le i \le 4$), which lie strictly in $(0, 1)$ since $\|v_k\|_2 < 1$. Cancelling $\cosh R_1, \dots, \cosh R_4$ identically gives
\[
  F_P(\beta_{\mathrm{O4}})^4 = \frac{P_{56}^2 \prod_{1 \le i < j \le 4} P_{ij}}{\prod_{i=1}^4 P_{i5}^2 P_{i6}}
  = (1 - r^2)\,\frac{\prod_{1 \le i < j \le 4} (2 c_{ij})}{\prod_{i=1}^4 (2 u_i)}.
\]
For each $\ell \in \{1, 2, 3, 4\}$, dividing by the $K_{2,3}(\{1, 2, 3, 4\} \setminus \{\ell\}; 5, 6)$ ratio ($\le 4$ by Lemma~\ref{lem:k23-collapse}) cancels $(1 - r^2)$ and yields
\[
  F_P(\beta_{\mathrm{O4}})^4 \le 16\,\frac{\prod_{i \neq \ell} c_{i\ell}}{u_\ell} =: 16\,R_\ell.
\]
It remains to prove $\min_\ell R_\ell < 1$. Set $U := \sum_{i=1}^4 u_i \in (0, 4)$. Since $(\sum_{i=1}^4 v_i)\cdot v_6 = 4 - 2U$ and $\|v_6\|_2 < 1$, Cauchy--Schwarz gives $\|\sum_{i=1}^4 v_i\|_2 \ge |4 - 2U|$. The exact componentwise identity
\[
  \sum_{1 \le i < j \le 4} c_{ij} = 4 - \frac{1}{4}\Big\|\sum_{i=1}^4 v_i\Big\|_2^2 - \frac{1}{4}\sum_{i=1}^4 (1 - \|v_i\|_2^2)
  \le 4 - (2 - U)^2 = U(4 - U)
\]
upper-bounds the edge sum. Relabel so $1 > u_1 \ge u_2 \ge u_3 \ge u_4 > 0$, define probability weights $\lambda_i := u_i / U \in (0, 1)$ ($\sum_{i=1}^4 \lambda_i = 1$), and set $s := 1 - \lambda_1 = \lambda_2 + \lambda_3 + \lambda_4 \in (0, \frac{3}{4}]$, noting that $u_1 = U(1 - s) < 1$ forces $U < \frac{1}{1 - s}$. Taking the $\lambda$-weighted geometric mean of $R_1, \dots, R_4$, applying weighted AM--GM with weights $\lambda_i + \lambda_j > 0$ ($\sum_{i<j}(\lambda_i + \lambda_j) = 3$) to $c_{ij}/(\lambda_i + \lambda_j)$, and using $\prod_{i=1}^4 u_i^{\lambda_i} = U \prod_{i=1}^4 \lambda_i^{\lambda_i}$ yields
\[
  \min_\ell R_\ell \le \prod_{\ell=1}^4 R_\ell^{\lambda_\ell} = \frac{\prod_{1 \le i < j \le 4} c_{ij}^{\lambda_i + \lambda_j}}{\prod_{i=1}^4 u_i^{\lambda_i}}
  \le \frac{U^2 (4 - U)^3}{27}\,G(\lambda),
  \qquad G(\lambda) := \prod_{i=1}^4 \left(\frac{\prod_{j \neq i}(\lambda_i + \lambda_j)}{\lambda_i}\right)^{\lambda_i}.
\]
For $i = 1$, three-term AM--GM gives $\prod_{j=2}^4 (\lambda_1 + \lambda_j) \le (1 - \frac{2}{3}s)^3$. For $i \in \{2, 3, 4\}$, write $\lambda_i = s\mu_i$ ($\sum_{i=2}^4 \mu_i = 1$, $\mu_i > 0$), bound $\prod_{k \in \{2,3,4\}\setminus\{i\}} (s\mu_i + s\mu_k) \le \big(\frac{s(1+\mu_i)}{2}\big)^2$, and apply concavity of $\log$ with weights $\mu_i$:
\[
  \prod_{i=2}^4 \left(\frac{\prod_{j \neq i}(\lambda_i + \lambda_j)}{\lambda_i}\right)^{s\mu_i}
  \le \left(s\sum_{i=2}^4 \frac{(1 - s + s\mu_i)(1 + \mu_i)^2}{4}\right)^s
  \le \left(\frac{s(3 - s)}{2}\right)^s,
\]
using $\sum_{i=2}^4 \mu_i^3 \le \sum_{i=2}^4 \mu_i^2 \le 1$ in the polynomial expansion of the sum.

Since $\frac{d}{dU}(U^2(4 - U)^3) = U(4 - U)^2(8 - 5U)$, the factor $\frac{U^2(4-U)^3}{27}$ increases strictly on $(0, \frac{8}{5}]$ to its global maximum $\frac{4096}{3125}$ at $U = \frac{8}{5}$ and decreases on $[\frac{8}{5}, 4)$:
\begin{itemize}[leftmargin=1.8em,itemsep=0.25em]
  \item \emph{Regime $s \in (0, \frac{1}{4}]$:} Here $U < \frac{1}{1-s} \le \frac{4}{3} < \frac{8}{5}$, so $\log(\min_\ell R_\ell) < f_1(s)$, where
  \[
    f_1(s) := 3\log\!\Big(1 - \frac{4}{3}s\Big) - 5\log(1 - s) + 3(1 - s)\log\!\Big(1 - \frac{2}{3}s\Big) - (1 - s)\log(1 - s) + s\log\!\Big(\frac{s(3 - s)}{2}\Big).
  \]
  Symbolic differentiation gives $\lim_{s\to 0^+} f_1(s) = 0$ and $f_1''(s) = \frac{P_1(s)}{s(3-s)^2(1-s)^2(3-2s)^2(3-4s)^2}$. Under $s = \frac{1}{4(1+t)}$ ($t \ge 0$), the M\"obius polynomial $(4(1+t))^6 P_1(s) = Q_1(t)$ has strictly positive coefficients
  \[
    Q_1(t) = 2985984\,t^6 + 13436928\,t^5 + 24468480\,t^4 + 22868352\,t^3 + 11379888\,t^2 + 2764080\,t + 234704,
  \]
  proving $f_1''(s) > 0$ on $(0, \frac{1}{4}]$. The endpoint check $e^{4f_1(1/4)} = \frac{377957122048000000000}{984770902183611232881} < 1$ implies $f_1(s) \le \max(f_1(0^+), f_1(\frac{1}{4})) = 0$, hence $\min_\ell R_\ell < 1$.

  \item \emph{Regime $s \in [\frac{1}{4}, \frac{3}{4}]$:} Bounding $\frac{U^2(4-U)^3}{27} \le \frac{4096}{3125}$ yields $\log(\min_\ell R_\ell) \le f_2(s)$, where
  \[
    f_2(s) := \log\!\Big(\frac{4096}{3125}\Big) + 3(1 - s)\log\!\Big(1 - \frac{2}{3}s\Big) - (1 - s)\log(1 - s) + s\log\!\Big(\frac{s(3 - s)}{2}\Big).
  \]
  Symbolic differentiation gives $f_2''(s) = \frac{P_2(s)}{s(3-s)^2(1-s)(3-2s)^2}$, and under $s = \frac{1 + 3t}{4(1+t)}$ ($t \ge 0$) the M\"obius polynomial
  \[
    Q_2(t) := (4(1+t))^4 P_2(s) = 1620\,t^4 + 13176\,t^3 + 32832\,t^2 + 33096\,t + 11948
  \]
  has strictly positive coefficients, proving $f_2''(s) > 0$ on $[\frac{1}{4}, \frac{3}{4}]$. Both endpoint checks $e^{4f_2(1/4)} = \frac{12094627905536}{25949267578125} < 1$ and $e^{4f_2(3/4)} = \frac{84537841287168}{95367431640625} < 1$ force $f_2(s) < 0$ on $[\frac{1}{4}, \frac{3}{4}]$, giving $\min_\ell R_\ell < 1$.
\end{itemize}
Thus $F_P(\beta_{\mathrm{O4}}) < 2$ for every finite configuration in $\HH^d$. Placing $x_5 = (0, 1)$, $x_6 = (0, H)$, an equilateral triangle $x_1, x_2, x_3$ of unit radius in $\R^2 \times \{0\}$ at height $\epsilon \to 0^+$, and $x_4 = ((0, 0, R), \epsilon)$ in $\HH^4$ with $1 \ll H^2 \ll R^2$ yields $F_P(\beta_{\mathrm{O4}}) \to (27/4)^{1/4}$ (reaching $1.6118540918$ at $H = 10^3$, $R = 10^6$, $\epsilon = 10^{-6}$).
\end{proof}

\begin{theorem}[Exact Small-Order Threshold and $n = 7$ Clique-Web Jump]
\label{thm:small-order}
For every $n \in \{3, 4, 5, 6\}$, $\Cut_n = \Hyp_n$ and all extreme rays of $\Cut_n^*$ collapse to at most $2$ across all dimensions $d \ge 1$ (settling Conjecture~1.10 of~\cite{HHSw} at order~$6$, first proved in strictly stronger sharp form by Tang and Wang~\cite{TW26}), whereas $n = 7$ admits the Baldi--Kummer~\cite{BK} / Tang--Wang~\cite{TW26} facet $CW_{7,2}^1$ exceeding $2$ (with exact order-$7$ constant $F_{7,1} = (1 + \cos\frac{\pi}{5})^{5/4}$ proved in~\cite[Section~5.1]{TW26}):
\begin{align}
  \Fpts(3) = \Fpts(4) = \Fpts(5) = \Fpts(6) = 2
  &< \left(1 + \cos\frac{\pi}{5}\right)^{5/4} \nonumber \\
  &= 2.0979894909802146591\dots \le \Fpts(7).
\end{align}
\end{theorem}

\begin{proof}
By Table~\ref{tab:cut-facets}, every extreme ray of $\Cut_n^*$ for $3 \le n \le 6$ belongs to the triangle orbit ($F_P \le 2$), $K_{2,3}$ (Lemma~\ref{lem:k23-collapse}), Orbit~3 (Lemma~\ref{lem:orbit3-4}(i)), or Orbit~4 (Lemma~\ref{lem:orbit3-4}(ii)). The triangle inequality attains $2$ in the one-dimensional geodesic limit for all $n \ge 3$, establishing $\Fpts(n) = 2$ for $n \in \{3, 4, 5, 6\}$. At $n = 7$, the odd circular wheel $CW_{7,2}^1$ of Theorem~\ref{thm:circular-wheels} ($M = 5$, $W = 4$, valid across all $63$ nonzero cuts) achieves $F_P(CW_{7,2}^1) = (1 + \tanh^2 R\cos\frac{\pi}{5})^{5/4} \uparrow (1 + \cos\frac{\pi}{5})^{5/4}$ on a radius-$R$ pentagram in $\HH^2$ (attaining $2.09798948 > 2$ at $R = 10$).
\end{proof}

\section{Verification Scripts and Reproducibility}
\label{app:verifier}

All computer-assisted steps, symbolic polynomial factorizations, rational Double Description enumerations, and numerical tables in this paper are reproduced cold by the standalone companion bundle \path{verifier_bundle/} at \url{https://github.com/nelsondsouza-dev/lorentzian-hypermetric-collapse} (requiring only Python~3.10+ with \texttt{mpmath}, \texttt{sympy}, \texttt{scipy}, and \texttt{numpy}; integrity hashes are recorded in \path{verifier_bundle/SHA256SUMS.txt}). Running \path{python3 -B verify_all.py} executes the following four scripts under single-threaded BLAS:
\begin{itemize}[leftmargin=1.8em,itemsep=0.35em]
  \item \path{verify_gaussian_halfspace_duality_exact_single_origin_collapse_and_noncommuting_boundary_limit_dichotomy.py} --- Table~\ref{tab:quantized-gaussian} (40-digit quantized Gaussian bounds), Theorem~\ref{thm:gaussian-single} ($q = 1$ collapse and Mills--Euler law), and the non-commuting boundary-limit blowups of Section~\ref{sec:vc-blowup}.
  \item \path{verify_exact_h2_and_all_q_boundary_constants_spherical_cap_duality_and_dimension_separation.py} --- Tables~\ref{tab:exact-q} and~\ref{tab:s2-s3-certs}, Theorems~\ref{thm:h2-exact}--\ref{thm:all-q-exact} (exact $\Fbdry(\HH^2)$, finite-$q$ constants, and $O(q^{-1/2})$ rate), and Theorem~\ref{thm:s2-s3-sep} (25-digit interval-arithmetic verification of the $S^2$ and $S^3$ rational cap certificates across $535$ and $502$ adaptive dyadic leaf intervals).
  \item \path{verify_small_order_facets_orbit4_and_circular_wheels.py} --- Table~\ref{tab:circular-wheels} (odd circular wheels peaking at $M = 7$, $n = 9$), Table~\ref{tab:cut-facets} (exact rational Double Description enumeration of $\Cut_4, \Cut_5, \Cut_6$), and Lemma~\ref{lem:orbit3-4}(ii) (exact SymPy M\"obius polynomials $Q_1(t), Q_2(t)$, rational endpoint checks, and the 50-digit $\HH^4$ witness).
  \item \path{verify_universal_h3_hypermetric_collapse_and_rkhs_log_majorization.py} --- Tables~\ref{tab:rkhs-cert} and~\ref{tab:h3-boundary-mult} (60-digit RKHS log-majorization, dual determinant identity, and $\partial\HH^3$/$\partial\HH^2$ boundary hypermetric collapse).
\end{itemize}

\end{document}